\documentclass[11pt]{article}
\usepackage[a4paper,margin=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,lmodern,longtable,booktabs}
\usepackage[hidelinks]{hyperref}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\title{A disk-supported sign readout at a two-dimensional Dirac gap closing}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\
\href{https://orcid.org/0009-0004-1291-515X}{ORCID 0009-0004-1291-515X}}
\date{29 December 2026, Public research manuscript \textendash{} Revision 22}
\begin{document}
\maketitle
\begin{abstract}
For a filled negative band of a two-orbital square lattice with one Dirac
cone, we determine the optimal one-copy discrimination between two
known opposite masses measured on a disk of radius \(R\). At the critical
scale \(m=t/(R\sqrt{\log R})\), the half trace distance tends to
\(\sqrt{1-e^{-t^2/2}}\) for every fixed \(t>0\).
A bounded number-preserving disk effect gives the attainable bound;
the converse removes the disk--exterior block of the exact band rotation
at vanishing projective cost, then uses a Slater overlap with the correct
single-cone coefficient. Neither comparison assumes a pure reduced state
or imposes a covariance spectral cutoff.
We also construct a simpler disk-supported Gaussian threshold readout.
Its finite-range filters use any fixed cutoff exponent \(0<\alpha<1\).
The optimal small-signal slope is \(1/\sqrt 2\), compared with
\(1/\sqrt\pi\) for this threshold family.
In contrast, a common passive Gaussian preprocessing followed by
joint occupation readout of only \(R^{o(1)}\) selected modes has
vanishing advantage at the same fixed signal, even using all count correlations.
Conversely, every fixed positive polynomial exponent in the readout
budget suffices for nonzero fixed-signal advantage. This necessity and
sufficiency concerns the existence of advantage, not the minimum mode
count for attaining a given accuracy or the full optimal curve.
For an explicit common weighted-count quadrature we also obtain a sharp
Gaussian variance and a quantitative achieved threshold advantage of at
least \(2\Phi(t\sqrt{\beta}/2)-1\) in the \(O(R^\beta)\) budget class.
For the binary decision that reports only empty versus nonempty,
we determine the exact asymptotic optimum over all common passive
frames with at most \(C R^\beta\) measured occupations, for every fixed
\(C>0\), \(0<\beta<2\), and known \(t>0\). It is
\(\max_{x\ge0}[e^{-x^2}-e^{-(x+t\sqrt{\beta}/2)^2}]\), with
weak-strength slope \(\sqrt{\beta/(2e)}\).
A physically almost empty reference-band frame gives Poisson
counts and attains the limit; the converse includes arbitrary
bright contaminants and their correlations. This is not the
optimum over full occupation records.
For frames of bounded expected count, retaining the entire total
rather than only its zero event does not improve this optimum,
at any fixed strength. The scalar ingredient orders the maximal
interval masses of the square-root Gamma densities of different
shape; the disk proof first removes a common bright contribution
by probability convolution. At diverging count variance the optimal
total-count curve is instead Gaussian and strictly below the best
finite-mean empty-event curve for every fixed positive strength.
For the remaining divergent-mean bounded-variance regime, a physical
bound on the joint square-root drift of the two rare intensities
reduces the comparison to signed Poisson laws. Conversely, disjoint
reference-band frames for rare particles and holes attain the full joint
root budget on the physical disk. Thus the same finite-dimensional
variational problem gives the sharp overall scalar-count optimum; its
closed-form value is determined below for sufficiently weak and sufficiently large signals.
With the strength label removed, any common disk effect must lose
a strictly positive amount from at least one of any two distinct
fixed-strength optima. A common auxiliary purification of all four
signed states gives an explicit incompatibility bound.
If only \(R^{\beta+o(1)}\) modes of one common passive frame are
retained, their optimal joint readout has limiting advantage
\(\sqrt{1-e^{-\beta t^2/4}}\) for \(0\le\beta\le2\).
The converse applies to occupations, while the matching construction
uses a joint effect on the retained modes.
For a detector facing two unlabelled strengths under the same
mode budget, we compute and attain the exact optimal worst fraction
of the separate labelled advantages.

For an unknown strength in a positive compact interval, the
common retained-mode readout has an exact limiting prior
variational formula. An explicit three-strength certificate
shows that optimizing for the endpoints need not protect
intermediate strengths.
For a compact interval of positive unlabelled strengths, every least-favorable prior in the limiting joint-effect game has finite support, with an explicit uniform cardinality bound.
For the remaining signed-Poisson relaxation, the zero-test curve is
already optimal for the entire class of opposite changes of the two root
intensities. A strict improvement would require a finite, positive,
non-proportional increase of both roots, tested on a finite interval of
integer counts other than the singleton zero. We establish the exact
overall scalar-count curve for every \(s=t\sqrt{\beta}/2\ge8\),
using Hellinger-tilted localization and a uniform boundary comparison;
A uniform weak-channel exclusion and an exact integer interval-slope certificate also give equality for all sufficiently small positive signals. The intermediate-strength comparison remains open.
\end{abstract}
The earlier envelopes and partial results below are retained in their order of development; the later matching, retained-frame and scalar-count theorems state the strongest current conclusions. In particular the remaining scalar intermediate-strength interval is still open.
The model is a single-gap-closing specialization of the two-band
lattice family of Qi, Wu, and Zhang \cite{QWZ}. The finite-disk
characteristic function is a quasifree counting determinant; see Klich
\cite{Klich} for the general method. We work with the true restriction of
the infinite lattice state and do not sample momentum modes as if they
were independent inside the disk.

\section{Model, covariance and
readout}\label{model-covariance-and-readout}

Use unit-spacing \(\mathbb Z^2\) with two orbitals per site, and \[
 h_m(k)=d_m(k)\cdot\sigma,\qquad
 d_m(k)=(\sin k_1,\sin k_2,2-\cos k_1-\cos k_2+m),
 \quad k\in\mathbb T^2.
\] The torus is \([-\pi,\pi)^2\) with measure
\(d\mu=dk_1dk_2/(2\pi)^2\). Define \(E=|d_0|\), \(E_m=|d_m|\),
\(n=d_0/E\), \(n_m=d_m/E_m\), \[
 P_m=(1-n_m\cdot\sigma)/2,\quad Q_m=1-P_m,\qquad
 P_\pm^0=(1\pm n\cdot\sigma)/2.
\] The physical negative-band state on the quasi-local CAR algebra is
the gauge-invariant pure quasifree state of covariance \(P_m\). An
arbitrary value at the single critical momentum \(k=0\) is irrelevant to
the torus integrals.

Fix \(t>0\), \(m_\pm=\pm t/(R\sqrt{\log R})\), \(0<\alpha<\beta<1\),
\(a=R^{-\alpha}\), \(N=\lfloor R^\beta\rfloor\). The same proof includes
signed \(t\) in a fixed compact interval. Let \(w\ge0\) be a fixed,
nonzero \(C_c^\infty(\mathbb R^2)\) function supported in the closed
disk of radius \(\rho<1\). Let \(W_R\) multiply by \(w(x/R)1_2\),
\(S_j=\sum_xw(x/R)^j\), \(I_j=\int w(u)^j\,d^2u\) for \(j=1,2\). In
particular \(I_1,I_2>0\). The zero window is excluded.

Choose the scalar cutoff \(\chi\in C^\infty([0,\infty);[0,1])\),
identically zero for energies in \([0,1]\) and one on \([2,\infty)\).
Define \[
 f_{+,a}(s)=
 \begin{cases}\chi(s/a)s^{-1/2},&s>0,\\0,&s\le0,\end{cases}
 \qquad f_{-,a}(s)=f_{+,a}(-s),
 \qquad F_\pm=f_{\pm,a}(h_0).
\] The multiplier symbols are \(F_\pm(k)=\chi(E/a)E^{-1/2}P_\pm^0(k)\).
Let \(p_+\) be the real Chebyshev truncation of degree at most \(N\) on
the same fixed scalar spectral interval, \(p_-(s)=p_+(-s)\), and
\(G_\pm=p_\pm(h_0)\).

Write \(L_a\) for the ideal one-body operator and \(L_{a,N}\) for its
polynomial realization: \[
 L_a=F_+W_R\sigma_zF_-+F_-W_R\sigma_zF_+,\qquad
 L_{a,N}=G_+W_R\sigma_zG_-+G_-W_R\sigma_zG_+.
 \tag{A}
\] Both are Hermitian since \(W_R\) commutes with \(\sigma_z\). The
filters use \(h_0\), not either physical \(h_{m_\pm}\).

Measure \(X_R=d\Gamma(L_{a,N})\) on a single sample in the disk of
radius \(R\), with its full actual correlation matrix. Both preparations
are tested with this same readout.

\subsection{Limiting law}\label{limiting-law}

For a signed \(t\) write \(m=t/(R\sqrt{\log R})\). The result is \[
 \frac{X_R}{R\sqrt{\log R}}\ \Rightarrow\
 \mathcal N\left(-\frac{\alpha I_1t}{2\pi},
                 \frac{\alpha I_2}{2\pi}\right).
 \tag{B}
\]

\section{Polynomial implementation on one
disk}\label{polynomial-implementation-on-one-disk}

The reference \(h_0\) is a bounded nearest-neighbor self-adjoint hopping
operator: each sine and cosine has lattice displacements \(\pm e_j\),
and the constant \(\sigma_z\) term has zero displacement. The scalar
functions above are smooth on the entire real spectral interval,
including zero, because each is identically zero in a neighborhood of
zero. For each fixed integer \(j\ge0\), product differentiation gives \[
 \|f_{+,a}^{(j)}\|_\infty\le C_j a^{-1/2-j}.
\] On the transition ring a derivative on \(\chi(s/a)\) contributes
\(a^{-1}\) and \(s\asymp a\); outside it only derivatives of
\(s^{-1/2}\) are present. The reflected function has the same bound.

Take the the construction fixed \(D>\sup E\), set
\(u_a(\theta)=f_{+,a}(D\cos\theta)\). It is a smooth, even,
\(2\pi\)-periodic real function. The chain rule gives
\(\|u_a^{(j)}\|_\infty\le C_j a^{-1/2-j}\) for \(a\le1\); there are no
singular endpoint factors because the transform \emph{composes} with
cosine. Integrating its Fourier coefficients \(j\) times by parts
creates no boundary terms. For \(j>1\), the uniform truncation error of
its cosine series is bounded by the tail sum: \[
 \epsilon_R=\max_\pm\|p_\pm-f_{\pm,a}\|_{C([-D,D])}
 \le C_j a^{-1/2-j} N^{1-j}.
 \tag{C}
\] The polynomial is exactly the truncation expressed via \(T_n(s/D)\),
not an approximation in momentum coordinates masquerading as an energy
polynomial. Because the coefficient estimate holds for every fixed
\(j\), the \emph{same} truncation sequence obeys
\(\epsilon_R=O_M(R^{-M})\) for every fixed \(M\). Indeed the power is
\(\alpha/2+\beta-j(\beta-\alpha)\); choose
\(j>(M+\alpha/2+\beta)/(\beta-\alpha)\). Floors in \(N\) affect only
constants.

Functional calculus bounds \(\|G_\pm-F_\pm\|\le\epsilon_R\) and
\(\|F_\pm\|\le Ca^{-1/2}\). Subtracting the products in (A), using the
operator ideal inequality \(\|BCD\|_p\le\|B\|\|C\|_p\|D\|\), yields \[
 \|L_{a,N}-L_a\|_p \le
 C\epsilon_R(a^{-1/2}+\epsilon_R)\|W_R\|_p,
 \quad p=\infty,2,1 .
 \tag{D}
\] Here \(\|W_R\|=O(1)\), \(\|W_R\|_2=(2S_2)^{1/2}=O(R)\),
\(\|W_R\|_1=2S_1=O(R^2)\), and \(p=2\) denotes the one-body
Hilbert--Schmidt norm. The factor 2 is due to two orbitals, already
accounted for; it is not a second occupied band. Thus the three
respective errors are faster than any fixed power of \(R^{-1}\),
including trace-norm control for the mean and HS control for the
variance. Polynomial leakage onto the cut-out low-energy sector is
included in this global functional-calculus bound; no derivative of a
polynomial approximant at the cone is assumed.

Each power \(h_0^j\) has displacement range \(j\) in the lattice graph
metric. Both endpoints of any nonzero entry of \(G_+W_R\sigma_zG_-\),
and likewise the adjoint term, lie within graph distance \(N\) of the
same occupied window site \(x\). Consequently their Euclidean radii are
at most \(\rho R+N<R\) for all sufficiently large \(R\). The
endpoint-to-endpoint range may be \(2N\); it is not necessary to budget
\(2N\) from either endpoint to the common window site. There is strictly
no physical support outside the disk for the exact polynomial
representative. The ideal operator is only a proof intermediary and need
not satisfy this support property.

the construction (16)--(17) pass. The range proof needs \(\beta<1\); the
polynomial error needs \(\alpha<\beta\). No additional relation arises.

\section{Fourier estimates on the
lattice}\label{fourier-estimates-on-the-lattice}

Use the unitary lattice Fourier transform
\(\psi\mapsto\sum_x\psi(x)e^{-ik\cdot x}\) with normalized torus
measure. The exact multiplication kernel is \(\widehat w_R(k-l)1_2\),
where \(\widehat w_R(q)=\sum_xw(x/R)e^{-iq\cdot x}\) is periodic. The
variable \(q=k-l\) is a torus variable, represented in the fundamental
square.

Parseval proves, as identities of trigonometric polynomials, \[
 \int|\widehat w_R(q)|^2d\mu(q)=S_2,\qquad
 \int|1-e^{iq_j}|^2|\widehat w_R(q)|^2d\mu(q)
 =\sum_x|w((x+e_j)/R)-w(x/R)|^2.
\] In the fundamental square, \(|q_j|\le(\pi/2)|1-e^{iq_j}|\). By the
mean-value inequality each difference on the right is bounded by
\(R^{-1}\|\partial_jw\|_\infty\) and there are \(O(R^2)\) possibly
nonzero ones, including at the support boundary. Hence \[
 \||q|\widehat w_R\|_{L^2(d\mu)}=O(1).
 \tag{E}
\] There is no hard-boundary perimeter contribution since \(w\) is
smooth across its compact support.

For all \(L\ge1\) choose a component with \(|q_j|=\max_i|q_i|\).
Discrete \(L\)-fold summation by parts with the forward difference gives
\(|1-e^{iq_j}|^L|\widehat w_R(q)|\le\sum_x|\Delta_j^L w(x/R)|\). Each
difference is an integral of \(\partial_j^L w\) times \(R^{-L}\), with
\(O_L(R^2)\) nonzero sites. Combining with the bound \(O(R^2)\) at
\(q=0\) proves \[
 |\widehat w_R(q)|\le C_L R^2(1+R|q|)^{-L}.
\] Integrate the square in two dimensions for \(|q|>ba\), \(b>0\) fixed.
Taking \(L\ge K+1\), \(L>1\), gives \[
 \|1_{|q|>ba}\widehat w_R\|_2\le C_{K,b}R(Ra)^{-K}.
 \tag{F}
\] Since \(Ra=R^{1-\alpha}\), multiplication of (F) by any fixed
algebraic factor is overcome by a sufficiently large fixed \(K\).

\textbf{Finite Brillouin-zone alias check:} no continuum approximation
was made in (E)--(F). To verify explicitly that a continuum-window
interpretation would not hide an alias, define
\(\widetilde w(\xi)=\int w(u)e^{-i\xi\cdot u}d^2u\). Fourier
coefficients of the absolutely convergent periodic sum give the exact
Poisson identity \[
 \widehat w_R(q)=R^2\sum_{\ell\in\mathbb Z^2}
                         \widetilde w(R(q+2\pi\ell)).
\] The coefficient at the lattice site \(x\) is \(w(x/R)\) by the
continuous Fourier inversion formula with factor \((2\pi)^{-2}\). For
\(q\in[-\pi,\pi)^2\) and \(\ell\ne0\),
\(|q+2\pi\ell|\ge\pi|\ell|_\infty\). The Schwartz decay of
\(\widetilde w\) then bounds the entire nonzero-alias sum by
\(C_L R^{2-L}\) for any \(L>2\), uniformly on the zone, even on its
edges. When computing exact Fourier moments the periodic sum, not merely
its \(\ell=0\) term, is retained. Both methods agree, and no overlooked
alias survives an algebraic filter loss.

This is periodicity of the Brillouin variable of the \emph{infinite
lattice}, not a torus boundary condition imposed on the physical disk.
Riemann-sum limits \(S_j/R^2\to I_j\) follow for the fixed smooth
compact windows by ordinary area normalization. the construction
(6)--(8) pass including the zone edges.

\section{Wick variance and the transition
ring}\label{wick-variance-and-the-transition-ring}

For a finite-rank self-adjoint one-body \(L\), the exact pure covariance
identities are \[
 \mathbb E_m d\Gamma(L)=\operatorname{Tr}(P_mL),\qquad
 \operatorname{Var}_m d\Gamma(L)
 =\operatorname{Tr}(P_mL(1-P_m)L)=\|P_mLQ_m\|_2^2.
 \tag{G}
\] They follow by pairing two number-preserving quadratic monomials with
Wick's rule. On the disk itself the covariance is a compression and is
not a projection; (G) uses the full-state projections and the embedded
disk operator. The variance identity remains exactly the disk Wick
variance by compression and trace cyclicity. No conditional independence
or independent momentum bins enter.

The ideal \(L_a\) is finite rank since both terms factor through
\(W_R\). Put \[
 M(k,l)=F_+(k)\sigma_zF_-(l)+F_-(k)\sigma_zF_+(l),\quad
 B(k)=M(k,k).
\] By (G) the exact ideal variance is the squared
\(L^2(d\mu(k)d\mu(q);\mathrm{HS}_2)\) norm of \[
 C_m(k,q)=\widehat w_R(q)P_m(k)M(k,k-q)Q_m(k-q).
\] The frozen comparison kernel is
\(C_m^{\rm fr}(k,q)=\widehat w_R(q)P_m(k)B(k)Q_m(k)\), not a covariance
or an alternate observable. The substitution \((k,l)\mapsto(k,q=k-l)\)
preserves torus Haar measure.

For \(r(k)=\operatorname{dist}_{\mathbb T^2}(k,0)\), direct expansion
gives \[
 E^2=r^2+O(r^4),\quad d_{0,z}=O(r^2),\quad n_z=O(r).
\] There are no other zeros of \(E\), since the two sine zeros and the
third component's zero must hold simultaneously. Compactness gives
\(c r\le E\le C r\) on the whole zone with positive constants. The
hopping symbol has bounded first derivatives. Thus
\(\|\partial n\|\le C/r\) and \(\|\partial E\|\le C\) away from the
cone. Also \(|E_m-E|\le|m|\), so on \(r\ge c_0a\), for any fixed
\(c_0>0\), \(E_m\ge c' r\) and \(\|\partial n_m\|\le C/r\) for
sufficiently large \(R\). This is uniform in both signs since
\(|m|/a=O(R^{\alpha-1}/\sqrt{\log R})=o(1)\).

The differentiated factor is the sum of three terms from differentiating
\(\chi(E/a)\), \(E^{-1/2}\), and \(P_\pm^0\). Their orders on the cutoff
transition \(a<E<2a\) are respectively \(C a^{-1}E^{-1/2}\),
\(C E^{-3/2}\), and \(C E^{-1/2}r^{-1}\). As \(r\asymp a\) there, all
are \(O(r^{-3/2})\). Elsewhere the cutoff derivative is zero and the
other estimates persist. Thus \[
 \|F_\pm(k)\|\le C r(k)^{-1/2},\qquad
 \|\partial F_\pm(k)\|\le C r(k)^{-3/2}
\] where applicable; both factors are zero near the cone itself.

Take \(b<1/(2C)\) for the constant \(E\le Cr\). If \(|q|\le ba\) and
either first filtered factor at \(k\) is nonzero, then \(r(k)\ge a/C\).
Along the torus path \(l=k-uq\), \(0\le u\le1\),
\(r(l)\ge r(k)-|q|\ge r(k)/2\). This reasoning holds even when the path
crosses a chosen zone boundary because all symbols are smooth and
periodic there. If both first factors vanish, both exact and frozen
kernels vanish, irrespective of the right factor. There is no discarded
inner cone contribution.

Differentiate the complete matrix amplitude in \(l\): \[
 \partial_l[P_m(k)M(k,l)Q_m(l)]
 =P_m(k)(\partial_l M)Q_m(l)
   +P_m(k)M(k,l)\partial_l Q_m(l).
\] Using the preceding bounds for each term and both summands of \(M\)
gives \(C r(k)^{-2}\) on that path, in the two-orbital HS norm. The true
\(Q_m(l)\) derivative, including the actual physical sign, is essential.
The fundamental theorem of calculus proves \[
 \|C_m(k,q)-C_m^{\rm fr}(k,q)\|_{\mathrm{HS}_2}
 \le C|\widehat w_R(q)|\,|q|\,1_{r(k)\ge a/C}r(k)^{-2}
 \quad (|q|\le ba).
\] Squaring and integrating first over \(k\), the radial integral is
bounded by \(C\int_{a/C}^{O(1)}r^{-3}dr=O(a^{-2})\). The \(q\) integral
is \(O(1)\) by (E). The resulting \textbf{norm} is \(O(a^{-1})\), not
the pointwise derivative's \(O(a^{-2})\). This is precisely the
improvement under audit.

For \(|q|>ba\), contractivity of the projectors and
\(\|F_\pm\|\le Ca^{-1/2}\) give a uniform difference bound
\(Ca^{-1}|\widehat w_R(q)|\). By (F) its HS norm is
\(C_Ka^{-1}R(Ra)^{-K}=O_M(R^{-M})\). No mass derivative or cone crossing
is used on this set.

Therefore \[
 \boxed{\|C_m-C_m^{\rm fr}\|_2\le Ca^{-1}+O_M(R^{-M}).}
 \tag{H}
\] The same proof with both physical projectors absent gives the
corresponding unprojected estimate. Applying (D) to the full polynomial
kernel changes the HS difference by \(O_M(R^{-M})\); hence (H) really
controls the untruncated momentum variance of the physical observable,
not only a symbolic expression. The correct comparison is between the
square roots of variances by the reverse triangle inequality. No claim
of a variance difference of order \(a^{-1}\) is made.

the construction (4)--(5), (9)--(11) pass.

\section{Signed mean and normalized
variance}\label{signed-mean-and-normalized-variance}

Put \(b_0=e_z-n_z n\) and \(g=\chi(E/a)^2/E\). Pauli algebra or
decomposition into diagonal and off-diagonal critical-band blocks gives
exactly \[
 B=g\,b_0\cdot\sigma,\qquad n\cdot b_0=0,\quad |b_0|^2=1-n_z^2.
\] Since \(d_m=En+m e_z\), \(n_m\cdot b_0=m(1-n_z^2)/E_m\), so \[
 \operatorname{tr}(P_mB)=-m\frac{\chi(E/a)^2(1-n_z^2)}{EE_m}.
\] The sign here uses the occupied \emph{negative} band only. Trace
cycling through the finite-rank window gives
\(\mathbb E_m d\Gamma(L_a)=S_1\int\operatorname{tr}(P_mB)d\mu\) exactly.
This can be seen by moving \(W_R\) to the front in each term, then using
the constant diagonal site kernel of the remaining translation-invariant
product.

For \(j=2,4\) the integrals \[
 J_j(a)=\int\frac{\chi(E/a)^j(1-n_z^2)}{E^2}d\mu
 =\frac{1}{2\pi}\log(1/a)+O(1).
\] To check the constant, on a small fixed cone disk the unfiltered
ratio is \(r^{-2}+O(1)\); integrate \(r^{-2}r\,dr\,d\theta/(2\pi)^2\)
from a fixed multiple of \(a\) to a fixed radius. The transition strip
has bounded radius ratio and gives \(O(1)\), and the rest of the zone is
uniformly bounded. No factor 2 from orbitals or a second cone multiplies
this radial logarithm. On the filter support \(E\ge a\), the factor
\(E/E_m=1+O(|m|/a)\) uniformly in both signs, using the exact \(E_m\).
This proves \[
 \mathbb E_m d\Gamma(L_a)=
 -m S_1\left[\frac{\log(1/a)}{2\pi}+O(1)
               +O\big((|m|/a)\log(1/a)\big)\right].
 \tag{I}
\] The ideal mean is exactly zero at \(m=0\); the polynomial
representative need not have exactly zero critical mean, but its
absolute trace-norm error in (D) is negligible. The two nonzero ideal
means have exactly the anticipated signs and need not be exact negatives
of each other at finite \(R\). With \(S_1/R^2\to I_1\) this gives (B)'s
normalized mean.

For the rank-one physical projector, \[
 \operatorname{tr}(P_m B Q_m B)
 =g^2[|b_0|^2-(n_m\cdot b_0)^2]
 =\frac{\chi(E/a)^4(1-n_z^2)}{E^2}
       \left(1-\frac{m^2(1-n_z^2)}{E_m^2}\right).
 \tag{J}
\] Indeed \(B^2=g^2|b_0|^2 1\) and
\(\operatorname{tr}(P_mBP_mB)=(\operatorname{tr}(P_m B))^2\); the
subtraction is mandatory. The bracket differs from one by \(O((m/a)^2)\)
uniformly on the filter support. Thus
\(\|C_m^{\rm fr}\|_2^2=S_2[J_4(a)+O((m/a)^2\log(1/a))]\). Using
\(S_2/R^2\to I_2\), \(\log(1/a)=\alpha\log R\), the frozen variance
divided by \(R^2\log R\) tends to \(\alpha I_2/(2\pi)\).

The difference in its square root from the actual variance's square
root, normalized by \(R\sqrt{\log R}\), is bounded by
\(O(R^{\alpha-1}/\sqrt{\log R})+O_M(R^{-M})\) using (H),(D). This tends
to zero and the limiting variance is strictly positive. the construction
(12)--(15) pass, with actual sign-specific masses, not a formal response
centered at an unphysical covariance.

The unprojected form of (H) and \(\operatorname{tr} B^2=2g^2(1-n_z^2)\)
also prove \[
 \operatorname{Tr}(L_{a,N}^2)=O(R^2\log R),\qquad
 \|L_{a,N}\|=O(a^{-1}).
 \tag{K}
\] The second bound also follows directly from (A),(C). This
trace-square control is important for the full determinant, in place of
a crude disk-dimension times operator-norm-squared estimate.

\section{Characteristic function of the physical disk
observable}\label{characteristic-function-of-the-physical-disk-observable}

Let \(\Pi_D\) project onto the one-particle space of the physical disk,
\(P=P_m\), \(L=L_{a,N}\), and \(K_D=\Pi_D P\Pi_D\) acting on the finite
disk space. This is a positive contraction. The actual disk
gauge-invariant quasifree state satisfies \[
 \mathbb E_m e^{izX_R}
 =\det_D[1+K_D(e^{iz L_D}-1)],\qquad L_D=L|_{\Pi_D}.
\] One derivation diagonalizes \(L_D\) unitarily and writes
\(e^{izX_R}\) as the product over its finitely many mode factors
\(1+(e^{iz\ell_i}-1)n_i\). Wick's rule evaluates the expectation of each
occupation product as the corresponding principal minor of the actual
\(K_D\) in that eigenbasis; the determinant expansion sums these minors
exactly. It does not require independent occupations. This derivation
also covers eigenvalues of the covariance equal to 0 or 1 and does not
use inverses of a reduced covariance.

Because \(L=\Pi_D L\Pi_D\), the determinant equals the finite-rank
Fredholm determinant \(\det[1+P(e^{izL}-1)]\) on the entire lattice by
the \(1+AB,1+BA\) determinant identity (or finite block triangular
decomposition). This explains why the pure-projection variance in (G)
and the mixed disk measurement law match. There is no approximation of
the determinant and no omitted momentum or occupation tail.

Independently recover its logarithm with \(U=P(e^{izL}-1)\). For real
\(z\) and \(|z|\|L\|\le c\) choose fixed \(c>0\) sufficiently small that
\(\|U\|\le e^c-1<1/2\). \(U\) is finite rank and trace class; the log
branch continuous at \(z=0\) is given by its absolutely trace-convergent
power series. In detail, from the exponential Taylor series, for
\(n\ge2\), \[
 |\operatorname{Tr}(PL^n)|\le\operatorname{Tr}|L|^n
 \le \|L\|^{n-2}\operatorname{Tr}L^2.
\] This gives
\(\operatorname{Tr}U=iz\operatorname{Tr}(PL)-z^2\operatorname{Tr}(PL^2)/2+O(|z|^3\|L\|\operatorname{Tr}L^2)\).
The HS bounds \(\|U\|_2\le C|z|\|L\|_2\) and
\(\|U-izPL\|_2\le C|z|^2\|L\|\|L\|_2\) follow by summing the same series
using ideal norm inequalities.

By expanding the difference of squares under the trace and applying HS
Cauchy--Schwarz,
\(\operatorname{Tr}U^2=-z^2\operatorname{Tr}(PLPL)+O(|z|^3\|L\|\operatorname{Tr}L^2)\).
All higher log terms are controlled without assuming \(U\) normal: \[
 \sum_{j\ge3}\frac{|\operatorname{Tr}U^j|}{j}
 \le \sum_{j\ge3}\|U\|^{j-2}\|U\|_2^2
 \le C |z|^3\|L\|\operatorname{Tr}L^2.
\] The first inequality factors \(U^j\) into two HS factors and a
bounded power. The geometric sum converges. Combining proves, for the
\emph{full actual} law, \[
 \log\mathbb E_m e^{izX_R}
 =iz\operatorname{Tr}(PL)
  -\tfrac12 z^2\operatorname{Tr}(PL(1-P)L)
  +O(|z|^3\|L\|\operatorname{Tr}L^2).
 \tag{L}
\] No complex continuation or non-Gaussian cumulant truncation without a
remainder has been used.

With \(z=s/(R\sqrt{\log R})\) for any fixed real \(s\), (K) gives the
small-norm condition and the remainder \[
 O_s\left(\frac{R^{\alpha-1}}{\sqrt{\log R}}\right)=o(1).
\] Use (I),(J),(H),(D) in (L). The characteristic function converges to
that of (B); the limiting characteristic function is continuous at zero,
so the characteristic-function continuity theorem proves weak
convergence for each sign. The untruncated logarithmic remainder
vanishes. The result is no claim of total-variation convergence of a
discrete spectrum to a Gaussian or of a uniform large-deviation tail
bound.

\section{Attainable sign decision}\label{attainable-sign-decision}

Define \(\mathcal Z_R=-X_R\sqrt{2\pi/(\alpha I_2)}/(R\sqrt{\log R})\),
with mass label positive for \(\mathcal Z_R>0\). For the two actual
preparations, \[
 \mathcal Z_R\Rightarrow \mathcal N(\pm\lambda,1),
 \qquad
 \lambda=t\sqrt{\frac{\alpha}{2\pi}}\frac{I_1}{\sqrt{I_2}}.
\] The minus sign is required because the negative-energy band's mean is
negative for positive mass. The Gaussian assigns zero probability to the
threshold, so the probability of a tie tends to zero (bound it by the
probability in any fixed closed interval about zero and then shrink that
interval). Thus the two separate conditional errors of this same
threshold rule satisfy \[
 \mathbb P_{m_+}(\mathrm{error})=\Phi(-\lambda)+o(1),\qquad
 \mathbb P_{m_-}(\mathrm{error})=\Phi(-\lambda)+o(1).
\] In particular for any prescribed \(\eta>0\), both errors are at most
\(\Phi(-\lambda)+\eta\) for sufficiently large \(R\). The equal-prior
success tends to \(\Phi(\lambda)\), as does the worst-sign success of
this particular rule. This is an attainable bound, not an optimum over
disk measurements, and not an asserted finite-\(R\) normal approximation
in total variation.

A legitimate implementation within the abstract measurement model is the
spectral measurement of the finite disk \(d\Gamma(L_D)\); equivalently
diagonalize the known one-body matrix by a number-preserving unitary and
read occupations in its eigenbasis, then take their predetermined
weighted sum. All elements are supported on one disk and the same
operator is used for both preparations. No bound on circuit depth or
laboratory control errors is established or needed for the stated
one-disk measurement problem.

For equal priors, the half trace distance of the two disk states is at
least the classical total variation distance of the sign measurement.
With \(t>0\) fixed, take the supremum of the consequent lower bounds
over fixed \(\alpha<1\) and smooth nonnegative windows, each supported
strictly inside the unit disk. A sequence tending to the indicator of
the disk in \(L^1\) and \(L^2\) has \(I_1/\sqrt{I_2}\to\sqrt{\pi}\).
Taking these suprema after the disk limit gives
\[
 \liminf_{R\to\infty}\frac12
 \|\rho_{m_+,D_R}-\rho_{m_-,D_R}\|_1
 \ \ge\ 2\Phi(t/\sqrt2)-1 .
\]
No error estimate uniform as \(\alpha\uparrow1\) or in the choice of
window is used. The bound is attainable and does not determine the
optimum measurement, the case of an unknown reference, or a
classification of models with multiple cones.
\section{A complementary bound on optimal disk
discrimination}\label{a-complementary-bound-on-optimal-disk-discrimination}

Use precisely the original infinite unit-spacing square lattice with two
internal orbitals and the nearest-neighbor QWZ symbol \[
 h_s(k)=d_s(k)\cdot\sigma,\qquad
 d_s(k)=(\sin k_1,\sin k_2,2-\cos k_1-\cos k_2+s).
\] For the Brillouin zone \(\mathbb T^2=[-\pi,\pi)^2\), write
\(d\mu=d^2k/(2\pi)^2\). Let \(P_s\) denote the infinite-lattice
projection onto the filled negative band. Freeze the compact positive
interval \(J=[t_0,T]\subset(0,\infty)\) and the two true signed masses
\(s=\pm m\), \(m=t/(R\sqrt{\log R})\), \(t\in J\).

Let \(\mathcal H_R=\ell^2(D_R;\mathbb C^2)\),
\(D_R=\{x\in\mathbb Z^2:|x|\le R\}\), \(n_R=2|D_R|\), and
\(J_R:\mathcal H_R\hookrightarrow\ell^2(\mathbb Z^2;\mathbb C^2)\) be
the zero-extension isometry. On the actual disk the covariance
contractions are \[
 C_+=J_R^*P_{+m}J_R,\qquad C_-=J_R^*P_{-m}J_R.
\] Their density matrices on the finite disk CAR algebra are denoted
\(\rho_+,\rho_-\). Use the conventions: \[
 \mathcal A_R=\operatorname{Tr}(\sqrt{\rho_+}\sqrt{\rho_-}),\quad
 F_R=\|\sqrt{\rho_+}\sqrt{\rho_-}\|_1^2,\quad
 D_R^{\rm opt}(t)=\tfrac12\|\rho_+-\rho_-\|_1 .
\] The first is affinity, the second squared Uhlmann fidelity, and the
third physical half trace distance. No equality between affinity and
root Uhlmann fidelity is presumed.

\textbf{Upper envelope.} Uniformly on \(J\), for some nonnegative
\(\eta_R=o(1)\), \[
 \mathcal A_R^2\ge e^{-4t^2-\eta_R},\qquad
 F_R\ge\mathcal A_R^2,\qquad
 D_R^{\rm opt}(t)\le\sqrt{1-e^{-4t^2-\eta_R}}.
 \tag{A}
\] In particular
\(\limsup_{R\to\infty}D_R^{\rm opt}(t)\le\sqrt{1-e^{-4t^2}}<1\) for
fixed positive finite \(t\). The restriction is to the common finite
physical disk of the infinite lattice states.

\subsection{Physical state and exact endpoint projector
cost}\label{physical-state-and-exact-endpoint-projector-cost}

For sufficiently large \(R\), both \(s=\pm m\) are noncritical. The
negative-band projections have symbol \[
 P_s(k)=\tfrac12(1-n_s(k)\cdot\sigma),\qquad n_s=d_s/|d_s|.
\] The full infinite state is pure and gauge-invariant quasifree.
Restricting its Wick correlations to the disk gives exactly the
covariance \(C_s=J_R^*P_sJ_R\), not a projection formed from a disk
Hamiltonian. In particular the compressed eigenvectors and eigenvalues
contain the physical boundary correlations. The states commute with
physical number, but that does not make the two \(C_s\) commute with
each other.

Set \(\Delta=P_{+m}-P_{-m}\). The endpoint cost is \[
 \mathcal T_R=\|\Delta J_R\|_{\rm HS}^2
              =|D_R|\int_{\mathbb T^2}\operatorname{tr}\Delta(k)^2\,d\mu(k).
 \tag{B}
\] To verify the second equality directly, take the site-orbital
orthonormal basis \(e_{x,j}\), \(x\in D_R,\ j=1,2\). Its zero-extended
Fourier transform is \(e^{-ikx}e_j\), of constant norm. Sum
\(\|\Delta J_Re_{x,j}\|^2\) using Parseval. The second site of
\(\Delta J_R\) is \emph{not} restricted to \(D_R\); its norm includes
every outgoing correlation and in particular those across the physical
boundary. This is a factorization-bound cost and is not asserted equal
to the norm of the compressed covariance difference.

Here is an independent check of the logarithmic coefficient, including
the inner and outer regions. Let
\(r=\operatorname{dist}_{\mathbb T^2}(k,0)\), \(E_0=|d_0|\),
\(n_0=d_0/E_0\) outside the origin. The sine and cosine expansions give
\(E_0^2=r^2+O(r^4)\), \((n_0)_z=O(r)\). The only zero of \(E_0\) is the
origin: the two sine zeros require \(k_j\in\{0,\pi\}\) modulo \(2\pi\),
and the third component vanishes only if both are zero. Compactness now
gives global \(c r\le E_0\le C r\).

For \(|s|\le m\) and \(r\ge b m\) with a fixed sufficiently large \(b\),
\(|d_s|\ge E_0/2\). The exact normalized-vector derivative is \[
 \partial_s n_s=\frac{e_z-(n_s)_z n_s}{|d_s|}.
\] The numerator is bounded, its derivative is \(O(r^{-1})\), and the
energy derivative has modulus at most 1. Hence
\(\partial_s^2 n_s=O(r^{-2})\) there. Integrating \(\partial_s n_s\)
from \(-m\) to \(m\) gives \[
 n_{+m}-n_{-m}
 =2m\frac{e_z-(n_0)_z n_0}{E_0}+O(m^2/r^2).
\] Using \(\operatorname{tr}[(v\cdot\sigma)^2]=2|v|^2\), the annular
integrand is \[
 \operatorname{tr}\Delta(k)^2
 =\tfrac12|n_{+m}-n_{-m}|^2
 =2m^2\frac{1-(n_0)_z^2}{E_0^2}+O(m^3/r^3).
\] Fix a small cone radius \(r_0>0\), write the integral over the three
regions \(r<bm,\ bm\le r\le r_0,\ r>r_0\). In the first region, the two
projections differ in operator norm by at most 1, so the matrix trace is
bounded by 2 and the area is \(O(m^2)\). In the middle region, the
remainder integrates to \(O(m^3\int_{bm}^{r_0}r^{-2}dr)=O(m^2)\). The
ratio in the leading term equals \(r^{-2}+O(1)\), giving \[
 \int_{bm\le r\le r_0}2m^2r^{-2}\,d\mu
 =\frac{m^2}{\pi}\log(1/m)+O(m^2).
\] In the outer region compactness and the mass derivative bound give a
trace integrand \(O(m^2)\). Thus the precise result is \[
 \int\operatorname{tr}\Delta(k)^2d\mu
 =\frac{m^2}{\pi}\log(1/m)+O(m^2).
 \tag{C}
\] This calculation neither deletes the inner modes nor invokes an
inverse energy at \(k=0\). The intermediate mass-derivative argument is
restricted to the annulus on which it is valid, and the complementary
integrals are actually bounded. The normalization counts one cone and
both internal orbitals of the projector difference. No second
independent sample is counted.

The union of unit squares about the lattice sites in \(D_R\) has area
\(|D_R|\) and lies between disks of radii \(R-\sqrt{2}/2\) and
\(R+\sqrt{2}/2\) for large \(R\). Thus \(|D_R|=\pi R^2+O(R)\). With
(B),(C), \[
 \mathcal T_R=R^2m^2\log(1/m)+O(R^2m^2)+O(Rm^2\log(1/m))
 =t^2+O_J(\log\log R/\log R).
 \tag{D}
\] The last estimate uses \(\log(1/m)=\log R+\frac12\log\log R-\log t\);
\(\log t\) is bounded on the known positive compact interval. Constants
in the derivative and integral estimates are mass-sign independent. The
exact physical disk, not the effective smooth-window area, sets the area
factor.

\subsection{Compressed operator-norm
control}\label{compressed-operator-norm-control}

A possible issue is that the symbol \(\Delta(k)\) has order-one norm
near \(k=0\) for both actual signs, so bounding the compressed norm by
the full norm alone would fail. The compressed estimate instead uses the
spatial support, and its estimate is correct.

From the derivative estimate for \(r\ge bm\) and contractivity of the
two projection symbols elsewhere, we obtain \[
 \|\Delta(k)\|\le C\min(1,m/r)
\] globally, with the harmless value of the right hand side at the
origin taken to be 1. This follows also in the intermediate strip
\(m<r<bm\) by enlarging \(C\). Let \(f(k)=\widehat{J_Rv}(k)\) for any
unit \(v\in\mathcal H_R\). Then \(\int |f|^2d\mu=1\) and
\(\sup_k |f(k)|^2\le |D_R|\) by vector Cauchy--Schwarz over physical
sites, without an extra two-orbital factor.

The exact compressed quadratic form is \(\int f^*\Delta f\,d\mu\). On
\(r\ge R^{-1}\) its absolute contribution is at most
\(CmR\int |f|^2d\mu\le CmR\). On the complementary cone disk use the
uniform bound on \(|f|^2\), and split the radial integral at \(m\) (for
large \(R\), \(m<R^{-1}\)): \[
 \int_{r<R^{-1}}|f|^2\|\Delta(k)\|\,d\mu(k)
 \le C R^2\left[m^2+m(R^{-1}-m)\right]
 \le C mR .
\] The exact quadratic form therefore has absolute value at most \(CmR\)
for every unit vector on the actual disk. By self-adjointness, \[
 \delta_R=\|C_+-C_-\|\le CmR=O_J((\log R)^{-1/2}).
 \tag{E}
\] This holds uniformly with no assumption on the disk covariance
eigenbasis; the Fourier split is a mathematical estimate, not a
projector applied to the physical state. All boundary sites are included
in the support count.

\subsection{Square-root estimates without
inverses}\label{square-root-estimates-without-inverses}

There are two distinct square-root estimates. Treating either as an
ordinary Lipschitz bound in the covariances themselves at a spectral
endpoint would not be justified.

\subsubsection{Rectangular-factor Hilbert--Schmidt
lemma}\label{rectangular-factor-hilbertschmidt-lemma}

Let \(U,V\) be maps from the same finite-dimensional domain to a Hilbert
space. Restrict the codomain to the span of their two ranges; this is
finite-dimensional and does not change any of the relevant norms. Form
Hermitian dilations \[
 X_U=\begin{pmatrix}0&U^*\\U&0\end{pmatrix},\qquad
 X_V=\begin{pmatrix}0&V^*\\V&0\end{pmatrix}.
\] Their absolute values are
\(\operatorname{diag}((U^*U)^{1/2},(UU^*)^{1/2})\), and similarly for
\(V\). If \(X,Y\) are Hermitian with eigenbases \(u_i,v_j\), the
mixed-basis matrix entries of \(f(X)-f(Y)\) are
\((f(x_i)-f(y_j))\langle u_i,v_j\rangle\). With \(f(x)=|x|\), each entry
is bounded in modulus by the corresponding bound for \(X-Y\). Summing
squares gives \(\||X_U|-|X_V|\|_2^2\le\|X_U-X_V\|_2^2\). Keeping only
the first diagonal-block cost proves \[
 \| (U^*U)^{1/2}-(V^*V)^{1/2}\|_2^2
 \le2\|U-V\|_2^2 .
\] This is a Hilbert--Schmidt inequality with constant 2 on
\textbf{squared} norms, not an operator-Lipschitz assertion for absolute
value. It covers exactly rank-deficient factors.

With \(U=P_{+m}J_R,V=P_{-m}J_R\), the two \(U^*U,V^*V\) are the physical
compressed covariances, by the \emph{full} projection identities. The
norm of \(U-V\) is precisely the endpoint cost in (B) when squared in
HS. The same statement for complements follows from
\((1-P_{\pm m})^2=1-P_{\pm m}\) and \(J_R^*J_R=1\). Therefore \[
 S_R:=\|\sqrt{C_+}-\sqrt{C_-}\|_2^2+
        \|\sqrt{1-C_+}-\sqrt{1-C_-}\|_2^2
       \le4\mathcal T_R .
 \tag{F}
\] Each summand is bounded by \(2\mathcal T_R\). This gives the factor
four; there is no extra dimension or particle-number factor. We are not
attempting to optimize this sufficient coefficient.

\subsubsection{Operator-norm square-root
lemma}\label{operator-norm-square-root-lemma}

For positive \(A,B\) with \(\|A-B\|\le\delta\), the two order
inequalities \(A\le B+\delta1\) and \(B\le A+\delta1\) imply, using
operator monotonicity of the square root, \[
 -\sqrt{\delta}\,1\le\sqrt A-\sqrt B\le\sqrt{\delta}\,1.
\] For completeness, monotonicity follows from the positive
resolvent-integral formula
\(\sqrt A=\pi^{-1}\int_0^\infty u^{-1/2}A(A+u1)^{-1}\,du\); for \(u>0\),
inverse order gives order for \(A(A+u1)^{-1}=1-u(A+u1)^{-1}\). The
scalar inequality \(\sqrt{x+\delta}-\sqrt x\le\sqrt\delta\) in the
eigenbasis of \(A\) or \(B\) gives the remaining bound. The integral and
inequality apply to positive semidefinite matrices, including zero
eigenvalues. In particular no covariance inverse at \(u=0\) is used.

Apply to \(C_+,C_-\) and \(1-C_+,1-C_-\) with \(\delta_R\) in (E). This
gives \[
 \|\sqrt{C_+}-\sqrt{C_-}\|^2+
 \|\sqrt{1-C_+}-\sqrt{1-C_-}\|^2\le2\delta_R .
 \tag{G}
\] The bound is small in operator norm but dimension-independent. Both
(F),(G) are physical square-root estimates at the actual matrices, not
statements that approximate either by a full-rank covariance. The
estimates persist arbitrarily close to either spectral endpoint.

\subsection{The full-disk affinity
determinant}\label{the-full-disk-affinity-determinant}

Let \(C,D\) be any two positive contractions on the same
\(n_R\)-dimensional one-body space. Their gauge-invariant quasifree
states are denoted \(\rho_C,\rho_D\). We must treat both noncommuting
covariances and zero/one eigenvalues.

First suppose \(0<C,D<1\). In the eigenbasis of \(C\), the density
operator is diagonal in occupations, with the probability of the
occupied subset \(I\) given exactly by
\(\prod_{i\in I}c_i\prod_{i\notin I}(1-c_i)\). Wick's rule for the
diagonal covariance and uniqueness of the state from CAR monomials give
this expression. Consequently, using
\(\Gamma(L)=\bigoplus_{p=0}^{n_R}\wedge^p L\), \[
 \rho_C=\det(1-C)\Gamma(C(1-C)^{-1}),\qquad
 \sqrt{\rho_C}=\det(1-C)^{1/2}
                   \Gamma((C(1-C)^{-1})^{1/2}).
\] The same formula for \(D\) is written in the \emph{same} underlying
Fock space without assuming a common eigenbasis. Exterior-power
multiplication gives \(\Gamma(X)\Gamma(Y)=\Gamma(XY)\), and summing the
principal minors gives \(\operatorname{Tr}\Gamma(X)=\det(1+X)\), valid
even for a nonnormal product. Thus with \(X=(C(1-C)^{-1})^{1/2}\),
\(Y=(D(1-D)^{-1})^{1/2}\), \[
 \operatorname{Tr}\sqrt{\rho_C}\sqrt{\rho_D}
 =\det(1-C)^{1/2}\det(1-D)^{1/2}\det(1+XY)
 =\det\big(\sqrt C\sqrt D+\sqrt{1-C}\sqrt{1-D}\big).
 \tag{H}
\] Indeed the last determinant matrix equals
\(\sqrt{1-C}(1+XY)\sqrt{1-D}\), using only commutation with the
\emph{same} covariance in each factor. Reordering \(\sqrt C\) with
\(\sqrt D\) inside the matrix is not needed. The result is an affinity,
not a determinant formula identifying the Uhlmann fidelity.

\textbf{Endpoint audit:} for \(C\) with any exact 0 or 1 eigenvalues,
its eigenbasis occupation probabilities above are still meaningful, with
deterministic vacancy or occupancy for those modes. Although the inverse
formula is not used directly there, define
\(C_\epsilon=(1-2\epsilon)C+\epsilon1\) for \(0<\epsilon<1/2\),
similarly for \(D_\epsilon\). At each fixed \(R\), \(C_\epsilon\) has
the same eigenvectors as \(C\) and occupation probabilities converge
component by component, so \(\rho_{C_\epsilon}\to\rho_C\) in trace norm
in that finite Fock space. The same holds for \(D_\epsilon\) in its own
fixed eigenbasis. Matrix square roots and determinants are continuous in
finite dimension, hence (H) holds at the original \(C,D\) after taking
\(\epsilon\downarrow0\) with \(R\) fixed.

Crucially, (H) is then an \textbf{exact identity} at every original
finite disk. We never fix a positive \(\epsilon\) as \(R\to\infty\),
exchange a limit with an uncontrolled regularization error, approximate
endpoint occupation probabilities by nonzero ones in the physical model,
or require spectral gap uniformity. Alternatively the same continuity
follows from finite Wick expectations of CAR monomials. This is an
algebraic identity proof, not a spectral cutoff used to get the result.

The determinant is nonnegative real because the trace of the product of
two positive square roots is nonnegative real. In particular when
\(C,D\) are noncommuting the appropriate determinant can have a
non-Hermitian matrix argument; positivity comes from the trace identity,
not from individual eigenvalue signs of that matrix.

\subsection{Operator-norm smallness plus summed losses: untruncated
product}\label{operator-norm-smallness-plus-summed-losses-untruncated-product}

Use the auxiliary doubled-space isometries \[
 V_\pm=\begin{pmatrix}\sqrt{C_\pm}\\\sqrt{1-C_\pm}\end{pmatrix},
 \qquad V_\pm^* V_\pm=1,\qquad M=V_+^*V_-.
\] Equation (H) gives \(\det M=\mathcal A_R\). To avoid incorrectly
diagonalizing \(M\) as a Hermitian matrix, consider its singular-value
product: \[
 M^*M=1-K,\quad
 K=V_-^*(1-V_+V_+^*)V_-=B^*B,\quad
 B=(1-V_+V_+^*)(V_--V_+).
\] The expression for \(B\) is exact since \((1-V_+V_+^*)V_+=0\). Thus
\(0\le K\le1\), with the two estimates \[
 \operatorname{Tr}K=\|B\|_2^2\le \|V_--V_+\|_2^2=S_R\le4\mathcal T_R,
 \qquad
 \kappa_R:=\|K\|\le \|V_--V_+\|^2\le2\delta_R.
 \tag{I}
\] The vertical stacking gives equality for the sum of squared HS norms
and the upper bound by the sum of squared operator norms. The two
inequalities in (I) have different purposes. Small maximum loss does not
bound the sum by itself in the growing dimension; a bounded sum does not
rule out one loss equal to 1. Both are actually available, and for large
\(R\), \(\kappa_R<1/2\) uniformly on \(J\), so every singular value of
\(M\) is strictly positive irrespective of whether either covariance has
exact endpoint eigenvalues.

Let \(x_i\) be all eigenvalues of \(K\), including every physical mode's
contribution. Then \(\mathcal A_R^2=\det(1-K)\). Independently of
\(n_R\), the complete scalar log remainder satisfies \[
 0\le\sum_i[-\log(1-x_i)-x_i]
 \le\frac{1}{2(1-\kappa_R)}\sum_i x_i^2
 \le\frac{\kappa_R}{2(1-\kappa_R)}\operatorname{Tr}K .
\] Indeed the Taylor series tail at \(x_i\ge0\) is bounded by
\(\sum_{j\ge2}x_i^j/2\), and \(x_i^2\le\kappa_R x_i\). Thus under
(D),(E),(I) the summed Taylor remainder tends to zero; no growing-rank
error factor has been lost. In particular the slightly weaker bound used
by R03 follows directly by \(-\log(1-x)\le x/(1-\kappa_R)\): \[
 -\log\mathcal A_R^2
 \le\frac{4\mathcal T_R}{1-2\delta_R}
 \le4t^2+
 O_J\left((\log R)^{-1/2}+\frac{\log\log R}{\log R}\right).
 \tag{J}
\] The denominator is positive uniformly for all sufficiently large
\(R\). One can choose a single nonnegative error upper bound \(\eta_R\)
of the displayed order independent of \(t\). No claim that
\(\operatorname{Tr}K\to4t^2\) follows from this proof: it is only
bounded above by \(4t^2+o(1)\). The determinant has no hidden local
eigenvalue-gap assumption, and the trace term is not asserted to give a
sharp coefficient.

This proves (A) with all modes kept's affinity bound.

\subsection{Precise connection to the physical trace
distance}\label{precise-connection-to-the-physical-trace-distance}

We verify the suggested purification in ordinary finite CAR terms,
including the locality issue. Let
\(\mathcal K=\mathcal H_R\oplus\mathcal H_R\), with the first copy
physical. On \(\wedge\mathcal K\), the Slater vector obtained by taking
the wedge of the columns of \(V_+\) in a fixed ordered disk basis is
normalized because those columns are orthonormal. Its one-particle
covariance is \(V_+V_+^*\). The analogous statement holds for \(V_-\).
Their upper-left covariance blocks are exactly \(C_+,C_-\). Since a
Slater state has gauge-invariant Wick correlations, the restrictions to
the first disk CAR algebra are the physical quasifree states
\(\rho_+,\rho_-\).

The fact that the total auxiliary Slater vectors each have exactly
\(n_R\) particles does not force their physical restrictions to have
sharp particle number; the complementary disk is entangled and is traced
out. More explicitly, order the physical basis vectors before all
auxiliary basis vectors. Under the standard occupation-basis
identification of Fock spaces, each physical annihilation operator is
its physical matrix tensored with the identity (the parity signs needed
for the auxiliary operators do not affect this subalgebra). Hence the
restriction to the physical CAR algebra is the ordinary partial trace
over the auxiliary Fock factor. This also treats the odd physical CAR
monomials, whose expectations vanish by gauge invariance. No extra
copies of the physical state, measurements on the complement, or ability
to prepare the displayed auxiliary states in the experimental apparatus
are assumed.

The wedge inner product of these vectors is \(\det M\), by the Gram
determinant identity applied to the two ordered occupied frames. Their
pure-state half trace distance is \(\sqrt{1-|\det M|^2}\); this is
obtained by diagonalizing the difference of two rank-one projections on
their at-most-two-dimensional joint span. The exact physical distance
cannot increase under partial trace: equivalently every physical effect
\(0\le E\le1\) acts as \(E\otimes1\) on the purification, and the larger
variational supremum bounds the physical one. Therefore \[
 D_R^{\rm opt}(t)
 \le\sqrt{1-|\det M|^2}=\sqrt{1-\mathcal A_R^2}.
 \tag{K}
\] This is solely an upper bound on the physical distance; the auxiliary
measurement is not part of any attainable experiment. The purification
overlap is not asserted to be an Uhlmann maximizing overlap.
Independently,
\(|\operatorname{Tr}(\sqrt{\rho_+}\sqrt{\rho_-})|\le \|\sqrt{\rho_+}\sqrt{\rho_-}\|_1\)
implies \(F_R\ge\mathcal A_R^2\). Do not interchange these two
quantities as equal in general.

Combining (J),(K) proves (A). The uniform strictly subunit upper
envelope follows because \(t\le T<\infty\); for instance for
sufficiently large \(R\) it is bounded above by
\(\sqrt{1-e^{-(4T^2+1)}}<1\). Equal-prior optimum error thus has the
pointwise asymptotic lower bound \[
 \liminf_{R\to\infty}p_{\rm err}^{\rm opt}(t)
 \ge \tfrac12(1-\sqrt{1-e^{-4t^2}}).
\] Here \(p_{\rm err}^{\rm opt}=(1-D_R^{\rm opt})/2\) is the standard
binary-effect variational identity in the finite physical algebra. Its
use does not assert hardware implementation of the optimizer.

\section{Ordered optimum at small signed
mass}\label{add0848-ordered-optimum-at-small-signed-mass}

Freeze \[
 h_s(k)=d_s(k)\cdot\sigma,\quad
 d_s=(\sin k_1,\sin k_2,2-\cos k_1-\cos k_2+s),
 \quad k\in\mathbb T^2=[-\pi,\pi)^2
\] on the unit-spacing infinite square lattice with two physical
orbitals, \(d\mu=d^2k/(2\pi)^2\). The negative-band projection is
\(P_s(k)=(1-n_s(k)\cdot\sigma)/2\) with \(n_s=d_s/|d_s|\);
\(Q_s=1-P_s\). The isolated zero at \(s=0,k=0\) has measure zero. The
physical sample is the finite CAR algebra of a single disk
\(D_R=\{x\in\mathbb Z^2:|x|\le R\}\), not periodic finite-volume Bloch
modes. If \(J_R\) is zero extension and \(\Pi=J_RJ_R^*\), the actual
compressed covariance is \(C_s=J_R^*P_sJ_R\). Denote its gauge-invariant
quasifree density by \(\rho_s\). Neither \(C_s\) nor \(1-C_s\) is
assumed invertible or a projection.

At \(m=t/(R\sqrt{\log R})\), with \(t>0\) fixed for the large-\(R\)
limit, define \[
 d_R(t)=\tfrac12\|\rho_{+m}-\rho_{-m}\|_1,\quad
 d_-(t)=\liminf_{R\to\infty}d_R(t),\quad
 d_+(t)=\limsup_{R\to\infty}d_R(t).
\]

\textbf{Ordered small-signal theorem.} \[
 \boxed{\displaystyle
 \lim_{t\downarrow0}\frac{d_-(t)}t
 =\lim_{t\downarrow0}\frac{d_+(t)}t=\frac1{\sqrt2}.}
 \tag{A}
\] The conclusion uses the two inner envelopes and does not assert a
fixed-amplitude inner limit.

\subsection{Exact tangent identity on the
disk}\label{add0848-exact-tangent-identity-on-the-disk}

For \(s\ne0\) small, differentiability in \(s\) holds for the bounded
full projection since its band energy is everywhere positive.
Differentiating \(P_s^2=P_s\) gives \(P_s\dot P_sP_s=0\) and
\(Q_s\dot P_sQ_s=0\). Thus with \[
 K_s=[\dot P_s,P_s],\qquad K_s^*=-K_s,
\] one checks \([K_s,P_s]=\dot P_s\) exactly. Define the finite-rank
anti-Hermitian operator \[
 L_s=K_s-(1-\Pi)K_s(1-\Pi)
    =K_s\Pi+\Pi K_s(1-\Pi).
 \tag{B}
\] The removed operator has zero multiplication by \(J_R^*\) on the left
and \(J_R\) on the right. Its commutator with \emph{any} \(P_s\), after
compression on both sides, vanishes. Hence \[
 J_R^*[L_s,P_s]J_R=\dot C_s .
\] This identity does not imply that the finite flow generated by
\(L_s\) yields the true compression at \(s+\epsilon\) for nonzero
\(\epsilon\); only its derivative at zero increment is used.

The Hermitian finite-rank \(G_s=iL_s\) gives a bounded quadratic
\(d\Gamma(G_s)\) in the full CAR algebra (diagonalize its
finite-dimensional range and use bounded creation and annihilation
operators for its normalized, possibly spatially extended \(\ell^2\)
vectors). No physical measurement of this extended operator is proposed.
The flow \(e^{-i\epsilon d\Gamma(G_s)}\) is number conserving and acts
by \(e^{\epsilon L_s}\) on the one-body state covariance. The resulting
quasifree state's restricted covariance derivative equals \(\dot C_s\).
Since all local, gauge-invariant Wick expectations are finite
polynomials of matrix elements of \(C_s\), and the other CAR monomials
have zero expectation when number nonconserving, the derivatives agree
on a spanning set of the full finite disk algebra. Thus for every fixed
disk effect \(E\), \[
 \partial_s\operatorname{Tr}(\rho_s E)
   =i\,\omega_s([d\Gamma(G_s),E])
\] (up to an immaterial opposite convention for the one-body
automorphism). This is an exact derivative identity on disk effects even
if \(C_s\) has eigenvalues 0 or 1. No inverse covariance or
relative-density operator derivative has been invoked.

For \(0\le E\le1\), centered Cauchy--Schwarz for the full state yields
\[
 |\omega_s([d\Gamma(G_s),E])|
 \le2\sqrt{\operatorname{Var}_{s}E}\,
       \sqrt{\operatorname{Var}_{s}d\Gamma(G_s)}
 \le\sqrt{\operatorname{Var}_{s}d\Gamma(G_s)} .
\] Indeed \(E^2\le E\) gives \(\operatorname{Var}E\le1/4\), so no
extraneous factor of 2 remains. The quasifree Wick identity for
finite-rank \(G_s=G_s^*\) in the full pure state gives \[
 \operatorname{Var}_s d\Gamma(G_s)=\operatorname{Tr}(P_sG_sQ_sG_s)
                               =\|Q_s L_sP_s\|_2^2 .
\] This is the full-state variance appropriate to the auxiliary
derivative bound. It is not the variance of an incorrectly pure disk
state.

For a fixed finite disk the entries of \(C_s\) are continuous at \(s=0\)
by pointwise almost-everywhere convergence and the uniform bound on
\(P_s(k)\). The density matrices are then continuous in trace norm at
that fixed \(R\) (finite CAR polynomials determine all their entries).
Integrate the derivative on \([-m,-\varepsilon]\) and
\([\varepsilon,m]\), use this continuity to bridge \(s=0\), and send
\(\varepsilon\downarrow0\). The bounds in the next sections are
integrable, even as \(s\to0\). Take the supremum over \(0\le E\le1\)
after integrating; for a traceless Hermitian difference this supremum in
absolute value equals its half trace norm. Substituting (B) yields \[
 \begin{split}
 d_R(t)&\le\int_{-m}^{m}\|Q_s L_sP_s\|_2\,ds\\
 &\le\int_{-m}^{m}\left[\|Q_sK_s\Pi\|_2+
                              \|\Pi K_s(1-\Pi)\|_2\right]ds.
 \end{split}
 \tag{C}
\] The second line uses right multiplication by \(P_s\) and the left
contraction \(Q_s\); no equality is claimed for the full norm of the
truncated generator. In particular, (C) is a \emph{finite difference}
bound integrated along the actual physical mass path, not an estimate of
a derivative at the critical mass extrapolated over an \(R\)-dependent
interval.

\subsection{Bulk coefficient and signed mass
integral}\label{add0848-bulk-coefficient-and-signed-mass-integral}

Let \(r=\operatorname{dist}_{\mathbb T^2}(k,0)\) and \(E_0=|d_0|\).
Locally the sine and cosine expansions give \(E_0^2=r^2+O(r^4)\),
\((n_0)_z=O(r)\). The only zero is the origin, since both sine
components must vanish and the third at \(s=0\) can vanish there only
for \(\cos k_1=\cos k_2=1\).

A uniform small-\(s\) cone lower bound is
\(|d_s(k)|\ge c\sqrt{r^2+s^2}\). In fact the sine components bound
\(r\); the third component is \(s+O(r^2)\). If \(|s|\ge 2C r^2\) it
controls \(|s|\) up to a factor two; otherwise
\(|s|\lesssim r^2\lesssim r\), so the sine bound suffices. Away from the
fixed cone neighborhood, compactness gives a uniform positive energy for
sufficiently small \(|s|\).

Differentiate \[
 \dot n_s=(e_z-(n_s)_z n_s)/|d_s| .
\] Then \(|\dot n_s|\le C/\sqrt{r^2+s^2}\) locally. In the annulus
\(b|s|\le r\le r_0\) with sufficiently large fixed \(b\) and small fixed
\(r_0\), \(|d_{s'}|\ge c r\) for all \(|s'|\le|s|\), whence
\(|\partial_{s'}^2 n_{s'}|\le C/r^2\). Thus \[
 |\dot n_s|^2=(1-(n_0)_z^2)/E_0^2+O(|s|/r^3)
            =r^{-2}+O(1)+O(|s|/r^3).
\] The error integrals are bounded:
\(O(|s|\int_{b|s|}^{r_0}r^{-2}dr)=O(1)\). The inner disk contributes
\(O(\int_0^{b|s|}r/(r^2+s^2)dr)=O(1)\). The fixed exterior is uniformly
bounded. Actual Haar measure gives \[
 \int |\dot n_s|^2\,d\mu=\frac{1}{2\pi}\log(1/|s|)+O(1).
 \tag{D}
\] This does not delete modes closer than the mass scale, nor treat the
massless derivative as integrable there.

Pauli algebra gives \(\dot P_s=-\dot n_s\cdot\sigma/2\),
\(K_s=i(\dot n_s\times n_s)\cdot\sigma/2\). Since \(\dot n_s\perp n_s\),
\(K_s\) is an off-diagonal matrix in the physical band basis. More
explicitly \(\dot P_s^2=(|\dot n_s|^2/4)1_2\), and
\(Q_sK_sP_s=Q_s\dot P_sP_s\) has squared magnitude \(|\dot n_s|^2/4\) as
a map from one occupied band to one empty band. Therefore \[
 \operatorname{tr}(K_s^*Q_sK_s)=|\dot n_s|^2/4 .
\] The full \(\|K_s(k)\|_{\rm HS_2}^2=|\dot n_s|^2/2\) would incorrectly
double the leading cost if used instead of the \(Q_sK_s\) block.
Applying Parseval in the site-orbital basis on the disk, \[
 \|Q_sK_s\Pi\|_2^2
 =|D_R|\int\operatorname{tr}(K_s^*Q_sK_s)d\mu
 =\frac{|D_R|}{8\pi}\log(1/|s|)+O(|D_R|).
 \tag{E}
\] Both internal orbitals are already summed by the two-dimensional
matrix trace. There is one cone; no doubling from a second sample.

The elementary lattice count \(|D_R|=\pi R^2+O(R)\) follows by
thickening with unit lattice cells; the boundary area error is \(O(R)\).
Put \(s=mu\) on the positive half of the mass interval. The integral of
\(\log(1/u)\) over \(0<u<1\) is 1; Jensen gives an upper bound
\(m\sqrt{\log(1/m)+C+1}\) for the integral of \(\sqrt{\log(1/s)+C}\).
The lower bound \(m\sqrt{\log(1/m)-C}\) follows by its minimum at
\(s=m\). Both signs have the same leading term (D) with uniform errors.
This proves \[
 \int_{-m}^{m}\|Q_sK_s\Pi\|_2\,ds
 =\frac{2mR}{\sqrt8}\sqrt{\log(1/m)}(1+o(1))
 \longrightarrow t/\sqrt2 .
\] Here \(mR=t/\sqrt{\log R}\),
\(\log(1/m)=\log R+\frac12\log\log R-\log t\). This remains a statement
at every fixed \(t>0\), not a uniform small-\(t\) replacement of the
finite difference.

\subsection{Control of the boundary
terms}\label{add0848-control-of-the-boundary-terms}

The other term in (C) needs more than approximate translational
invariance of a large disk. Keep the actual spatial projection \(\Pi\)
and use the auxiliary parameter \(0<\gamma<1\), \(a_b=R^{-\gamma}\),
with a fixed smooth scalar radial transition on \([a_b,2a_b]\) about the
origin. It is periodically extended and equals one away from that cone
disk. Split \(K_s=K_s^{\rm hi}+K_s^{\rm lo}\) using that cutoff, without
modifying the physical state. For fixed \(\gamma,t\), eventually
\(m\ll a_b\), uniformly on \(0<|s|\le m\).

On the support of the high factor the symbol bounds are
\(\|K_s(k)\|_{\rm HS_2}\le C/r\),
\(\|\nabla_k K_s(k)\|_{\rm HS_2}\le C/r^2\): differentiate the explicit
formula preceding (E), use bounded \(k\)-derivatives of \(d_s\),
\(|d_s|\asymp r\), and \(\|\nabla n_s\|\le C/r\). On the transition ring
the derivative of the cutoff adds \(Ca_b^{-1}r^{-1}\le Cr^{-2}\). Thus
\[
 \|K_s^{\rm hi}\|_{L^2(d\mu)}^2\le C(1+\log(1/a_b)),\qquad
 \|\nabla K_s^{\rm hi}\|_{L^2(d\mu)}^2\le Ca_b^{-2}.
\] All symbol norms in these two estimates are two-orbital HS norms.

Let \(N_R(z)=\#\{x\in D_R:x-z\notin D_R\}\). At \(z=0\) it vanishes. For
nonzero lattice \(z\) with \(|z|\le R\), the sites lie in an inner strip
of width \(|z|\) about the disk boundary. Thickening the strip by unit
cells gives a count at most \(CR(|z|+1)\le C'R|z|\). For \(|z|\ge R\)
the disk area bound also gives \(CR|z|\). Hence for the periodic Fourier
hopping kernel \(k_s^{\rm hi}(z)\) the exact count and Parseval imply \[
 \begin{split}
 \|\Pi K_s^{\rm hi}(1-\Pi)\|_2^2
 &=\sum_z N_R(z)\|k_s^{\rm hi}(z)\|_{\rm HS_2}^2\\
 &\le CR\left(\sum_z\|k_s^{\rm hi}(z)\|_{\rm HS_2}^2\right)^{1/2}
         \left(\sum_z |z|^2\|k_s^{\rm hi}(z)\|_{\rm HS_2}^2\right)^{1/2}\\
 &\le CR a_b^{-1}\sqrt{1+\log(1/a_b)} .
 \end{split}
\] The sign convention for \(z\) is immaterial in the bound. No
assumption about disk eigenmodes or artificial periodic boundary
conditions enters. For the low part, bounding the full one-endpoint norm
and using the energy lower bound gives \[
 \|\Pi K_s^{\rm lo}(1-\Pi)\|_2^2
 \le |D_R|\int_{r\le2a_b}\|K_s^{\rm lo}(k)\|_{\rm HS_2}^2d\mu
 \le C R^2(1+\log(a_b/|s|)).
\] The logarithm comes from \(\int_0^{2a_b}r/(r^2+s^2)dr\). It is
retained, not declared bounded uniformly for all \(s\) down to zero.

After taking square roots and integrating over both mass signs, the high
part is at most \(C_t R^{(\gamma-1)/2}(\log R)^{-1/4}\) for each fixed
\(\gamma<1\); it tends to zero. The low part is bounded by
\(C mR\sqrt{2+\log(a_b/m)}\), by the same \(u\)-integration and Jensen
argument as in section 3. Its limsup is at most \(C t\sqrt{1-\gamma}\).
Constants here are controlled by the fixed transition shape and the
fixed Bloch symbol; they can be chosen independent of \(\gamma\) once
\(m\ll a_b\le1\) holds. In particular an unknown divergent constant as
\(\gamma\uparrow1\) is not hiding in the last step.

For every fixed \(\gamma<1\), use (C) and take \(R\to\infty\) at fixed
\(t\); only after that, take the infimum over \(\gamma\), or
equivalently send \(\gamma\uparrow1\) in the upper bound. The physical
generator in (B) and distance do not depend on this auxiliary choice.
Thus \[
 d_+(t)\le t/\sqrt2,\qquad t>0.
 \tag{F}
\] No uniform-in-\(R\) finite difference linearization, no hidden
\(R\)-dependent cutoff sequence at a critical exponent, and no
uncontrolled mixed-mode cost are used. The only divergent tangent region
is integrated in \(s\) over its exact physical signed interval. Local
covariance eigenvalues close to 0 or 1 never appear in a denominator.
The derivative estimate is directly for trace distance through all disk
effects, not a conversion of QFI into an equality for trace distance.

\subsection{Two local quadratures: means and ordered
covariance}\label{add0848-two-local-quadratures-means-and-ordered-covariance}

Fix the same real-quadrature construction: a nonzero nonnegative
\(w\in C_c^\infty(\mathbb R^2)\) supported within radius \(\rho<1\),
\(0<\alpha<\beta<1\), \(a=R^{-\alpha}\), \(N=\lfloor R^\beta\rfloor\),
and \(W_R=w(x/R)1_2\). Let \(I_j=\int w^j\), \(S_j(R)=\sum_x w(x/R)^j\)
for \(j=1,2\), so \(S_j/R^2\to I_j>0\). The cutoff \(\chi\) is fixed,
real, smooth, zero on \([0,1]\), one on \([2,\infty)\). The exact ideal
factors and their polynomial representatives are \[
 F_\pm(k)=\chi(E_0/a)E_0^{-1/2}P_\pm^0(k),\qquad
 G_+=p_+(h_0),\quad G_-=p_+(-h_0)
\] with \(P_\pm^0=(1\pm n_0\cdot\sigma)/2\) and \(p_+\) the real
Chebyshev polynomial used above. The two physical Hermitian matrices are
\[
 T_R=G_+W_R\sigma_zG_-,\qquad
 X_R^{(1)}=T_R+T_R^*,\qquad Y_R^{(1)}=i(T_R-T_R^*).
 \tag{G}
\] The two band factors commute neither with the window nor with
\(\sigma_z\) in general. The indicated order is therefore fixed.
Self-adjointness of the factor functions and commutation of the scalar
window with \(\sigma_z\) give exactly the stated adjoint term. As
\(h_0\) is nearest-neighbor, each polynomial factor has displacement
range at most \(N\). Both endpoints of every term in (G) are within
\(\rho R+N<R\) for large \(R\). Thus they are operators on the original
finite disk and there is no enlargement for the physical lower bound.

\subsubsection{Polynomial error in all required
norms}\label{add0848-polynomial-error-in-all-required-norms}

On a fixed interval \([-D,D]\) containing the spectrum, define
\(f_{+,a}(x)=\chi(x/a)x^{-1/2}\) for \(x>0\), zero otherwise. For any
fixed integer \(j>1\), derivatives of the even periodic function
\(f_{+,a}(D\cos\theta)\) have supremum bounded by \(C_ja^{-1/2-j}\).
This uses smoothness and the flat zero neighborhood at \(x=0\); no
energy inverse at zero is evaluated. Integration by parts \(j\) times in
its cosine coefficients gives degree-\(N\) uniform truncation error \[
 \epsilon_R\le C_ja^{-1/2-j}N^{1-j}.
\] Since its power of \(R\) is \(\alpha/2+\beta-j(\beta-\alpha)\), the
actual truncation sequence satisfies \(\epsilon_R=O_M(R^{-M})\) for any
fixed \(M\). There is no stronger restriction than \(\beta>\alpha\). The
spectral calculus gives the same norm error for \(G_\pm-F_\pm\), whose
ideal factors have norm \(O(a^{-1/2})\). Telescoping the two-factor
products then gives a super-algebraic error in operator, HS, and trace
norms, since \(\|W_R\|=O(1),\|W_R\|_2=O(R),\|W_R\|_1=O(R^2)\). In
particular the same error estimate holds for the imaginary quadrature as
the real one. The ideal filters used in the calculation may be nonlocal;
only the actual polynomial operators (G) are measured.

\subsubsection{Diagonal Pauli algebra, signs and
mean}\label{add0848-diagonal-pauli-algebra-signs-and-mean}

For the ideal form, the diagonal-in-momentum symbol (after removing the
scalar window transfer) of \(X^{(1)}\) is \(B_x=g b_x\cdot\sigma\) and
of \(Y^{(1)}\) is \(B_y=g b_y\cdot\sigma\), where \[
 g=\chi(E_0/a)^2/E_0,\quad b_x=e_z-(n_0)_z n_0,\quad b_y=e_z\times n_0.
\] Check the second sign explicitly:
\(i(P_+^0\sigma_zP_-^0-P_-^0\sigma_zP_+^0)=i[P_+^0,\sigma_z]=(e_z\times n_0)\cdot\sigma\).
Therefore \(b_x\cdot b_y=0\), \(|b_x|^2=|b_y|^2=1-(n_0)_z^2\), and
\(b_x\times b_y=-(1-(n_0)_z^2)n_0\).

Because \(d_s=E_0 n_0+s e_z\), one has \(n_s\cdot b_y=0\) and
\(n_s\cdot b_x=s(1-(n_0)_z^2)/E_s\), where \(E_s=|d_s|\). Thus the exact
ideal mean of \(Y\) is zero and that of \(X\) is \[
 -s S_1(R)\int\frac{\chi(E_0/a)^2(1-(n_0)_z^2)}{E_0E_s}\,d\mu .
\] For \(s=\pm m\), \(|s|/a\to0\), and on the cutoff support
\(E_0/E_s=1+O(m/a)\) uniformly in both signs. The integral with \(E_s\)
replaced by \(E_0\), or with the fourth rather than second power of
\(\chi\), equals \((2\pi)^{-1}\log(1/a)+O(1)\). The fixed cone annulus
calculation uses \(r^{-2}+O(1)\) and physical radial measure, while the
transition region has bounded logarithmic width. The polynomial mean
errors are super-algebraic by the trace-norm bound just proved.

\subsubsection{The full complex covariance and its imaginary
sign}\label{add0848-the-full-complex-covariance-and-its-imaginary-sign}

For any self-adjoint matrices \(A,B\) of finite rank, the exact centered
ordered quadratic covariance in the full state equals
\(\operatorname{Tr}(P_s A Q_s B)\). For actual disk operators this is
also the true mixed disk covariance by compressing both one-body
factors, giving \(\operatorname{Tr}_{\mathcal H_R}(C_s A(1-C_s)B)\).
This explains why one must not replace the disk contraction by a
projection. For the frozen diagonal matrices, \[
 \begin{split}
 \operatorname{tr}(P_s B_x Q_s B_x)
 &=g^2(1-(n_0)_z^2)
      [1-s^2(1-(n_0)_z^2)/E_s^2],\\
 \operatorname{tr}(P_s B_y Q_s B_y)
 &=g^2(1-(n_0)_z^2),\\
 \operatorname{tr}(P_s B_x Q_s B_y)
 &=i g^2(1-(n_0)_z^2)(n_s\cdot n_0).
 \end{split}
 \tag{H}
\] To check the last line,
\(\operatorname{tr}P_s(a\cdot\sigma)(b\cdot\sigma)=a\cdot b-i n_s\cdot(a\times b)\);
subtract \(\operatorname{tr}(P_s A P_s B)=(n_s\cdot a)(n_s\cdot b)\) for
the intervening \(Q_s\). The mixed dot products vanish, and the cross
product has the negative orientation just calculated; this produces
\(+i\), not \(-i\). The reverse ordered covariance is its conjugate. On
the filter support \(n_s\cdot n_0=1+O(m/a)\), which suffices.

\subsubsection{The two-momentum comparison, including transfer
tails}\label{add0848-the-two-momentum-comparison-including-transfer-tails}

The exact multiplication kernel of the window is
\(\widehat w_R(q)=\sum_x w(x/R)e^{-iq\cdot x}\), a periodic lattice
function, \(q\) represented on the fundamental square. Parseval and the
first-difference identity imply \(\|\widehat w_R\|_2^2=S_2\) and
\(\||q|\widehat w_R\|_2=O(1)\), since the sum of squared
nearest-neighbor differences of \(w(x/R)\) is \(O(1)\) and
\(|q_j|\le(\pi/2)|1-e^{iq_j}|\). Repeated lattice summation by parts
gives \(|\widehat w_R(q)|\le C_L R^2(1+R|q|)^{-L}\); consequently the
tail norm for \(|q|>ba\) is \(O_K(R(Ra)^{-K})\) for arbitrary fixed
\(K\). This is the actual periodic kernel and includes all zone aliases.

For either quadrature the momentum kernel consists of two terms of the
form
\[
\widehat w_R(q)F_\pm(k)\sigma_zF_\mp(k-q),
\]
with coefficients of modulus one. We use the support bounds
\[
\|F_\pm(k)\|\le Cr^{-1/2},\qquad \|\nabla F_\pm(k)\|\le Cr^{-3/2}.
\]
The
cutoff transition derivative contributes \(a^{-1}r^{-1/2}\) only where
\(r\asymp a\), so it obeys the same bound. For \(|q|\le ba\) with
sufficiently small fixed \(b\), if the first factor in a summand is
nonzero, then \(r(k)\ge ca\) and the shortest torus path to \(k-q\)
stays at radius \(\ge r(k)/2\). If the first factor vanishes, both that
summand and its frozen version vanish. Along the path \(Q_s\) has
derivative \(O(r^{-1})\) by \(m\ll a\), so the derivative in the second
momentum of the full projected matrix amplitude
\[
 P_s(k)F_\pm(k)\sigma_zF_\mp(l)Q_s(l)
\]
is of order \(r(k)^{-2}\). This
includes the derivative of the \emph{actual} right projector, not just
the critical factor.

It follows that the small-transfer squared HS error per quadrature is
bounded by
\(C\int_{r\ge ca} r^{-4}d\mu\,\||q|\widehat w_R\|_2^2=O(a^{-2})\). For
larger transfer the exact and frozen amplitudes are \(O(a^{-1})\), with
negligible periodic tail as above, since \(Ra\to\infty\). The same proof
with \(P_s,Q_s\) omitted bounds the unprojected kernel error. These are
norm errors \(O(a^{-1})\) plus super-algebraic leakage; the proof does
not pay the sup derivative \(O(a^{-2})\) before momentum integration.

For the cross covariance, use the HS inner product of the projected
\(X,Y\) kernels in the correct order:
\[\operatorname{Tr}(P_s XQ_sY)=\langle P_sYQ_s,P_sXQ_s\rangle_{\rm HS}\]
with inner product conjugate-linear in the first argument. The frozen
inner product is \(S_2\) times the integral of (H); replacing both
factors by their exact versions has relative normalized error \(o(1)\)
by HS Cauchy--Schwarz and the \(O(a^{-1})\) freeze. This verifies that
the imaginary term is not lost by taking only absolute variances.

Set the normalization \[
 b_R=R\sqrt{\log R}\sqrt{\alpha I_2/(2\pi)},\qquad
 q_R=-d\Gamma(X_R^{(1)})/b_R,\quad
 p_R=-d\Gamma(Y_R^{(1)})/b_R.
\] For \(s=\pm m\) the preceding estimates give \[
 \begin{gathered}(\mathbb E q_R,\mathbb E p_R)\to(\pm\lambda,0),
 \quad \lambda=t\sqrt{\alpha/(2\pi)}\,I_1/\sqrt{I_2},\\
 (\operatorname{Cov}(L_j,L_k))_{j,k}\to
 \begin{pmatrix}1&i\\-i&1\end{pmatrix},\quad (L_1,L_2)=(q_R,p_R).\end{gathered}
 \tag{I}
\] Indeed \(b_R^2\sim S_2(2\pi)^{-1}\log(1/a)\), and
\(a^{-1}/b_R=o(1)\). The two minus signs preserve the \(+i\) ordered
cross covariance while the negative mean of \(X\) for positive mass
gives positive mean for \(q_R\). In particular the expectation of the
commutator tends to \(2i\). The full unprojected squared HS estimates,
from \(\operatorname{tr}B_{x,y}^2=2g^2(1-(n_0)_z^2)\) and the same
freeze, give \[
 \|q_R^{(1)}\|+\|p_R^{(1)}\|=O(a^{-1}/b_R)=o(1),\qquad
 \|q_R^{(1)}\|_2+\|p_R^{(1)}\|_2=O(1).
 \tag{J}
\] No joint classical normal law is substituted for (I); the nonzero
imaginary term is essential.

\subsection{Exact ordered determinant and noncommutative word
limits}\label{add0848-exact-ordered-determinant-and-noncommutative-word-limits}

To justify a bounded two-quadrature effect it is not sufficient to know
each single real linear combination's law separately. Ordered finite
products of their exponentials are required. We compute them.

For a fixed finite list \((u_j,v_j)\) let
\(A_j=u_jq_R^{(1)}+v_jp_R^{(1)}\) and \(U_{R,j}=e^{i d\Gamma(A_j)}\).
Denote \(P=P_s,Q=1-P_s\). The disk density is exactly the quasifree
density for its finite covariance \(C_s\). By exterior multiplication
and the identity \(\operatorname{Tr}\Gamma(B)=\det(1+B)\), or by Wick
principal minors, the ordered expectation is \[
 \omega_s(U_{R,1}\cdots U_{R,\ell})
 =\det[1+P(\prod_{j=1}^{\ell}e^{iA_j}-1)] .
 \tag{K}
\] The one-body exponential factors occur in their indicated order. In
the disk proof for \(0<C_s<1\) one inserts
\(\rho_{C_s}=\det(1-C_s)\Gamma(C_s(1-C_s)^{-1})\); multiplication inside
the determinant gives the formula. Endpoint covariances are covered by
finite-dimensional continuity of the Wick density at each fixed \(R\),
without retaining any regularization at large \(R\). Since every factor
minus the identity has both endpoints in the disk, the full determinant
and disk determinant agree by the \(1+AB,1+BA\) identity. Thus (K) is
exact even when the physical disk covariance is strongly mixed; no
independent momentum-product assumption occurs.

For precise remainder control fix the list and put
\(\varepsilon_R=\max_j\|A_j\|=o(1)\), \(H_R=\max_j\|A_j\|_2=O(1)\). Let
\(V=\prod e^{iA_j}-1\). The power-series expansion gives \[
 V=i\sum_j A_j-\tfrac12\sum_j A_j^2-\sum_{j<k} A_j A_k+R_3 .
\] Every monomial of degree \(d\ge3\) has trace norm at most
\(H_R^2\varepsilon_R^{d-2}\) by Schatten Holder, regardless of the
order. Summing the multinomial factorial weights over degrees gives
\(\|R_3\|_1=O_\ell(\varepsilon_R)\). More explicitly the degree-\(d\)
total coefficient absolute weight is at most \(\ell^d/d!\). Similarly
\(\|V-i\sum A_j\|_2=O_\ell(\varepsilon_R)\), using one HS factor and the
remaining operator norms, and
\(\|V\|=O_\ell(\varepsilon_R), \|V\|_2=O_\ell(1)\). Thus for \(U=PV\)
the convergent series
\(\operatorname{Tr}\log(1+U)=\operatorname{Tr}U-\frac12\operatorname{Tr}U^2+\sum_{k\ge3}(-1)^{k+1}\operatorname{Tr}U^k/k\)
has trace tail \(O_\ell(\varepsilon_R)\), by
\(|\operatorname{Tr}U^k|\le\|U\|^{k-2}\|U\|_2^2\). Replacing its
quadratic piece by the first-order product incurs
\(O_\ell(\varepsilon_R)\) trace error by HS Cauchy--Schwarz. The branch
is the analytic branch furnished by the operator power series at zero,
whose exponential is the actual determinant; it is not necessary to
choose a globally principal scalar logarithm of a complex number.

Inserting the expansion gives the exact quadratic-order phase and
damping: \[
 \operatorname{Tr}\log(1+U)
 = i\sum_j\operatorname{Tr}(PA_j)
   -\tfrac12\sum_j\operatorname{Tr}(PA_jQA_j)
   -\sum_{j<k}\operatorname{Tr}(PA_jQA_k)+o(1).
 \tag{L}
\] For the ordered cross term \(j<k\), the first trace contributes
\(-\operatorname{Tr}P A_j A_k\) and the log square contributes
\(+\frac12\operatorname{Tr}(P A_jP A_k+P A_kP A_j)=+\operatorname{Tr}P A_jP A_k\)
by cyclicity. This identity does not symmetrize the first term; its
imaginary part stays exactly as required.

Use (I) with \(s=\pm m\). The linear limit is
\(i(\pm\lambda)\sum_j u_j\), the ordered cross covariance is
\(u_j u_k+v_j v_k+i(u_jv_k-v_ju_k)\), and the diagonal variances are
\(u_j^2+v_j^2\). The exponential of (L) therefore tends to \[
 \exp\left[i(\pm\lambda)\sum_j u_j
 -\tfrac12((\sum_j u_j)^2+(\sum_j v_j)^2)
 -i\sum_{j<k}(u_jv_k-v_ju_k)\right].
 \tag{M}
\] The phase comes from the \emph{actual} ordered complex covariance,
not a BCH truncation dropping a macroscopic commutator. It is exactly
the Weyl word expectation in the oscillator coherent states
\(|\pm\lambda/2\rangle\) for \(q=a+a^\dagger\), \(p=i(a^\dagger-a)\),
\([q,p]=2i\). A single displacement \(W(u,v)=e^{i(uq+vp)}\) has
expectation \(e^{i(\pm\lambda)u}e^{-(u^2+v^2)/2}\); its pair
multiplication carries \(e^{-i(uv'-vu')}\). This independently verifies
the normalization and orientation of (M). No claim of strong operator
convergence of physical quadratures, convergence of unbounded functional
calculi, or convergence of a simultaneous classical law is required. The
verified finite word limits are precisely all the noncommutative moments
of bounded words needed next.

\subsection{A bounded effect on the physical
disk}\label{add0848-a-bounded-effect-on-the-physical-disk}

The oscillator description (M) alone does not identify the trace
distance of the physical states. A bounded effect must be constructed on
the physical disk.

Use the oscillator contraction
\(S=|1\rangle\langle0|+|0\rangle\langle1|\), self-adjoint with norm 1.
Its Weyl integral is \[
 S=\pi^{-1}\int_{\mathbb C}
       (\bar z-z)e^{-|z|^2/2}D(z)\,d^2z,\quad
 D(z)=e^{z a^\dagger-\bar z a}.
 \tag{N}
\] The weight is absolutely integrable, so this is a bounded strong
operator integral. For an independent identity check, normalized
coherent vectors have matrix elements
\(\langle b|D(z)|c\rangle=\langle b|c\rangle e^{-|z|^2/2+\bar b z-\bar z c}\)
by normal ordering with its scalar commutator. The two-real-variable
Gaussian integral is \[
 \pi^{-1}\int e^{-|z|^2+\bar b z-\bar z c}d^2z=e^{-\bar b c}.
\] Inserting \(\bar z-z\) by \(-\partial_c-\partial_{\bar b}\) gives
\((\bar b+c)e^{-\bar b c}\). Multiplication by
\(\langle b|c\rangle=e^{-(|b|^2+|c|^2)/2+\bar b c}\) yields exactly the
matrix element of \(S\). The derivatives are legitimate because the
Gaussian dominates the linear complex exponent for fixed \(b,c\).
Coherent vectors span a dense subspace by their entire power-series
expansions. Thus (N) has the correct sign and normalization.

With \(z=-v+iu\) one has precisely \(D(z)=W(u,v)\), no extra factor of
\(\sqrt2\). Symmetric finite Riemann sums of (N), on expanding compact
regions, give operators \(S_j\) formed from finitely many Weyl unitaries
with uniformly bounded sum of absolute coefficients; the weight at
\(-z\) is the conjugate of the weight at \(z\). Choose centrally
symmetric compact integration regions and paired mesh points. The
resulting \(S_j\) are self-adjoint; the mesh can be chosen so the
integrated absolute weight is bounded by a fixed constant. For clarity
about strong convergence on the growing regions, approximate first on
each fixed compact, where \(D(z)\xi\) is norm-continuous for each vector
\(\xi\); choose its mesh to achieve accuracy on the first \(j\) vectors
of a fixed countable dense set, then send the compact regions to the
plane. The tails are uniformly bounded by the \(L^1\) norm of the weight
outside the region and the uniform bound extends strong convergence to
all vectors. Thus \(S_j\to S\) strongly with uniformly bounded norms. No
operator-norm continuity of \(D(z)\), generally false, is required.

For each fixed \(j\), replace every Weyl unitary in this sum by its
actual physical \(U_R(u,v)=e^{i(uq_R+vp_R)}\). Call the finite disk
matrix \(S_{R,j}\). The same paired coefficients make it self-adjoint,
and \(\|S_{R,j}\|\le C\) independently of \(R,j\) by the absolute
coefficient sum. For each fixed polynomial \(p\), expectations of
\(p(S_{R,j})\) converge to those of \(p(S_j)\) in
\(|\pm\lambda/2\rangle\); the polynomial is a finite sum of precisely
the ordered words included in (M). We do not require uniformity in
polynomial degree or \(j\) while taking \(R\to\infty\).

The matrices \(S_{R,j}\) need not have norm at most one, and treating
them as if they did would invalidate a variational trace-distance lower
bound. We avoid this using the real continuous clipping function
\(g(x)=\min(1,\max(-1,x))\). On the common spectral interval \([-C,C]\),
approximate \(g\) uniformly by polynomials. Functional calculus and the
norm bounds imply \[
 \mathbb E_{\pm m}g(S_{R,j})\longrightarrow
 \langle\pm\lambda/2|g(S_j)|\pm\lambda/2\rangle
\] for fixed \(j\), since any uniform polynomial approximation error
also bounds the expectation error in each physical state. The same
polynomial argument using strong convergence and uniform boundedness
gives \(g(S_j)\to g(S)=S\) strongly. For \textbf{each} finite \(R,j\)
the operator \[
 E_{R,j}=\tfrac12(1+g(S_{R,j}))
\] is exactly a valid effect in the original finite disk algebra, with
\(0\le E_{R,j}\le1\). There is no external measured oscillator,
coherent-state preparation, extra sample, or assumed access to one-body
modes outside the disk. This is a single effect of the finite disk; the
algebra generated by both quadratures is already a subalgebra of that
finite disk. No sequential measurement of two incompatible real
observables is involved. The spectral calculus is permitted by the
optimization over all physical effects, with no circuit-efficiency
claim.

By the half-trace variational principle and the above convergence, for
every fixed \(j,t,w,\alpha,\beta\), \[
 \liminf_{R\to\infty}d_R(t)\ge
 \tfrac12|\langle\lambda/2|g(S_j)|\lambda/2\rangle-
                \langle-\lambda/2|g(S_j)|-\lambda/2\rangle|.
\] Take \(j\to\infty\) only on this lower bound; no diagonal rate in
\(j(R)\) or approximation errors uniform in \(j\) are needed. Using
\(\langle b|S|b\rangle=2\operatorname{Re} b\,e^{-|b|^2}\) proves \[
 d_-(t)\ge\lambda(t)e^{-\lambda(t)^2/4}.
 \tag{O}
\] This is a finite-amplitude lower bound, not an exact optimum. The
liminf order, uniform boundedness of the effect and factor \(1/2\) in
its expectation difference are all essential.

\subsection{Final squeeze and proper ordered slope
statements}\label{add0848-final-squeeze-and-proper-ordered-slope-statements}

For each fixed admissible window and fixed \(\alpha<\beta<1\), put
\(c_q=\sqrt{\alpha/(2\pi)}\,I_1/\sqrt{I_2}\), so (O) gives for every
fixed positive \(t\) \[
 d_-(t)/t\ge c_q e^{-c_q^2t^2/4}.
\] Consequently \(\liminf_{t\downarrow0}d_-(t)/t\ge c_q\). In the
unrestricted physical trace-distance supremum, one can choose separate
fixed admissible windows approaching the hard unit disk indicator from
within, in both \(L^1,L^2\), and exponents \(\alpha\uparrow1\), each
with a fixed \(\beta\in(\alpha,1)\). For any of these fixed choices all
prior \(R\to\infty\) estimates remain applicable. The supremum of
\(I_1/\sqrt{I_2}\) is \(\sqrt\pi\): the upper bound is Cauchy--Schwarz
and the smooth interior approximations approach it. Thus
\(\sup c_q=1/\sqrt2\). This is just a supremum of valid ordered lower
bounds, and does not assume uniform control as the support radius
approaches 1 or \(\alpha,\beta\) approach their endpoints.

By (F), \(\limsup_{t\downarrow0}d_+(t)/t\le1/\sqrt2\). Since
\(d_-(t)\le d_+(t)\) for every \(t\), both outer limits exist and equal
\(1/\sqrt2\). This proves (A) with correct liminf/limsup quantifiers
even absent an inner limit. The proof neither interchanges the limits
nor expands the finite dimension trace norm and unjustifiably passes its
derivative to infinite \(R\).

The one-quadrature threshold readout has limit \(2\Phi(c_qt)-1\) for the
positive decision probability difference. Its slope is
\(\sqrt{2/\pi}\,c_q=\sqrt\alpha I_1/(\pi\sqrt{I_2})\). Each fixed choice
is below \(1/\sqrt\pi\), and the supremum of these fixed choices is
\(1/\sqrt\pi\). Therefore the strict threshold-scheme slope gap to the
optimal coefficient is indeed \[
 1/\sqrt2-1/\sqrt\pi>0 .
\] This comparison is to the fixed-window real-quadrature threshold
scheme as specified; it does not claim a gap for every conceivable
classical observable, multiple-copy experiment, or modification of that
scheme. The proof relies on actual physical trace-norm estimates, not on
an assertion that a fidelity or QFI coefficient fixes trace distance.

\section{Attainable finite-signal
envelope}\label{add0848-attainable-finite-signal-envelope}

\subsection{Result and exact scope}\label{add0848-result-and-exact-scope}

Consider the exact square-lattice two-orbital family

\[
 h_s(k)=d_s(k)\cdot\sigma,\qquad
 d_s(k)=(\sin k_1,\sin k_2,2-\cos k_1-\cos k_2+s),
 \qquad d\mu(k)=\frac{d^2k}{(2\pi)^2}.
\]

Let \(P_s(k)=(1-d_s(k)\cdot\sigma/|d_s(k)|)/2\) be the filled
negative-band projection (the value at the single critical point for
\(s=0\) does not affect integrals). On the one physical lattice disk
\(D_R=\{x\in\mathbb Z^2:|x|\le R\}\), let \(J_R\) embed its two-orbital
one-particle space into the infinite lattice space. The actual reduced
gauge-invariant quasifree density matrix \(\rho_{s,R}\) has covariance
\(C_{s,R}=J_R^*P_sJ_R\). No momentum product-state substitution is made.

For each fixed \(t>0\), set \(m=t/(R\sqrt{\log R})\) and

\[
 d_R(t)=\tfrac12\|\rho_{+m,R}-\rho_{-m,R}\|_1,
 \qquad d_-(t)=\liminf_{R\to\infty}d_R(t).
\]

Then the ordered Weyl-word limit proved in the preceding section implies

\[
 \boxed{d_-(t)\ge\sqrt{1-e^{-t^2/2}}\qquad(t>0).}
 \tag{1}
\]

In fact, for every separately fixed admissible window and exponents, a
single bounded physical-disk effect approaches, to arbitrary prescribed
accuracy, the optimal distinguishing probability difference of the
corresponding limiting coherent-state pair. The effect may depend on the
known value of \(t\), not on its unknown sign. It uses no added
oscillator, sample, copy, nuisance parameter, momentum measurement or
enlarged disk. The limiting oscillator is a calculational representation
of verified disk word expectations, not an additional physical system.

Equation (1) is a lower bound for a liminf, not a proof that the liminf
equals the limsup, nor that either equals the right side. The previously
established upper bounds are not improved here. The new ingredient is
the effect-transfer argument at finite signal.

\subsection{Freeze the legitimate physical construction before the disk
limit}\label{add0848-freeze-the-legitimate-physical-construction-before-the-disk-limit}

Fix \(0<\alpha<\beta<1\), \(a=R^{-\alpha}\),
\(N=\lfloor R^\beta\rfloor\), and a nonzero \(w\ge0\) in
\(C_c^\infty(\mathbb R^2)\) supported in a disk of radius \(\rho<1\).
Write

\[
 I_j=\int_{\mathbb R^2}w(u)^j\,d^2u,\qquad j=1,2.
\]

Use \(M_R\) for multiplication by \(w(x/R)1_2\) (called \(W_R\) as a
spatial weight in Rev2). The ideal critical-reference filters have
symbols

\[
 F_\pm(k)=\chi(E_0(k)/a)E_0(k)^{-1/2}P_\pm^0(k),
 \qquad E_0=|d_0|,\quad P_\pm^0=(1\pm n_0\cdot\sigma)/2.
\]

Here the smooth cutoff \(\chi\) vanishes up to 1 and equals 1 from 2
onward. The real scalar Chebyshev truncations of the positive- and
negative-energy functions give actual \(G_\pm=p_\pm(h_0)\) of degree at
most \(N\). The two Hermitian one-body observables use the same
factorization and window,

\[
 T_R=G_+M_R\sigma_zG_-,\qquad
 X_R^{(1)}=T_R+T_R^*,\qquad Y_R^{(1)}=i(T_R-T_R^*).
 \tag{2}
\]

Both endpoints of the matrix elements in each product are at distance at
most \(N\) from the spatial window: \(\rho R+N<R\) for all sufficiently
large \(R\). Each operator therefore acts inside the genuine disk. All
exponentials and functions of their second quantizations also belong to
the finite physical-disk observable algebra. The readout is number
preserving. Neither the filters nor the quadratures are changed between
the two actual masses.

The preceding normalization is

\[
 b_R=R\sqrt{\log R}\sqrt{\frac{\alpha I_2}{2\pi}},\quad
 q_R=-d\Gamma(X_R^{(1)})/b_R,\qquad
 p_R=-d\Gamma(Y_R^{(1)})/b_R,
 \qquad
 \lambda=t\sqrt{\frac{\alpha}{2\pi}}\frac{I_1}{\sqrt{I_2}}>0.
 \tag{3}
\]

For the positive physical mass the limiting mean of \(q_R\) is
\(+\lambda\), and for the negative physical mass it is \(-\lambda\); the
limiting \(p_R\) means vanish. In particular the two minus signs in (3)
are retained, not silently reversed. The limiting ordered centered
covariance matrix in the order \((q_R,p_R)\) is

\[
 \begin{pmatrix}1&i\\-i&1\end{pmatrix}.
\]

The factor \(2\pi\) in (3) is the physical momentum normalization
inherited from the single cone and \(d\mu=d^2k/(2\pi)^2\); it is not a
choice of oscillator units to be optimized.

Define the bounded physical unitaries

\[
 U_R(u,v)=e^{i(uq_R+vp_R)}.
\]

With
\(\omega_{\varepsilon,R}(A)=\operatorname{Tr}(\rho_{\varepsilon m,R}A)\),
\(\varepsilon\in\{+1,-1\}\), the ordered limit gives, for every fixed
finite ordered list \((u_j,v_j)\in\mathbb R^2\),

\[
 \begin{split}
 &\lim_{R\to\infty}\omega_{\varepsilon,R}
        \left(\prod_{j=1}^{\ell}U_R(u_j,v_j)\right)\\
 &\quad=\exp\left[
 i\varepsilon\lambda\sum_j u_j
 -\tfrac12\left((\sum_j u_j)^2+(\sum_j v_j)^2\right)
 -i\sum_{j<k}(u_jv_k-v_ju_k)
 \right].
 \end{split}
 \tag{4}
\]

This is pointwise for fixed words at fixed \(t,\alpha,\beta,w\), not a
claim of uniformity in word length or coefficients. Adjoints give
negative arguments exactly on the finite disk. The preceding ordered
calculation obtains (4) from the complete ordered quasifree determinant,
including the imaginary cross covariance and growing rank remainder; no
unbounded-observable distribution theorem is assumed in R07.

\subsection{Solve the limiting two-vector discrimination problem
exactly}\label{add0848-solve-the-limiting-two-vector-discrimination-problem-exactly}

Use a single abstract oscillator with annihilation operator \(c\) and
quadratures \(Q=c+c^\dagger,\ P=i(c^\dagger-c)\), so \([Q,P]=2i\). Let

\[
 D(z)=e^{zc^\dagger-\bar z c},\qquad
 U(u,v)=e^{i(uQ+vP)}=D(-v+iu).
\]

The Weyl multiplication phase is \(e^{-i(uv'-vu')}\). The states on the
right of (4) are the coherent vectors
\(|\varepsilon b\rangle=D(\varepsilon b)|0\rangle\), where
\(b=\lambda/2\) is real. Indeed,

\[
 \langle\varepsilon b|U(u,v)|\varepsilon b\rangle
       =e^{i\varepsilon\lambda u}e^{-(u^2+v^2)/2}.
\]

Repeated Weyl multiplication gives exactly the phase and summed
arguments in (4). Thus no ordered commutator term is lost in this
representation.

The pair's projector difference and overlap are

\[
 \Delta=|b\rangle\langle b|-|-b\rangle\langle-b|,
 \qquad r=\langle b|-b\rangle=e^{-2b^2}=e^{-\lambda^2/2}.
\]

Since \(\lambda>0\), the two vectors span a two-dimensional space. The
difference has trace zero, rank two, and
\(\operatorname{Tr}\Delta^2=2(1-r^2)\). Its eigenvalues on the span are
\(\pm s_\lambda\), where

\[
 s_\lambda=\sqrt{1-r^2}=\sqrt{1-e^{-\lambda^2}}.
 \tag{5}
\]

Let \(S=\Delta/s_\lambda\). It is a self-adjoint contraction with values
\(+1,-1\) on its rank-two support and 0 on the orthogonal complement.
Hence

\[
 E=(1+S)/2,\qquad 0\le E\le1,\qquad
 \langle b|E|b\rangle-\langle-b|E|-b\rangle
      =\frac{\operatorname{Tr}\Delta^2}{2s_\lambda}=s_\lambda.
 \tag{6}
\]

The half-weight on the complement is immaterial to these two pure
states. This is an exactly optimal effect for the \emph{limiting pair},
not for the original disk. The task is to transfer its value to an
actual disk effect despite the difference in Hilbert spaces.

\subsection{An explicit integrable Weyl Gaussian for the
effect}\label{add0848-an-explicit-integrable-weyl-gaussian-for-the-effect}

\subsubsection{Vacuum identity and
topology}\label{add0848-vacuum-identity-and-topology}

The appropriate identity is

\[
 |0\rangle\langle0|
   =\frac1\pi\int_{\mathbb C}e^{-|z|^2/2}D(z)\,d^2z.
 \tag{7}
\]

The integral is a vectorwise strong integral: for each vector \(\psi\),
integrate the Hilbert-space-valued continuous function
\(e^{-|z|^2/2}D(z)\psi\). Its norm is bounded by
\(e^{-|z|^2/2}\|\psi\|\), so it is Bochner integrable as a vector; the
resulting map is a bounded linear operator. Equivalently it is a weak
operator integral with this strong realization. This does \textbf{not}
invoke an operator-norm Bochner or Riemann integral of the Weyl
representation.

For a direct check use coherent matrix elements (from the normally
ordered displacement operator):

\[
 \langle x|D(z)|y\rangle=\langle x|y\rangle
   e^{-|z|^2/2+\bar xz-\bar z y}.
\]

The absolutely convergent complex Gaussian gives

\[
 \pi^{-1}\int e^{-|z|^2+\bar xz-y\bar z}\,d^2z=e^{-\bar x y}.
\]

Multiplying by \(\langle x|y\rangle=\exp[-(|x|^2+|y|^2)/2+\bar x y]\)
yields exactly \(\langle x|0\rangle\langle0|y\rangle\). Coherent vectors
are total (orthogonality to all of them makes every Fock coefficient
vanish by the power series); both operators are bounded. This proves
(7).

\subsubsection{The two signs and the
coefficient}\label{add0848-the-two-signs-and-the-coefficient}

From the Weyl relation,

\[
 D(b)D(z)D(b)^*=e^{b\bar z-\bar b z}D(z).
\]

For real \(b=\lambda/2\) and \(z=-v+iu\) the phase is
\(e^{-i\lambda u}\). The other displacement has the opposite phase.
Conjugating (7) by the two displacements and subtracting gives

\[
 \boxed{ S=\int_{\mathbb R^2} f_\lambda(u,v)U(u,v)\,du\,dv,\qquad
 f_\lambda(u,v)=-\frac{2i}{\pi s_\lambda}
                  e^{-(u^2+v^2)/2}\sin(\lambda u). }
 \tag{8}
\]

The sign is important: the minus sign in the Fourier weight is the
displacement conjugation phase, while the expectation in the
positive-mass coherent state has \(+i\lambda u\). Their combination
gives a positive distinguishing difference. The change of variables has
Jacobian one, and \(\int e^{-(u^2+v^2)/2}du\,dv=2\pi\).

The scalar coefficient has

\[
 f_\lambda(-u,-v)=\overline{f_\lambda(u,v)},\qquad
 \int |f_\lambda|\le 4/s_\lambda=:C_\lambda<\infty.
 \tag{9}
\]

This elementary bound suffices for every fixed \(t>0\) and nonzero
window. No uniform small-\(t\) expansion is required. The integral (8)
is self-adjoint by the reflection and adjoint relations. As a sign and
normalization cross-check, the difference of coherent expectations of
\(U(u,v)\) equals \(2i\sin(\lambda u)e^{-(u^2+v^2)/2}\). In (8) their
product integrates to

\[
 \frac{4}{\pi s_\lambda}\int e^{-(u^2+v^2)}\sin^2(\lambda u)\,du\,dv
 =\frac{2(1-e^{-\lambda^2})}{s_\lambda}=2s_\lambda,
\]

as required for the difference of expectations of \(S\), before the
factor \(1/2\) in the effect.

\subsection{Common finite real quadrature sums --- strong, not norm,
approximation}\label{add0848-common-finite-real-quadrature-sums-strong-not-norm-approximation}

Truncate the integration region to symmetric squares \([-L_j,L_j]^2\)
with \(L_j\uparrow\infty\). Partition each square, up to measure-zero
boundaries, into cells paired by \(A\leftrightarrow-A\), with
representatives \(\xi_A=(u_A,v_A)\) and \(\xi_{-A}=-\xi_A\). Choose the
partition so that no positive-area cell crosses \(u=0\), and take its
mesh as small as necessary. Set

\[
 a_A=\int_A f_\lambda(\xi)\,d^2\xi,\qquad
 S_j=\sum_A a_A U(\xi_A),\qquad
 S_{R,j}=\sum_A a_A U_R(\xi_A).
 \tag{10}
\]

These are finite real quadrature constructions in the following explicit
sense: the coordinates and scalar integration weights are real;
\(a_A=-i c_A\) with \(c_A\) real, and \(a_{-A}=\bar a_A\). Summing each
reflected pair reduces (10) exactly to

\[
 S_j=\sum_{A\subset\{u>0\}}2c_A\sin(u_A Q+v_A P),\qquad
 S_{R,j}=\sum_{A\subset\{u>0\}}2c_A\sin(u_A q_R+v_A p_R),
 \tag{11}
\] \[
 c_A=\frac{2}{\pi s_\lambda}
                 \int_A e^{-(u^2+v^2)/2}\sin(\lambda u)\,du\,dv.
\]

No joint probability law of \(Q,P\) is asserted: the sine denotes the
bounded function of one self-adjoint linear combination, equivalently
half the difference of two exponentials divided by \(i\). The
coefficients are ordinary scalar integrals, independent of \(R\) and the
sign of the mass. The same sums are used for both physical preparations.
A symmetric Riemann quadrature for the scalar integrals is also
possible, but exact cell weights avoid any auxiliary coefficient-sum
error.

Each sum is self-adjoint. Unitarity and absolute summability give the
exact common bounds

\[
 \|S_j\|,\ \|S_{R,j}\|
 \le\sum_A|a_A|
 \le\int_{[-L_j,L_j]^2}|f_\lambda|\le C_\lambda.
 \tag{12}
\]

These bounds are uniform in \(j,R\) and the two signs after the
parameters have been fixed. They do not assert that the unmodified
finite sums are contractions.

For every fixed oscillator vector \(\psi\),

\[
 \begin{split}
 \|(S-S_j)\psi\| \le {}&
 \|\psi\|\int_{\mathbb R^2\setminus[-L_j,L_j]^2}|f_\lambda|\\
 &+\sum_A\int_A |f_\lambda(\xi)|
       \|(U(\xi)-U(\xi_A))\psi\|\,d^2\xi.
 \end{split}
 \tag{13}
\]

The first term tends to zero by the integrable Gaussian. On any compact
square, \(\xi\mapsto U(\xi)\psi\) is norm-continuous as a vector-valued
function and uniformly so on that square; this follows from the regular
oscillator Weyl representation (or the strongly continuous displacement
operators on coherent vectors, extended by density and unitarity). Since
the square expands, one can choose a common refining mesh for the first
\(j\) vectors of a countable dense subset, making the supremum of each
vector increment within a cell at most \(1/j\). This choice is made in
the limiting oscillator only and never depends on \(R\). Equation (13)
then gives convergence on the dense set, and (12) together with
\(\|S\|\le1\) extends it to every vector.

Consequently,

\[
 S_j \xrightarrow{\rm SOT} S.
 \tag{14}
\]

The convergence used is the strong operator topology (and, by
self-adjointness, also strong convergence of adjoints). Operator-norm
continuity of \(U(u,v)\) is neither true in general nor needed; for
instance a nonzero position displacement parameter can have full-circle
unitary spectrum and norm distance 2 from the identity even when that
parameter is arbitrarily small. No operator-norm quadrature
approximation is claimed. The bound (12) and convergence (14) are
distinct statements.

\subsection{Transfer by ordered moments and
clipping}\label{add0848-transfer-by-ordered-moments-and-clipping}

With \(j\) fixed, a power \(S_{R,j}^n\) is exactly a finite linear
combination of ordered products of \(U_R\) at fixed arguments of (10).
It follows from (4), including the order-dependent phase, that for every
fixed polynomial \(p\),

\[
 \lim_{R\to\infty}\omega_{\varepsilon,R}(p(S_{R,j}))
       =\langle\varepsilon b|p(S_j)|\varepsilon b\rangle.
 \tag{15}
\]

The zeroth power is the identity. No exchange of the disk limit with the
infinite Weyl integral, arbitrary powers, or arbitrary parameter lists
has been made.

Define the continuous clipping function

\[
 g(x)=\max(-1,\min(1,x)).
\]

Since the spectral interval in (12) is common, Weierstrass approximation
gives a real polynomial \(p_\eta\) with
\(\sup_{|x|\le C_\lambda}|g(x)-p_\eta(x)|\le\eta\). At finite \(R\)
\emph{and} in the oscillator, the spectral theorem bounds the
operator-norm error by \(\eta\). Each normalized state expectation has
error at most \(\eta\); inserting (15) and sending \(\eta\downarrow0\)
yields

\[
 \lim_{R\to\infty}\omega_{\varepsilon,R}(g(S_{R,j}))
       =\langle\varepsilon b|g(S_j)|\varepsilon b\rangle.
 \tag{16}
\]

The physical effect is now

\[
 \boxed{E_{R,j}=(1+g(S_{R,j}))/2.}
 \tag{17}
\]

It is a positive contraction exactly for each sufficiently large \(R\),
not just asymptotically. All its constituents act on the original disk
and commute with total particle number. Finite-dimensional spectral
calculus constructs it internally to that algebra. One can regard it as
a two-outcome POVM, or measure the Hermitian \(S_{R,j}\) and report the
positive outcome with probability \((1+g(x))/2\) conditional on its
value \(x\). Equivalently, for two given states, the variational
trace-distance bound holds for this effect without any operational
implementation assumption beyond allowing disk effects. The noncommuting
sine terms in (11) are a specification of one operator, not instructions
to measure them sequentially on extra copies.

For the oscillator, uniform boundedness (12) and (14) imply strong
convergence of every fixed polynomial of \(S_j\): for powers one
telescopes, bounding the left factors by a fixed power of \(C_\lambda\)
and applying strong convergence to fixed vectors \(S^k\psi\). The same
uniform polynomial approximation of \(g\) proves \(g(S_j)\to g(S)\)
strongly. Since \(S\) is a contraction, \(g(S)=S\). Hence

\[
 \lim_{j\to\infty}\left[
 \langle b|(1+g(S_j))/2|b\rangle
 -\langle-b|(1+g(S_j))/2|-b\rangle
 \right]=s_\lambda.
 \tag{18}
\]

This use of continuity of functional calculus is on a uniformly bounded
self-adjoint family in the strong topology. It does not require
convergence of the spectra or continuity of an indicator function. In
particular we do not attempt to take sharp spectral projections of
\(S_{R,j}\) by the moment limit.

\subsection{Take the limits in the legitimate
order}\label{add0848-take-the-limits-in-the-legitimate-order}

The finite-dimensional variational characterization is
\(\tfrac12\|\rho_+-\rho_-\|_1=\sup_{0\le F\le1}\operatorname{Tr}[(\rho_+-\rho_-)F]\).
For every fixed \(j\), the physical effect (17), not the oscillator
effect, is an admissible test. Thus

\[
 d_R(t)\ge
 \omega_{+,R}(E_{R,j})-\omega_{-,R}(E_{R,j}).
\]

First take \(R\to\infty\) on the right at fixed \(t,\alpha,\beta,w,j\),
using (16), and take the liminf on the left. Then let \(j\to\infty\) on
the resulting inequalities using (18). This gives the fixed-window
statement

\[
 \boxed{d_-(t)\ge
       \sqrt{1-\exp\left[-t^2\frac{\alpha I_1^2}{2\pi I_2}\right]}.}
 \tag{19}
\]

Equivalently for any prescribed accuracy, choose one finite \(j\) to
approach the coherent optimum to that accuracy, and then take \(R\)
sufficiently large. The resulting family (17) uses the same finite real
coefficients for the actual two signs. There is no uniform limit in
\(j\) required, no exchange of \(j\) with \(R\), and no diagonal choice
of \(j(R)\) needed to prove (19).

Only after (19) for each fixed choice do we take the supremum over
legitimate windows and exponents.

By Cauchy--Schwarz, \[
 I_1^2/I_2\le|\operatorname{supp} w|\le\pi\rho^2<\pi.
\] There exist smooth nonnegative disk windows \(0\le w_n\le1\), equal
to one on \(|u|\le1-2/n\), zero for \(|u|\ge1-1/n\) for \(n>2\), with a
smooth interior taper. Dominated convergence gives \(\int w_n\to\pi\)
and \(\int w_n^2\to\pi\). Thus the supremum of \(I_1^2/I_2\) is \(\pi\);
it need not be attained by an admissible fixed smooth window.
Independently take \(\alpha\uparrow1\), choosing for each fixed
\(\alpha\) a fixed \(\beta\in(\alpha,1)\), e.g.~\((1+\alpha)/2\). For
every such fixed choice the polynomial range stays inside the disk for
large enough \(R\). No uniformity as the support radius approaches 1 or
\(\alpha,\beta\) approach 1 is used.

The function \(x\mapsto \sqrt{1-e^{-x}}\) increases for \(x\ge0\).
Therefore the supremum of the right sides of (19) is exactly
\(\sqrt{1-e^{-t^2/2}}\), proving (1). This is a supremum of separately
justified bounds on the same physical \(d_-(t)\), not an assertion that
the limiting hard window or the critical exponent \(\alpha=1\) is an
admissible filter.

For equal prior probabilities the corresponding attainable asymptotic
error has upper envelope \(\frac12(1-\sqrt{1-e^{-t^2/2}})\) in limsup,
by the same variational relation. This interpretation also makes no
assertion of a fixed-\(t\) trace-distance limit.

\section{The optimal fixed-signal limit on the physical disk}
\label{sec:optimal-fixed-signal}
For the same one-cone Hamiltonian and the same physical lattice disk, at every fixed \(t>0\),
\[
 \lim_{R\to\infty}d_R(t)=\sqrt{1-e^{-t^2/2}},
 \qquad m=\frac{t}{R\sqrt{\log R}} .
 \tag{Match.1}
\]
The attainable lower envelope was proved in the preceding section. We prove the matching upper bound using an auxiliary full Slater state only as a purification; the disk state is not assumed pure.

\subsection{The exact one-band rotation}
Take the Bloch vector
\[
 d_s(k)=(\sin k_1,\sin k_2,2-\cos k_1-\cos k_2+s).
\]
Set \(b=(\sin^2 k_1+\sin^2 k_2)^{1/2}\), \(z=2-\cos k_1-\cos k_2\).
For \(b>0\), its polar angle is \(\theta_s=\operatorname{atan2}(b,z+s)\) and its azimuth does not depend on \(s\). Put \(e_\varphi=(-\sin k_2,\sin k_1,0)/b\) and
\[
 a=f_m e_\varphi\cdot\sigma,qquad
 f_m=\frac{\theta_{-m}-\theta_{+m}}2
     =\frac12\int_{-m}^{m}\frac{b}{b^2+(z+s)^2}\,ds .
 \tag{Match.2}
\]
Since \(e_\varphi\times \widehat d_s=\partial_{\theta_s}\widehat d_s\), the Pauli conjugation by \(e^{-ia}\) rotates the positive Bloch vector through angle \(2f_m\) and hence sends the negative-band projection \(P_+\) to \(P_-\). At \(k=0\) select the rotation of size \(\pi/2\) about the second Pauli axis, which sends the north pole to the south pole. At the other isolated zeros of \(b\), the two projections coincide for small \(m\), so use zero rotation. These choices impose the exact projection identity on every finite momentum grid. The high-frequency expression is smooth through the latter zeros: in (Match.2) multiply \(b e_\varphi\) before taking the integral. In particular \(a^2=f_m^2I_2\).

With \(r=|k|\), near the origin \(b\asymp r\), \(z=O(r^2)\), and \(\|a\|\le C\min(1,m/r)\). On \(r\ge1/(2R)\) near the cone, differentiating the integral gives \(\|\nabla a\|\le Cm/r^2\) for fixed \(t\) and large \(R\). In that regime \(mR\to0\), the denominator is bounded below by \(c r^2\) and its first derivatives are \(O(r)\). Away from the cone both the symbol and its derivative are \(O(m)\).

\subsection{Removal of the cross-disk block}
Let \(p\) project onto the actual disk, including its two orbitals, and \(A\) be the multiplier by \(a\). First use a periodic box of side tending to infinity at fixed \(R,m\). The frozen two-band states on this box are Slater states with projections related by \(e^{-iA}\). Denote \(X=pAp\), \(B=pAp+(1-p)A(1-p)\), and \(C=A-B\).
For a fixed disk the box covariances converge entrywise by Riemann sums; the finite-dimensional disk state then converges in trace norm by its Wick coefficients. The finitely many special grid values are harmless in this ordered limit. Likewise \(\|pA(1-p)\|_2^2=\|pA\|_2^2-\|pAp\|_2^2\) converges by its finite-row Parseval formula and finite disk matrix entries. The following bounds are for these box limits.

Use a smooth radial cutoff at scale \(1/R\) to split \(A=A_{\rm lo}+A_{\rm hi}\). For the low part,
\[
 \|pA_{\rm lo}\|_2^2
 \le C R^2m^2[1+\log(1/(Rm))]=o(1).
\]
Here the integral of the squared amplitude is split at \(r=m\); it includes both orbital components. For the high part a shift by nonzero lattice vector \(j\) crosses at most \(CR|j|\) disk sites: if \(|j|\le R\) use the boundary annulus enlarged by unit squares, and otherwise bound by the full disk cardinality. Thus the squared cross norm is at most
\[
 CR\sum_j |j|\|\widehat a_{\rm hi}(j)\|_{\mathrm{HS}}^2
 \le CR\|a_{\rm hi}\|_{L^2}\|\nabla a_{\rm hi}\|_{L^2}
 \le C R^2m^2\sqrt{\log R}=o(1).
\]
The cutoff derivative is included in the \(O(mR)\) gradient bound. Hence \(\|C\|_2=o(1)\).

In the box interpolate the one-particle unitaries \(e^{-i(B+sC)}\), \(0\le s\le1\). The instantaneous Hermitian generator is an average of unitary conjugates of \(C\) and has Hilbert--Schmidt norm at most \(\|C\|_2\). For a Slater state with projection \(Q\), the variance of its second quantization is \(\operatorname{Tr}(QG(1-Q)G)\le\|G\|_2^2\), by the two-point Wick identity. The centered vector speed therefore bounds the projective distance along this path by \(\|C\|_2\); the pure-state half trace distance is at most this length. Partial trace cannot increase it. For the block diagonal unitary the outside rotation cancels on restriction exactly, so the disk states can be compared by restricting the original Slater state and its rotation by \(e^{-iX}\). This comparison remains valid in the ordered box limit.

\subsection{Squared overlap and its normalization}
The compressed rotation satisfies \(\|X\|=O(mR)\). For the high part use the multiplier supremum; for the low part each entry is bounded by a constant times \(\int_{r\lesssim 1/R}\min(1,m/r)\,d\mu=O(m/R)\), then use the disk Schur bound. Also \(\|X\|_2^2\le\operatorname{Tr}(pA^2p)=O(1)\). Let \(P=P_+\) in the box. The standard Slater determinant formula gives the squared overlap as \(\det(I-K^*K)\) on the filled subspace, where \(K=(1-P)e^{-iX}P\). This follows directly by taking the determinant of the Gram matrix of overlaps of the two occupied bases and multiplying it by its adjoint. There is no choice of a complex logarithm. Indeed
\[
 K=-i(1-P)XP+O_{\mathrm{HS}}(\|X\|\|X\|_2),
 \qquad \|K\|=O(\|X\|).
\]
The positive determinant then obeys
\[
 \log\det(I-K^*K)
 =-\operatorname{Tr}(PX(1-P)X)+O(\|X\|\|X\|_2^2)
 \tag{Match.3}
\]
by bounding the logarithm beyond first order in \(K^*K\) by a constant times \(\|K\|^2\|K\|_2^2\). The bound is independent of box volume. The trace on the right is the variance in the original filled state. It is at most \(\operatorname{Tr}(PX^2)\le\operatorname{Tr}(PpA^2p)\) since \(pA^2p-X^2=pA(1-p)Ap\) is positive.

In a box with \(M\) cells, \(p(k,k')\) is scalar in the orbital factor. Hence \(\operatorname{tr}_{\rm orb}P(k)=1\) and \(a(k')^2=f_m(k')^2I_2\) give exactly
\[
 \operatorname{Tr}(PpA^2p)
 =\sum_{k'} f_m(k')^2\sum_k |p(k,k')|^2
 =\frac{|D_R|}{M}\sum_{k'} f_m(k')^2 .
 \tag{Match.4}
\]
Thus no factor of two arises even though \(P\) need not commute with \(p\).
In the box limit use the torus measure \(d\mu=d^2k/(2\pi)^2\).
For \(r\ge m\) within a small disk, comparison of (Match.2) with \(m/r\) gives
\[
 f_m(k)^2=\frac{m^2}{r^2}
       +O\left(m^2+\frac{m^4}{r^4}\right).
\]
Indeed \(b=r+O(r^3)\) and \((z+s)^2/b^2=O(r^2+m^2/r^2)\); the difference from the reciprocal with \(z+s=0\) is bounded by this ratio. The error integrates to \(O(m^2)\), as does the bounded-amplitude inner disk and the outer torus. Accordingly
\[
 \int f_m^2\,d\mu=\frac{m^2}{2\pi}\log(1/m)+O(m^2),
 \qquad |D_R|=\pi R^2+O(R).
\]
The product in (Match.4) tends to \(t^2/2\), since \(\log(1/m)/\log R\to1\). Equations (Match.3)--(Match.4) give a squared overlap at least \(e^{-t^2/2-o(1)}\). For two pure states the half trace distance is the square root of one minus this squared overlap. Restriction and the vanishing cross-block error prove the upper bound in (Match.1), and the attainable envelope gives equality. All statements concern each fixed \(t\) and the stated clean lattice model, not optimality under unknown signal strengths or interacting, multicopy, or wider model classes.

\section{How many occupation modes must be read?}\label{counted-modes}

Keep the same two known endpoint masses and the same sharp lattice
disk \(D_R=\{x:|x|\le R\}\). Let \(d_R^{(k)}\) be the supremal total
variation distance of the joint binary occupations of \(k\) modes after
one common number-conserving Gaussian unitary inside the disk.
There is one sample, and no auxiliary physical modes. At large \(R\),
for \(0<mR\le 1/4\) and \(1\le k\le R^2\),
\[
 d_R^{(k)}\le \min\{1,CmR\sqrt{1+\log(\sqrt{k}/(mR))}\}.
 \tag{Count.1}
\]
Hence at \(m=t/(R\sqrt{\log R})\), for each fixed \(t>0\), every
sequence with \(\log(1+k)=o(\log R)\) has vanishing count advantage,
while the optimal disk half trace distance tends to
\(\sqrt{1-e^{-t^2/2}}>0\). To have count TV at least some fixed
\(\delta>0\) for all sufficiently large \(R\), it is necessary that
\(\liminf \log(1+k)/\log R>0\), by squaring (Count.1) when \(k\le R^2\).
Here TV is twice the equal-prior excess success probability. No sufficient
mode count or optimal polynomial exponent is inferred.

\subsection{The correlated count law and an endpoint-safe bound}
An allowed measurement selects an orthonormal frame \(V=(v_1,\ldots,v_k)\)
on the disk, and conversely any frame can be implemented by completing it
to a one-particle unitary. Write \(L\) for its zero extension to the
whole lattice and \(A_\pm=L^*P_{\pm m}L\) for the resulting contractions.
Wick's rule, which is preserved by restriction to a mode subspace, gives
the entire count law:
\[
 p_\pm(S)=\sum_{T\subseteq S^c}(-1)^{|T|}\det A_\pm[S\cup T,S\cup T].
\]
This is inclusion--exclusion applied to the product of occupied and empty
number projections, with the empty minor equal to one. In particular no
independence of output counts is assumed. TV is bounded by the half
trace distance of the two selected-mode states.

Set \(B=P_{+m}-P_{-m}\), \(T_L=\|BL\|_{\rm HS}^2\).
The actual factors \(P_{\pm m}L\) and \((1-P_{\pm m})L\) have Grams
\(A_\pm\) and \(1-A_\pm\); both squared factor differences equal \(T_L\).
By the rectangular-factor bound of Sec.~\ref{square-root-estimates-without-inverses},
the isometries
\[
 W_\pm=\begin{pmatrix}\sqrt{A_\pm}\\ \sqrt{1-A_\pm}\end{pmatrix}
 \quad\text{obey}\quad
 \|W_+-W_-\|_{\rm HS}^2\le4T_L .
\]
Their Slater states restrict to exactly the selected quasifree states on
the first summand. This second summand exists only in the proof. For
\(G=W_-^*(1-W_+W_+^*)W_-\) the squared Slater overlap is
\(\det(1-G)\), with \(0\le G\le1\). The inequality
\(1-\det(1-G)\le\operatorname{Tr}G\le\|W_--W_+\|_{\rm HS}^2\)
follows by telescoping the product and projecting off the plus frame. The count
TV is therefore at most \(2\sqrt{T_L}\), including at covariance endpoints.

\subsection{A Fourier bound using the number of selected modes}
Let \(q\) denote momentum, \(r=|q|\) in the fundamental square, and
\(h(q)=\sum_j\|\widehat{v_j}(q)\|^2\) for the zero-extended vectors. Parseval
gives \(\int h\,d\mu=k\). At each \(q\), Bessel's inequality for evaluation
in each of the two orbitals gives \(h(q)\le2|D_R|\le CR^2\); each
evaluation vector is a plane wave restricted to the physical disk.
Put \(a_i=1-\cos q_i\). The mass-zero energy obeys
\(E_0^2=2(a_1+a_2)+2a_1a_2\ge4r^2/\pi^2\).
For \(r\ge\pi m\), all intermediate masses \(|s|\le m\) have
\(E_s\ge r/\pi\), and the Pauli formula gives
\(\|\partial_s P_s(q)\|\le 1/(2E_s)\). Elsewhere use
\(\|B(q)\|\le1\), yielding
\(\|B(q)\|^2\le C\min\{1,m^2/r^2\}\) throughout the zone.
Plancherel and a split at \(b=\sqrt{k}/R\in[1/R,1]\) now give
\[
\begin{split}
 T_L &\le C\int h(q)\min\{1,m^2/r^2\}\,d\mu(q)\\
     &\le C R^2 m^2[1+\log(b/m)] + C m^2 k/b^2 .
\end{split}
\]
The inner zone uses the density cap; the outer zone uses its total mass.
Since \(m<b\), this proves (Count.1).

\subsection{The single-occupation rate}
For \(k=1\) the TV is exactly
\(\|J_R^*(P_{+m}-P_{-m})J_R\|\), where \(J_R\) is disk zero extension:
one occupation is Bernoulli with probability given by the covariance
quadratic form. The bound \(\|B(q)\|\le C\min(1,m/r)\) and the same
pointwise and integrated density estimates, now with \(b=1/R\),
give \(CmR\) without the square-root logarithm.
For a lower witness, take the normalized constant first-orbital vector
on \(\{-\ell,\ldots,\ell\}^2\) with \(\ell=\lfloor R/4\rfloor\).
Its Fourier mass density is \(\ge cR^2\) on
\(1/(4R)\le r\le1/(2R)\), by bounding the real part of each
plane-wave term below by a positive constant there.
The first-orbital difference has one sign almost everywhere:
it is minus one half the mass integral of
\((\sin^2 q_1+\sin^2 q_2)/E_s^3\).
On this annulus the numerator is bounded below by \(cr^2\),
and \(E_s\le Cr\) for \(|s|\le m\le1/(4R)\).
Thus the magnitude of the expectation is \(\ge cmR\); there is
no cancellation from outside the annulus. Consequently
\(d_R^{(1)}=\Theta(mR)\), and the fixed-\(t\) rate is
\(\Theta(t/\sqrt{\log R})\).

\section{Sufficiency of every positive polynomial occupation budget}
\label{sec:positive-poly-modes}

The bound in Section 12 is sharp as a criterion for the existence
of nonvanishing fixed-signal advantage, though not for a specified
value of that advantage. For each fixed \(0<\beta<2\), one common
disk-local number-conserving Gaussian unitary followed by at most
\(C_\beta R^\beta\) measured occupations gives a strictly positive
liminf of count total variation for every separately fixed \(t>0\),
at \(m=t/(R\sqrt{\log R})\). The frame can be chosen independent
of \(t\). In particular for budgets \(k_R\) a positive liminf of
\(\log(1+k_R)/\log R\) is sufficient as well as necessary for
a positive liminf of optimized count TV. Sufficiency chooses
\(\beta\) strictly below that liminf to absorb the rank constant;
necessity follows by applying the Section 12 bound along any
subsequence where the ratio tends to zero. This does not fix
the optimal exponent for a specified TV level, or assert that the
occupation measurement reaches the unrestricted Helstrom curve.

\paragraph{A strictly finite-rank observable on the disk.}
Choose \(0<\delta<\beta/2\) and put
\(a=R^{-1+\delta}\), \(b=R^{-1+\beta/2}\),
\(\kappa=\beta/2-\delta>0\). Let \(\chi\) be a real smooth radial
cutoff, one for radii at most one and zero from radius two, with
values between zero and one. On the momentum torus define the
smooth annular multiplier
\[
 g(q)=\frac{[1-\chi(q/a)]\chi(q/b)}{|q|},
\]
zero at zero and near the torus seam. It equals \(1/|q|\)
on \(2a\le |q|\le b\). The cutoff is in an observable, not in
either state's covariance. Choose a real nonzero smooth taper
\(w\in[0,1]\) supported in a disk of fixed radius \(\rho<1\).
Set \(w_R(x)=w(x/R)\), \(S_R=\sum_x w_R(x)^2\), and
\(I_w=\int w(u)^2\,d^2u>0\), so \(S_R/R^2\to I_w\).

Take an auxiliary integer Fourier grid \(\mathcal G_L\) of
side \(L=\lceil4R\rceil+4\), and write \(v_k(x)=w_R(x)e^{ik\cdot x}\).
On the actual disk use the Hermitian one-body matrix
\[
 B_R=L^{-2}\sum_{k\in\mathcal G_L}
         g(k)|v_k\rangle\langle v_k|\otimes \sigma_z.
 \tag{Modes.1}
\]
The grid constructs a finite matrix, not a state or extra modes.
Both endpoints of each entry are inside the disk. No
orthogonality of the tapered vectors is assumed: each summand
has rank at most two, and only \(O((1+Lb)^2)=O(R^\beta)\)
grid points contribute. Thus the rank bound is exact.
Diagonalize \(B_R\) on the physical disk and read just its
nonzero eigenmodes. A single one-particle unitary implementing
that basis, followed by the occupied-or-empty readouts, gives
the actual statistic \(X_R=d\Gamma(B_R)\) as a weighted sum
of the observed bits. No later noncommuting measurement is used.

\paragraph{Grid and true-state estimates.}
For \(F=g^2\) or \(g/|q|\), the derivative bound
\(|\nabla F|\le C|q|^{-3}\) holds in the cutoff rings as well
as the annulus. Riemann cells on the grid have side \(O(1/L)\);
all cells meeting the support have comparable radii, since
\(La\to\infty\). The quadrature error is
\(O(L^{-1}\int_{a/2}^{3b}r^{-3}r\,dr)=O((La)^{-1})\).
The cutoff rings contribute bounded terms and radial integration
with \(d\mu=(2\pi)^{-2}d^2q\) gives
\[
 L^{-2}\sum_k g(k)^2
  =\frac{\kappa}{2\pi}\log R+O(1),\qquad
 L^{-2}\sum_k g(k)/|k|
  =\frac{\kappa}{2\pi}\log R+O(1).                      \tag{Modes.2}
\]
Zero contributions at the origin are interpreted as zero.
The exact finite sum below needs no physical image subtraction.
In comparison with a continuum Fourier multiplier, its Poisson
images are also negligible: the \(N\)-th symbol derivatives have
\(L^1\) bound \(C_Na^{1-N}\), and for two supported sites the
nonzero images have distance at least \(cL|\ell|\).
For \(N>2\) their sum is \(O_N(a(Ra)^{-N})\), by integration
by parts and summation over \(\ell\in\mathbb Z^2\setminus\{0\}\).
At fixed \(\delta\) this can beat any prescribed inverse power.

Let \(D_m(q)=\operatorname{tr}_{\rm orb}
[(P_{+m}(q)-P_{-m}(q))\sigma_z]\).
Writing \(v^2=\sin^2q_1+\sin^2q_2\) and \(z_0=2-\cos q_1-\cos q_2\),
the exact Pauli trace gives, almost everywhere,
\[
 D_m(q)=-\int_{-m}^m
          \frac{v^2}{[v^2+(z_0+s)^2]^{3/2}}\,ds.
\]
It is bounded by two in magnitude. On \(a/2\le |q|\le3b\) it
equals \(-2m/|q|\,[1+o(1)]\) uniformly, since
\(v^2=|q|^2+O(|q|^4)\), \(z_0=O(|q|^2)\) and \(m/a\to0\).
If \(\widehat w_R(\xi)=\sum_x w_R(x)e^{-i\xi\cdot x}\),
the exact signed mean gap under the infinite-state covariances is
\[
 \Delta_R=L^{-2}\sum_k g(k)
              \int |\widehat w_R(q-k)|^2D_m(q)\,d\mu(q).
 \tag{Modes.3}
\]
The nonnegative smearing kernel \(|\widehat w_R|^2/S_R\) integrates
to one. Repeated finite differences in a largest Fourier coordinate
give \(|\widehat w_R(\xi)|\le C_JR^2(1+R|\xi|)^{-J}\) for every
fixed \(J\). Restrict the central convolution to
\(|q-k|\le d=\sqrt{a/R}=o(a)\). There \(D_m(q)=-2m/|k|\,[1+o(1)]\)
uniformly at every selected tag. Outside it the smearing mass is
\(O_N((Ra)^{-N})\) for arbitrary fixed \(N\). Since
\(m/|k|\ge m/(2b)\), this tail times the bounded true trace is
\(o(m/|k|)\) for large enough \(N\). Thus (Modes.3), with the
same taper at both masses, gives
\[
 \frac{\Delta_R}{R\sqrt{\log R}}
      \ \longrightarrow\ -\frac{t\kappa I_w}{\pi}.
 \tag{Modes.4}
\]
The factor two in the trace is the difference between the two
opposite masses, not a second occupied band or copy.

For the actual disk expectation, the infinite projection may be
used in the Wick formula since \(B_R\) is disk-supported:
\[
 \operatorname{Var}_{s}(d\Gamma(B_R))
     =\operatorname{Tr}\big(P_s B_R (1-P_s)B_R\big)
     \le \|B_R\|_{\rm HS}^2 .
\]
Equivalently one uses the nonprojective compressed covariance on
the disk; no disk purity or independent count model is assumed.
The auxiliary Fourier multiplier with symbol \(g(k)\sigma_z\)
has squared HS norm \(2\sum_k g(k)^2\). Compression to the
physical sites and multiplication by \(w_R\) on both sides
are contractions, bounding \(\|B_R\|_{\rm HS}^2\) by this norm.
It is \(O_\beta(R^2\log R)\) by (Modes.2).

\paragraph{A nonzero advantage from the observed counts.}
Center \(X_R\) by the midpoint of its two known model means and
divide by \(R\sqrt{\log R}\), obtaining a common statistic \(Z_R\).
The absolute expectation difference tends to
\(d_0=t\kappa I_w/\pi>0\), and each variance has some finite common
limsup bound \(V_\beta\). For any two actual count laws \(\nu_\pm\),
Cauchy--Schwarz with their sum as weight gives
\[
 |\mathbb E_+ Z_R-\mathbb E_- Z_R|^2
 \le 2\,\operatorname{TV}(\nu_+,\nu_-)
           [\mathbb E_+ Z_R^2+\mathbb E_- Z_R^2].
\]
The squared density difference divided by the sum is bounded
pointwise by the absolute density difference, accounting for the
factor two. Consequently the liminf of their TV is at least
\(d_0^2/(4V_\beta+d_0^2)>0\). This bound uses only the measured
occupation probabilities, not an added oscillator, an assumed
central limit theorem, or optimized Gaussian detection.

\section{A quantitative threshold for the same count budget}
\label{sec:count-threshold}

For the very same \(B_R\) of Section~\ref{sec:positive-poly-modes},
let \(H_R=R\sqrt{\log R}\) and \(I_j=\int w^j\) (\(j=2,4\)).
At each fixed \(t>0\), with the cutoff parameters and taper fixed,
the centered count satisfies
\[
 \frac{X_R-\mathbb E_sX_R}{H_R}
       \ \Longrightarrow\ \mathcal N(0,\kappa I_4/(2\pi)),
 \qquad s=\pm m .
 \tag{CountCLT.1}
\]
In particular the midpoint threshold of the two known means has
binary-output TV tending to
\[
 2\Phi\!\left(t\sqrt{\kappa/(2\pi)}\,I_2/\sqrt{I_4}\right)-1,
 \tag{CountCLT.2}
\]
where \(\Phi\) is the standard normal CDF. Thus the supremal TV at
a count budget \(C_\beta R^\beta\) has liminf at least
\(2\Phi(t\sqrt\beta/2)-1\) for a sufficiently large fixed \(C_\beta\).
This is an achievable lower envelope, not a converse or convergence
of the whole count distribution in TV.

\paragraph{Projected variance.}
For estimates only let \(M_g\) be the infinite-lattice multiplier
\(g(k)\sigma_z\), \(W\) multiplication by \(w_R\), and
\(\widetilde B=W M_g W\). The Poisson-image estimate of Section
\ref{sec:positive-poly-modes} gives
\(\|B_R-\widetilde B\|_{\rm HS}=o(H_R)\), by summing squared
entry errors over the two disk endpoints and taking sufficiently many
derivatives. Only \(B_R\), with its original strict rank bound,
is measured.

For \(P=P_s,\ Q=1-P\), put \(F=Q M_g P\). The occupied-to-empty
block obeys the exact identity
\[
 Q\widetilde B P-W^2F
   =[Q,W]M_g WP+WQ M_g[W,P]+W[F,W].
 \tag{CountCLT.3}
\]
Here \(\int |h|^2|\widehat w_R(h)|^2\,d\mu(h)=O(1)\) by
Parseval applied to nearest-neighbor taper differences; from
discrete smoothness its tail mass for \(|h|>a/2\) is at most
\(C_N R^2(Ra)^{-N}\). For the first mixed commutator, its momentum
kernel contains
\((P(k)-P(l))\widehat w_R(k-l)g(l)\). If the transfer is at
most \(a/2\), the segment stays at radius at least \(|l|/2\)
and \(\|\nabla P_s\|\le C/|l|\) along it, since \(a\gg m\).
Its squared HS norm there is bounded by a constant times
\[
 \int |h|^2|\widehat w_R(h)|^2\,d\mu(h)
       \int \frac{g(l)^2}{|l|^2}\,d\mu(l)=O(a^{-2}).
\]
In the complementary region boundedness of the projections
gives \(O_N(H_R^2(Ra)^{-N})\). This treats \([Q,W]M_g\)
and, by adjunction, \(M_g[W,P]\); no global projection derivative
at the cone is needed. For \(F\), the combined smooth annular
symbol satisfies \(\|\nabla F\|_{L^2}=O(a^{-1})\), by differentiating
the cutoff, \(g\), and projections on their common annulus.
The squared \(L^2\) translation difference is bounded by
\(|h|^2\|\nabla F\|_{L^2}^2\), so the third commutator is also
\(O(a^{-1})\) in HS norm. All errors in (CountCLT.3) are \(o(H_R)\).

The exact Wick variance is \(\|Q_sB_RP_s\|_{\rm HS}^2\).
By (CountCLT.3) and the image bound we can use \(W^2F\) in this
squared norm to error \(o(H_R^2)\). Its translation-invariant
rows and lattice Parseval give
\[
 \|W^2F\|_{\rm HS}^2
  =\Big(\sum_x w_R(x)^4\Big)
       \int g(k)^2[1-n_{s,z}(k)^2]\,d\mu(k).
\]
The orbital trace here is \(\operatorname{tr}(P_s\sigma_z
 Q_s\sigma_zP_s)=1-n_{s,z}^2\), for one occupied band. It is
not the total two-orbital HS norm of the unprojected symbol.
Uniformly on the annulus \(|n_{s,z}|\le C(b+m/a)=o(1)\).
The radial integral and taper Riemann sum yield the claimed variance
coefficient \(\kappa I_4/(2\pi)\). The signed mean gap remains
\(\text{(Modes.4)}\) from the exact finite-grid observable; no proxy
mean is substituted.

\paragraph{Dimension-independent determinant expansion.}
Let \(A=B_R/H_R\) on the physical disk and \(C=pP_s p\) its
true compressed covariance. The auxiliary grid gives
\(\|A\|\le a^{-1}/H_R=o(1)\), while \(\|A\|_{\rm HS}^2=O(1)\).
For fixed real \(u\) the characteristic function of the actual
weighted count is
\(\det[I+C(e^{iuA}-I)]\): diagonalize \(A\) and expand the
product of occupation effects by exact Wick principal minors.
This argument is valid also for eigenvalues of \(C\) at zero or one.

Put \(D=e^{iuA}-I\) and \(U=CD\). The spectral theorem and
scalar Taylor remainders give \(\|U\|=O_u(\|A\|)\),
\(\|U\|_{\rm HS}=O_u(\|A\|_{\rm HS})\),
\(\|D-iuA\|_{\rm HS}=O_u(\|A\|\|A\|_{\rm HS})\), and
\(\|D-iuA+(u^2/2)A^2\|_1=O_u(\|A\|\|A\|_{\rm HS}^2)\).
The trace log tail from order three on is
\(O_u(\|A\|\|A\|_{\rm HS}^2)\), using
\(|\operatorname{Tr} U^j|\le\|U\|^{j-2}\|U\|_{\rm HS}^2\)
when \(\|U\|\le1/2\). The HS product bound controls the same
error in replacing the quadratic term by \(-(u^2)(CA)^2\).
Thus the trace log is
\[
 iu\,\operatorname{Tr}(CA)
 -\tfrac12u^2[\operatorname{Tr}(CA^2)-\operatorname{Tr}(CACA)]
 +o(1).
\]
The first trace is the exact (possibly large) mean in units \(H_R\),
and the bracket is the normalized Wick variance. Subtract the
mean before applying the continuity theorem for characteristic
functions; this proves (CountCLT.1).

\paragraph{Decision rule and limit order.}
After common midpoint centering the two limiting means are
\(\mp\kappa I_2t/(2\pi)\). The threshold at zero is a continuity
point of both limiting normals. This proves (CountCLT.2), using only
weak convergence; no TV convergence to a continuous distribution
is claimed. Cauchy--Schwarz bounds \(I_2/\sqrt{I_4}\le\sqrt{\pi}\),
and fixed smooth tapers approaching the unit-disk indicator
as a family make the ratio approach \(\sqrt{\pi}\).
Taking these taper choices and \(\delta\downarrow0\) only
\emph{after} each disk limit gives the stated lower envelope.
The rank constant comes from the fixed outer annular radius and
can be chosen independent of these fixed choices. No additional
quantum measurement or mode is used in this optimization.

\section{A detector without the signal-strength label}
\label{sec:unlabelled-strength}
The optimal fixed-strength curve does not describe the performance of one
detector when the strength used on a trial is not supplied to it. Keep the
same clean physical disk, exactly one copy, and two distinct fixed allowed
strengths \(t_1,t_2>0\). The detector may know the two allowed values but
must use the same effect \(0\le E_R\le I\) to report the positive sign.
Write \(S_{i,R}=\operatorname{Tr}E_R(\rho_{+t_i,R}-\rho_{-t_i,R})\),
where the masses are \(\pm t_i/(R\sqrt{\log R})\), and put
\(d_i=\sqrt{1-e^{-t_i^2/2}}\). This score is twice the equal-prior
excess success probability. With \(a_i=t_i/(2\sqrt2)\), define
\[
 C_e=\frac{\cosh(a_1a_2)}
              {\sqrt{\cosh(a_1^2)\cosh(a_2^2)}},\qquad
 C_o=\frac{\sinh(a_1a_2)}
              {\sqrt{\sinh(a_1^2)\sinh(a_2^2)}},\qquad
 w=\frac{C_o-C_e}{2}.
\]
For any sequence of disk effects,
\[
 \liminf_{R\to\infty}\sum_{i=1}^2 (1-S_{i,R}/d_i)
       \ \ge\ 1-\sqrt{1-w^2}\ >0.
 \tag{Shared.1}
\]
In particular the worst absolute loss from the two individually optimal
scores has limit inferior at least
\(\tfrac12\min(d_1,d_2)(1-\sqrt{1-w^2})\).
This is a quantitative incompatibility bound, not a claim about the
optimal compromise; it covers even unrestricted disk effects.

\paragraph{One common auxiliary Slater family.}
Use the periodic boxes and order of limits of
Section~\ref{sec:optimal-fixed-signal}, with one zero-mass projector
\(P_0\) and one filled vector \(\Omega_0\) in each box. At the single
undefined grid point fix the occupied pole of \(P_0\) arbitrarily;
a bounded polar rotation mapping it to the signed target exists.
Other isolated zeros can use zero rotation. Away from those points
the exact generator for \(0\) to \(s\) is
\(A_s(k)=(\theta_s-\theta_0)e_\varphi\cdot\sigma/2\).
It has the same low and high bounds as in the two-mass comparison,
with \(|s|\) replacing \(m\), since it integrates the same first
derivative over the interval from zero to \(s\). Thus dropping its
cross-disk block has projective cost \(o(1)\) for each of the four
fixed signed strengths. The exterior diagonal block can then be
omitted without changing the reduction to the disk.

Set \(h_R=(R\sqrt{\log R})^{-1}\). Use a smooth radial cutoff \(\chi_R\)
that is zero for \(r\le 1/(2R)\), one for \(r\ge 1/R\), and between
zero and one elsewhere. Define \(X_R=pB_Rp\), where \(B_R\) is the multiplier
with matrix symbol \(\chi_R h_R (\partial_s\theta_s)_{s=0}
 e_\varphi\cdot\sigma/2\). The norm \(\|B_R\|=O(h_R R)\).
For each fixed signed \(u\), the discarded low part of \(pA_{u h_R}p\)
has squared Hilbert--Schmidt norm at most
\(O(R^2 |u h_R|^2(1+\log(1/(R|u h_R|))))=o(1)\) for \(u\ne0\)
and is zero for \(u=0\). On the retained region near the cone the error
from Taylor expansion is bounded pointwise by \(C_u h_R^2/r^2\)
because the second polar derivative is \(O(r^{-2})\) there; away from
the cone the smooth matrix derivative bounds are uniform. Squaring
and using the finite-row Parseval bound gives \(O(R^4h_R^4)=o(1)\)
for the squared compressed error. Therefore, in the ordered limits,
\[
       \|pA_{u h_R}p-uX_R\|_{\mathrm{HS}}=o(1).
\]
The same Slater projective-speed bound applied to a linear
interpolation between the two generators shows that the true four
disk states are within \(o(1)\) half trace distance of the
restrictions of
\[
    \psi_{u,R}=\exp[-iu(\mathrm d\Gamma(X_R)-
                  \operatorname{Tr}(P_0X_R))]\Omega_0,
    \qquad u\in\{t_1,-t_1,t_2,-t_2\}.
\]
All estimates here use the box limit first at fixed disk. Equivalently,
choose any diagonal boxes sufficiently large to approximate the finite
number of disk states, traces and row estimates to within \(1/R\).
One never combines purifications chosen separately for the two tests.

\paragraph{Full complex Gram matrix.}
Here \(\|X_R\|=o(1)\) and \(\|X_R\|_{\mathrm{HS}}=O(1)\). For fixed real
\(\tau\), the overlap of a filled vector with its rotation by
\(e^{-i\tau X_R}\) is the determinant of the compression to the
occupied space. Expand the trace log of
\(I+P_0(e^{-i\tau X_R}-I)P_0\) there, using the power series on
the norm ball of radius \(1/2\). The linear term is
\(-i\tau\operatorname{Tr}(P_0X_R)\). The second-order term is
\(-\tau^2 V_R/2\), where
\(V_R=\operatorname{Tr}(P_0 X_R(1-P_0)X_R)\).
The scalar exponential's third remainder has trace norm
\(O_\tau(\|X_R\|\|X_R\|_{\mathrm{HS}}^2)\);
in the quadratic term multiplication of the two Hilbert--Schmidt
factors gives the same error after linearizing. The trace of the
\(j\)-th log power for \(j\ge3\) is bounded by its operator norm
to power \(j-2\) times the squared Hilbert--Schmidt norm of the
first power, so the log tail also has that order. Exact centering
removes the linear phase.

To fix the variance normalization, \(X_R^2\le pB_R^2p\).
The occupied orbital trace is one at each lattice momentum, and the
symbol \(B_R(k)^2\) is scalar in the orbitals. The finite-box
normalization of (Match.4) gives
\[
 V_R\le |D_R|h_R^2\int\frac{\chi_R(k)^2 b^2}{4(b^2+z^2)^2}
                      \,d\mu(k)+o(1)=\tfrac18+o(1).
\]
Indeed the integrand without the cutoff is \(1/(4r^2)+O(1)\) near
the origin, so the integral is \((8\pi)^{-1}\log R+O(1)\).
For the two signed states of strength \(t_1\), the squared overlap is
\(\exp[-4t_1^2 V_R+o(1)]\). By restriction, the fixed-strength disk
distance in (Match.1) cannot exceed the corresponding pure distance
plus \(o(1)\); hence \(\liminf V_R\ge1/8\). The centered common Gram
matrix consequently converges to
\(\langle\psi_{u,R},\psi_{v,R}\rangle\to e^{-(u-v)^2/16}\).
It agrees with real oscillator coherent vectors
\(\lvert u/(2\sqrt2)\rangle\). This auxiliary representation gives a
converse, not a physical implementation of oscillator measurements.

\paragraph{Two incompatible Helstrom decisions.}
For each pair the positive and negative pure-state difference
eigenvectors are the normalized sum and difference of its orthonormal
even and odd cats, divided by \(\sqrt2\); the eigenvalues are
\(\pm d_i\). In the box this also holds with a phase adjustment of
the pair overlap tending to one. The overlaps of their even and odd
cats at distinct strengths converge respectively to \(C_e\) and \(C_o\),
and the even--odd cross overlaps vanish in the limit, by the full Gram
matrix. Thus the modulus of the overlap of the first positive and
second negative eigenvectors tends to \(w>0\). In fact
\(x\mapsto\log\tanh(e^x)\) has derivative \(2e^x/\sinh(2e^x)\)
strictly decreasing since \(y\mapsto\sinh(y)/y\) strictly increases
for \(y>0\). Strict concavity at \(x=\log a_i^2\) gives
\(\tanh(a_1a_2)>\sqrt{\tanh(a_1^2)\tanh(a_2^2)}\),
whence \(C_o>C_e\).

Extend a common disk effect to the full box by the identity on the
exterior. Its normalized score deficit in each pure pair is the
sum of the missed-positive and false-positive probabilities on the
pair's two eigenvectors. The sum of the two deficits includes the
missed-positive probability on the first positive eigenvector and the
false-positive probability on the second negative eigenvector. For two
normalized pure vectors \(v,v'\), those two errors for any effect sum
to at least \(1-\sqrt{1-|\langle v,v'\rangle|^2}\), by the
two-dimensional spectrum of their projector difference. Replacing
the pure-pair normalizations by \(d_i\) and the reduced states by the
true disk states costs \(o(1)\) uniformly in the effect. This proves
(Shared.1). To obtain the absolute worst loss for finite \(R\), use
the nonnegative deficits from each finite-\(R\) optimal disk score
and then (Match.1). No extra count restriction, continuum of strengths,
or multicopy conclusion is inferred.

\section{Sharp capacity of a retained mode subspace}
\label{sec:retained-mode-capacity}
Keep the known fixed strength \(t>0\) and the same two true
single-copy disk states. Select one common \(k_R\)-dimensional
one-particle subspace of the disk, retain its modes, and discard
all orthogonal modes. A number-preserving joint effect on the
retained modes is allowed; it is not restricted to reading their
individual occupations. Let \(D_R(k_R)\) be the optimized half
trace distance of these reduced states. This permits no additional
physical modes, whether during selection or readout.
If \(0<\beta<2\) and \(\log k_R/\log R\to\beta\), then
\[
           \lim_{R\to\infty}D_R(k_R)
             =\sqrt{1-e^{-\beta t^2/4}} .
 \tag{Space.1}
\]
At \(\beta=0,2\) the formulas join the zero and whole-disk curves,
respectively, with the natural condition \(k_R\le\dim\mathcal H_R\).
Thus the previously found occupation-only lower envelope is
not being used as an equality here. The bound applies to it as
a converse, and the attaining measurement below is a joint
effect that need not be implementable by one Gaussian unitary
and fixed-basis occupations.

\paragraph{Why high momenta cannot rescue a small frame.}
Let \(P_+\), \(P_-\) and \(A\) be the projections and the exact
relative rotation from Section~\ref{sec:optimal-fixed-signal},
so the two full Slater states are related by \(e^{-iA}\) in a
periodic box. For \(0<\beta<2\) set \(b=\sqrt{k_R}/R\) and
split \(A=A_<+A_>\) by a smooth radial cutoff equal to one up
to \(b\) and zero beyond \(2b\) in the low part.
The multipliers commute, including the harmless isolated grid
choices, so the high rotation is applied to the low-rotated
Slater vector. The operator norm of \(A_>\) is \(O(m/b)\).
For any selected frame projector \(q\le p\), where \(p\)
projects on the disk, the squared Hilbert--Schmidt norm of
\(A_>-(1-q)A_>(1-q)\) is at most
\(2\|qA_>\|_2^2\le C k_R m^2/b^2=o(1)\).
Interpolating between these two generators uses the same
Slater projective-speed estimate as in Section~\ref{sec:optimal-fixed-signal}.
A rotation on the orthogonal complement has no effect on
restriction to \(q\). Thus on the retained modes the high
rotation can be omitted with uniform \(o(1)\) error. This is
not a claim that the high rotation is invisible to the full disk.

Now bound the remaining \(q\)-distance by the distance on the
whole disk for the states with only the low rotation. Its cross
block at \(p\) is negligible. The part below \(1/R\) obeys
the old finite-row \(o(1)\) Hilbert--Schmidt bound, and the
remaining symbol has \(L^2\)-norm \(O(m\sqrt{\log R})\) and
gradient \(L^2\)-norm \(O(mR)\), as in the earlier shift estimate.
The additional high cutoff derivative contributes \(O(m/b)\)
to the gradient norm, which is no larger. The same boundary
annulus count hence gives a vanishing cross block. Compress
to \(X=pA_<p\), with \(\|X\|=O(mR)=o(1)\) by the
old low-momentum Schur bound and \(\|X\|_2=O(1)\).
In the Slater overlap variance use
\(X^2\le pA_<^2p\), the fact that the squared multiplier is
scalar in orbital space, and \(\operatorname{tr}_{\rm orb}P_+=1\)
as in (Match.4). With \(R\to\infty\) after box size at fixed \(R\),
\[
 \operatorname{Tr}(P_+X(1-P_+)X)
 \le |D_R|\left[\frac{m^2}{2\pi}\log(b/m)+O(m^2)\right]+o(1)
 =\frac{\beta t^2}{4}+o(1).
\]
The integral uses the same single-cone expansion of the true
angle as (Match.4) on \(m\le |k|\le b\); the transition, the
bounded inner disk, and the integrable error cost \(O(m^2)\).
All tail errors leading to the overlap estimate are uniform
in the chosen frame, and the mode dimension is finite at each
fixed \(R\). The pure-state squared-overlap lower bound from
(Match.3) and partial trace give the upper side of (Space.1).
At \(\beta=0\), the proof of (Count.1) already bounds the
selected-mode trace distance itself, not merely the count
statistic. At \(\beta=2\) the full-disk bound suffices.

\paragraph{Two quadratures in one selected physical frame.}
Choose \(0<\beta'<\min(2,\beta)\) and \(0<\delta<\beta'/2\),
\(a=R^{-1+\delta}\), \(b'=R^{-1+\beta'/2}\).
In the two filters of (G), replace their radial multiplier by
\[
       F_\pm(k)=\chi(E_0(k)/a)\,\zeta(E_0(k)/b')\,
                    E_0(k)^{-1/2}P_\pm^0(k),
\]
where \(\chi\) is the existing low cutoff and the smooth
\(\zeta\) is one up to one and zero from two onward.
Take the same taper \(w\) supported at a fixed radius \(\rho<1\)
and the same middle factor \(W_R\sigma_z\).
Use a Fourier grid of side \(L=\lceil4R\rceil+4\), only
to build the filters. Let \(\widetilde F_\pm\) be the finite-grid
multiplier restricted at both endpoints to sites of the true disk.
Its range lies in the span of the two-orbital plane waves restricted
to the disk at the grid momenta \(E_0\le2b'\). Both ranges
lie in this same subspace, of dimension \(O((Lb')^2)=O(R^{\beta'})\).
Consequently \(T=\widetilde F_+W_R\sigma_z\widetilde F_-\),
its adjoint, and their two Hermitian combinations are supported
on that \emph{same} selected frame, which fits the allowed
budget eventually. The grid gives an observable, not a
replacement Hamiltonian or covariance.

Here is a norm check for this finite-rank realization. The
annular symbols have \(j\)-th derivative \(L^1\) norms
\(O_j(a^{3/2-j})\) for every integer \(j\ge2\):
on the annulus integrate \(r^{-1/2-j}\) radially, and both
cutoff rings obey the same bound. Smoothness at the torus seam
is automatic for large \(R\). Poisson summation for an entry
whose site difference has length at most \(2R\) therefore
bounds its nonzero images by
\(O_j(a^{3/2}(La)^{-j})\) for \(j>2\).
The trace norm of the resulting disk matrix error is at most
a fixed multiple of \(R^3\) times the maximal entry error
(by the Hilbert--Schmidt bound and finite dimension).
Thus it is smaller than any fixed inverse power of \(R\).
There is also super-algebraic trace accuracy in comparing the
disk-compressed ideal product with its full-space filtered
version: approximate each signed energy factor by the
Chebyshev construction following (G) with degree
\(\lfloor R^{1-\delta/2}\rfloor\). The derivatives are still
bounded by \(C_j a^{-1/2-j}\) including the new outer ring,
and \(a\) times the degree diverges by a power. The finite-hop
product through \(W_R\) is entirely inside the true disk, and
telescoping against the ideal factors uses
\(\|W_R\|_1=O(R^2)\). Combining these comparisons lets us
compute the exact selected-frame limits with full-lattice
momentum integrals for the ideal filters. It does not allow
measuring those ideal nonlocal operators.

For explicit normalization put \(\kappa=\beta'/2-\delta\).
Every cone integral used in (H)--(I), now with the squared
or fourth power of the annular cutoff, has its main
\((2\pi)^{-1}\log(1/a)\) replaced by
\((2\pi)^{-1}\log(b'/a)=\kappa\log R/(2\pi)\).
Indeed the symbol equals its uncut value between fixed
multiples of \(a\) and \(b'\), the Pauli trigonometric
corrections integrate to \(O(1)\), and each cutoff ring
has bounded logarithmic width. The mean formula keeps the
same sign and \(|s|/a=o(1)\) for \(s=\pm m\).
In the two-momentum freeze, \(\|F_\pm\|\le Cr^{-1/2}\) and
\(\|\nabla F_\pm\|\le Cr^{-3/2}\) on both rings. For transfer
\(|q|\le c a\), the radius along the segment remains comparable;
the derivative of the full right factor including the true
\(Q_s\) gives \(O(r^{-2})\) for the product amplitude.
With \(\||q|\widehat w_R\|_2=O(1)\) this yields Hilbert--Schmidt
error \(O(a^{-1})\), while the tail beyond \(ca\) is
super-algebraically small after the same polynomially bounded
amplitudes. The identities (H) still apply because only a
common scalar cutoff was introduced; this keeps the oriented
imaginary covariance \(+i\) rather than replacing the pair
by classical real quadratures.

Consequently with normalization
\(R\sqrt{\log R}\sqrt{\kappa I_2/(2\pi)}\),
the true selected-frame quadratures have limiting signed mean
\(\pm\lambda\) in the first component and zero in the second,
where \(\lambda=t\sqrt{\kappa/(2\pi)}\,I_1/\sqrt{I_2}\).
The ordered centered covariance is precisely
\(\left(\begin{smallmatrix}1&i\\-i&1\end{smallmatrix}\right)\);
the one-body norm tends to zero as
\(O(1/(aR\sqrt{\log R}))\) and the Hilbert--Schmidt norm is
bounded, as required for (K)--(L).
The ordered determinant and Weyl-effect transfer of Sections
on the local quadratures now apply on the selected frame:
every polynomial, functional calculus and bounded effect
appearing there acts as identity off that frame in the
fermionic observable representation. There are no ancillary
modes or uncontrolled larger-disk operations.
It follows that its attained lower envelope is
\(\sqrt{1-e^{-\lambda^2}}\). After the disk limit, take
smooth nonnegative tapers approaching the unit disk so that
\(I_1^2/I_2\to\pi\), let \(\delta\downarrow0\), and take
\(\beta'\uparrow\beta\). This gives the matching lower side,
also at \(\beta=2\) by using \(\beta'<2\).
The allowed effect may depend on the known \(t\); this is
separate from the common-effect strength-label problem.

\section{One compressed detector for two unlabelled strengths}
\label{sec:compressed-compound}
Sections~\ref{sec:unlabelled-strength} and \ref{sec:retained-mode-capacity}
leave a combined question: if a detector must both compress the
disk and operate without the strength label, what fraction of
each labelled optimum can a single joint effect guarantee?
Let \(t_1,t_2>0\) be distinct fixed strengths, known as a set
to the detector. Freeze \(0<\beta\le2\), a mode budget
\(\log k_R/\log R\to\beta\), and one common passive frame and
joint effect on the retained modes for all four possible states.
Define \(a_i=t_i\sqrt\beta/4\), \(d_i=\sqrt{1-e^{-4a_i^2}}\);
the latter are the separate labelled capacities.
For a chosen frame and effect let the score be
\(S_{i,R}=\operatorname{Tr}E_R(\rho_{+t_i,R}-\rho_{-t_i,R})\)
on the retained modes. Optimize \(\min_i S_{i,R}/d_i\)
over both the common frame and effect.
Writing
\[
 e=\frac{\cosh(a_1a_2)}
           {\sqrt{\cosh(a_1^2)\cosh(a_2^2)}},\qquad
 o=\frac{\sinh(a_1a_2)}
           {\sqrt{\sinh(a_1^2)\sinh(a_2^2)}},
\]
the optimal fraction converges to
\[
 \boxed{\displaystyle
   F_\beta(t_1,t_2)=
   \sqrt{\frac{1+eo+\sqrt{(1-e^2)(1-o^2)}}{2}}\ <1 .}
 \tag{JointLabel.1}
\]
More generally, for any \(p\in[0,1]\) the optimized limiting
weighted score \(p S_{1,R}/d_1+(1-p)S_{2,R}/d_2\)
is
\[
       \sqrt{p^2+(1-p)^2+
             2p(1-p)\bigl(eo+\sqrt{(1-e^2)(1-o^2)}\bigr)} .
 \tag{JointLabel.2}
\]
The same physical selection serves the two strengths in the
attaining construction. These are joint-effect results, not
claims about ordinary count readout or an infinite parameter
family. The finite-dimensional optimization is related to the
least-favorable-prior formulation of
\href{https://arxiv.org/abs/quant-ph/0504048}{D'Ariano, Sacchi and Kahn};
here the objective is a worst \emph{fraction} of each sign
optimum, not just binary testing with an unknown sign prior.

\paragraph{A common finite-family converse after selection.}
Take all four signed parameter values \(u\in\{\pm t_1,\pm t_2\}\)
and their exact polar rotations from one common zero-mass Slater
state in the auxiliary periodic box, as in
Section~\ref{sec:unlabelled-strength}. For \(\beta<2\) truncate
each rotation by the \emph{same} outer smooth cutoff at
\(b=\sqrt{k_R}/R\). Omission of the high part costs \(o(1)\)
in the reduced state on the selected frame, uniformly over
frames: the high part commutes with the low part for that
parameter, and deleting its cross and selected blocks
has Hilbert--Schmidt cost \(O(\sqrt{k_R}|u|/(R\sqrt{\log R}\,b))\)
by the argument of Section~\ref{sec:retained-mode-capacity}.
For \(\beta=2\) no high cutoff is needed; bound the selected
states by the full-disk comparison. In both cases discard the
remaining cross-disk blocks, approximate the compressed
rotations by \(u X_R\) around zero, and center the common
second quantization at \(\operatorname{Tr}(P_0X_R)\).
The low part below \(1/(2R)\), the high-part polar Taylor
remainder, and the cross-disk blocks have the vanishing
norm bounds of Sections~\ref{sec:unlabelled-strength}
and \ref{sec:retained-mode-capacity}; multiplying the high
Taylor remainder by the outer cutoff only decreases its
finite-row norm. This provides a single auxiliary family
simultaneously close to all four retained states in their
respective reductions, not four independently chosen
purifications.

In the centered overlap expansion the variance is
\(V_R=\operatorname{Tr}(P_0 X_R(1-P_0)X_R)\).
By the scalar-square bound of (Match.4), with the half angle
from zero to one unit of the mass parameter, rather than
the two-endpoint angle,
\[
  0\le V_R\le
    \frac{|D_R|}{R^2\log R}\,
          \frac{\log(Rb)}{8\pi}+o(1)
      \longrightarrow \frac{\beta}{16}
      \quad\hbox{as an upper bound}.
\]
At \(\beta=2\) take \(b\) to be a fixed cone radius in this
normalization, incorporating the bounded far-cone integral.
The deep cutoff and the two smooth cutoff rings cause an
\(o(1)\) error. The earlier complex trace-log expansion works
with the same small operator norm and bounded Hilbert--Schmidt
norm. Along any subsequence \(V_R\to V\in[0,\beta/16]\)
the four-vector Gram converges to
\(\exp[-(u-v)^2 V/2]\), that of the real coherent vectors
\(|u\sqrt V\rangle\). These estimates are in the ordered box
limit; one may choose at each \(R\) a sufficiently large box
to make errors for the true finite disk and the four states
less than \(1/R\).

Every physical selected-frame effect extends to the full box,
so a subsequential score limit is attainable by an abstract
effect on these four auxiliary vectors. To see this even at a
singular limiting Gram, represent each finite family by the
columns of the positive square root of its \(4\)-by-\(4\) Gram
matrix. Compress its effect onto their span in this coordinate
space and extend it by zero on the complement. Passing to a
subsequence of the bounded effects and using continuity of
matrix square roots gives the assertion. Finally the Gram of
\(|u\sqrt{\beta/16}\rangle\) is the product of the Grams at
\(V\) and \(\beta/16-V\). The isometry into the tensor product
of the corresponding finite spans, followed by restriction to
the first factor, reproduces the smaller family. This is an
abstract converse, not a physical ancillary operation.
It shows that every subsequential physical score limit is
bounded by the same coherent discrimination experiment at
the amplitudes \(a_i\) above.

\paragraph{The coherent score calculation.}
Write \(E_i,O_i\) for the normalized even and odd cats from
\(|\pm a_i\rangle\) and let \(D_i\) be the coherent projector
difference divided by \(d_i\). Then
\(D_i=|E_i\rangle\langle O_i|+|O_i\rangle\langle E_i|\).
The positive part of \(pD_1+(1-p)D_2\) has trace equal to
the nuclear norm of the even--odd block
\(p|E_1\rangle\langle O_1|+(1-p)|E_2\rangle\langle O_2|\).
The squared Hilbert--Schmidt norm of this block is
\(p^2+(1-p)^2+2p(1-p)eo\). The product of its two singular
values is \(p(1-p)\sqrt{(1-e^2)(1-o^2)}\), by the determinants
of the two cat Gram matrices. Adding twice the product proves
(JointLabel.2) for the coherent experiment.
Its minimum in \(p\) is at \(p=1/2\), since
\(eo+\sqrt{(1-e^2)(1-o^2)}\le1\).
The normalized two scores are equal for the positive spectral
test of \((D_1+D_2)/2\), taken with weight \(1/2\) on the kernel:
the unitary swapping \(E_1,E_2\) in the even span and \(O_1,O_2\)
in the odd span commutes with this sum. This test attains
the fair fraction, and no test can beat the upper bound from the
equal-weight average. By the strict concavity argument in
Section~\ref{sec:unlabelled-strength}, \(e<o\) for distinct
positive amplitudes, giving the stated strict loss.

\paragraph{Transfer of a single joint effect.}
Use the same finite-grid selected frame and two quadratures
as in Section~\ref{sec:retained-mode-capacity},
with fixed cutoffs and taper first. Their exact ordered
determinants converge for each of the four masses in that
same frame, giving coherent amplitudes proportional to the
signed masses with the same proportionality constant.
For any effect on the coherent four-vector span, extend it
by weight \(1/2\) on its orthogonal complement. It is then
\((I+S)/2\) with \(S\) a self-adjoint finite-rank contraction
in that span. Each of its constituent outer products
\(|x\rangle\langle y|\) for coherent vectors is
\(D(x)|0\rangle\langle0|D(y)^*\).
Insert (7) between the two displacements and use the Weyl
relations: the integrand remains a Gaussian translated in
its argument with a unit-modulus phase. Thus \(S\) has an
absolutely integrable scalar Weyl weight, which can be made
adjoint-symmetric by taking its self-adjoint part. This step
does not require an infinite Fock operation in the physical
disk.

Use the reflected finite quadrature sums and continuous
clipping of (10)--(17) for this weight. Uniform boundedness
of the sums follows from its \(L^1\) norm, and their
oscillator limit is strong. Ordered-word convergence gives
expectations of the clipped physical effect for all four
states, with the same finite coefficients at every strength
and sign. The sequential limit first in \(R\) for each fixed
quadrature sum, then in its accuracy, realizes the coherent
scores with the smaller cutoff/taper parameter. Finally
let the taper and cutoffs approach the parameters of
(Space.1) so those amplitudes tend to \(a_i\).
The limiting scores of a fixed target effect depend
continuously on coherent amplitudes; the quadratures and
selection are always common across the two strengths.
This gives the two attained optima on the real selected
modes, including the equal-score effect for (JointLabel.1).

\section{A detector facing a compact continuum of unlabelled strengths}
Fix the same retained-mode exponent \(0<\beta\le2\) and a closed
nontrivial strength interval \(J=[t_-,t_+]\subset(0,\infty)\).
For a single common frame and effect write \(s_R(t)=S_R(t)/d_\beta(t)\)
as in Section~\ref{sec:compressed-compound}, where
\(d_\beta(t)=\sqrt{1-e^{-\beta t^2/4}}\), and take the infimum over
\(t\in J\) before optimizing the detector. For \(a=t\sqrt\beta/4\),
write \(E_a,O_a\) for the same normalized even and odd cats.
We prove the exact limiting variational formula
\[
 \lim_{R\to\infty}\sup_{\mathrm{frame},\,E_R}\inf_{t\in J}s_R(t)
   =\min_{\pi\in\mathcal P(J)}
        \left\|\int_J |E_{t\sqrt\beta/4}\rangle
              \langle O_{t\sqrt\beta/4}|\,d\pi(t)\right\|_1 .
 \tag{CompactLabel.1}
\]
The integral is trace class. In general the minimizing prior need
not be supported just at the two endpoints: below we give a strict
physical counterexample to endpoint sufficiency. The formula is
not an explicit solution of the prior optimization or a result
for occupation-only detectors.

\paragraph{Common finite-family scores.}
For any fixed finite strengths replace the four signed vectors in
Section~\ref{sec:compressed-compound} by their finite signed list.
The low/high cutoff, centred quadratic overlap, and common
compression error estimates hold simultaneously: the constants
can depend on that fixed list and the box can approximate all of it
at once. The finite Gram matrix square-root argument works in its
fixed finite dimension even at a singular Gram and gives the
coherent upper bound for every common physical frame. Conversely
the same attaining physical frame and exact ordered-quadrature
convergence apply at every strength in this finite list.
Any coherent effect on the span of the list extends by \(I/2\)
on its orthogonal complement. Its remaining finite-rank correction
is a linear combination of outer products of coherent vectors,
each having the integrable translated Gaussian Weyl weight of
Section~\ref{sec:compressed-compound}. The same approximating
quadrature sum and clipping thus realize every score in the list
with one joint effect; no detector choice is conditioned on the
actual strength.

The sign difference divided by \(d_\beta(t)\) is the self-adjoint
off-diagonal operator with blocks \(|E_a\rangle\langle O_a|\) and
its adjoint. For any finite strength prior its maximum weighted
score is the nuclear norm of the weighted inter-parity block,
since the full self-adjoint matrix has eigenvalues equal to the
signed singular values of that block. Finite convex minimax
duality then identifies the worst normalized score with the
minimum of this norm over all priors on the finite list.
These weights average strengths \emph{after} normalization,
not the two signs within each strength.

\paragraph{The net argument needs physical equicontinuity.}
We give it from the \(\beta=2\) full-disk comparison, not from
finite pointwise convergence. Keep \(|u|\le T\) for any fixed
\(T\), encompassing \(J\) and \(-J\).
In the full-disk common linearization of
Section~\ref{sec:unlabelled-strength}, the squared finite-row
inner part is bounded uniformly by a constant times
\[
 \sup_{|u|\le T} (R|u|h_R)^2
            [1+\log_+(1/(R|u|h_R))]=o(1)
\]
with value zero at \(u=0\). For the rest, the polar derivative
bounds above radius \(1/(2R)\), Taylor remainder and crossing
site estimate have constants controlled by fixed \(T\); the
common auxiliary linear generator \(X_R\) has bounded
Hilbert--Schmidt norm. Periodic-box approximation of the true
disk correlation entries at each fixed \(R\) is also uniform on
this compact signed interval: away from a small momentum
disk the symbols are jointly uniformly continuous, while
inside it their norm is bounded and its area and Riemann weight
are uniformly small. Wick expansion on a fixed finite disk
then transfers entrywise errors to trace norm; the box size
can be chosen for any prescribed \(R\)-dependent tolerance.
Thus the auxiliary vector family \(\exp[-iu\,d\Gamma(X_R)]\Omega_0\)
simultaneously approximates the full-disk states after restriction
with uniformly vanishing error (a common centering changes
only phase). Its projective speed is at most \(\|X_R\|_{\rm HS}\).
The full-disk half trace distance between the physical states
at \(u,v\) is therefore bounded by \(C_T|u-v|+o(1)\), uniformly.
This passes to any selected frame and hence to any common effect.
Since \(d_\beta\) is positive and Lipschitz on \(J\), the normalized
scores are equicontinuous up to the same uniform error.

For a fixed finite mesh in \(J\), the difference between its
minimum score and the interval infimum is bounded by a constant
times the mesh plus \(o(1)\), uniformly in physical detectors.
The equivalent coherent estimate follows from trace-norm
Lipschitz continuity of the rank-one maps on a positive compact
amplitude interval. Move any prior to the nearest mesh point:
its integral changes by at most a constant times the mesh in
trace norm. The integral map is continuous under weak convergence
of priors, for instance by uniformly approximating its continuous
trace-class integrand by a finite interpolation. Thus the minimum
exists. First take \(R\to\infty\) at a fixed finite mesh using the
finite-family argument, and then let its mesh tend to zero.
The upper and lower bounds agree with (CompactLabel.1).

\paragraph{A concrete strict endpoint deficit.}
Take normalized amplitudes \(a=(1/10,13/10,3)\), or physical
strengths \(t_i=4a_i/\sqrt{\beta}\), in the interval with these
endpoints. For the equal three-point prior form the even and odd
Gram matrices by the normalized \(\cosh\) and \(\sinh\) formulas
of Section~\ref{sec:compressed-compound}. If \(G_e=E^\top E\)
and \(G_o=O^\top O\) are their Cholesky factors, the nuclear
norm is that of \(B=EO^\top/3\). For every positive definite
matrix \(P\), Hilbert--Schmidt AM--GM gives
\[
 \|B\|_1\le
 \tfrac12\{\operatorname{Tr}P+\operatorname{Tr}(P^{-1}B^\top B)\}.
\]
Use the following real symmetric matrix, written with exact
decimal entries:
\[
 P=10^{-6}\begin{pmatrix}
 521686&145581&14009\\145581&175202&101370\\14009&101370&295900
 \end{pmatrix}.
\]
Its three leading principal minors are positive. The accompanying
rational interval calculation bounds the right hand side below
\(0.993\) and bounds the endpoint-only optimum (JointLabel.1)
above \(0.999\). More precisely the interval upper endpoint for
the former is \(<0.993\), and the interval lower endpoint for
the latter is \(>0.999\). It uses positive exponential series
with a bounded tail and rational brackets for square roots;
it does not rely on a fitted eigensolver or a sampled disk.
The equal three-point prior is admissible for the interval game
in (CompactLabel.1). Thus the actual interval optimum is below
the actual two-endpoint optimum even after reoptimization.
We do not claim that three points always suffice or that all
intervals exhibit a strict endpoint deficit.

\section{Every least-favorable strength prior has finite support}
On the fixed positive amplitude interval \([A,B]\), write \(v\) for
the limiting normalized value in (CompactLabel.1). Every minimizing
prior in that formula is supported on one finite set obtained from
any one optimal limiting binary test. Moreover, the number of
possible contact points has a computable bound depending only on
\(A,B\). Thus the continuum optimization reduces exactly to a
finite-node optimization with unknown nodes and weights; the
endpoint pair still need not suffice.

To see this, write the coherent score at \(a\) as
\(g_K(a)=\Re\langle E_a,K O_a\rangle\), where \(K\) is a
contraction from odd to even parity. Every such \(K\) is a
legitimate binary effect, by taking
\(\frac12\bigl(I+\left(\begin{smallmatrix}0&K\\K^*&0\end{smallmatrix}\right)\bigr)\).
Conversely the off-diagonal block of twice an effect minus the
identity is a contraction and produces this score. Weak operator
compactness attains \(\max_K\inf_{[A,B]}g_K\), since the
infimum of weak operator continuous functions is upper
semicontinuous. The trace-class prior integral is weakly
continuous in the prior in trace norm by finite interpolation
of its continuous integrand. Convex minimax therefore attains
the common value \(v\) with both strategies. It is bounded below
by \(v_0=2A e^{-B^2}>0\), by taking \(K=|0\rangle\langle1|\)
and dividing its unnormalized score \(2a e^{-a^2}\) by
\(d(a)=\sqrt{1-e^{-4a^2}}\le1\). Also \(v\le1\).

Fix any optimizing \(K\). Its score satisfies \(g_K(a)\ge v\)
throughout the interval. For every minimizing prior, its average
is at most \(v\) by the dual optimum, so that it is exactly
\(v\). By continuity the support of each optimizing prior lies
in the same closed contact set \(g_K(a)=v\).

The unnormalized score has an entire extension \(N(z)\).
In the oscillator number basis put
\(u_e(z)=\sum_{k\ {\rm even}}z^k|k\rangle/\sqrt{k!}\)
and similarly \(u_o\). Use \(2e^{-z^2}\) times the bilinear
pairing of these two analytic vectors through the entrywise
real part of \(K\). The latter operator is a contraction,
being the average of \(K\) and its basis conjugate. The
series converge locally in Hilbert norm and
\(|N(z)|\le 2e^{2|z|^2}\). On the positive real axis
\(N(a)=d(a)g_K(a)\), using the even and odd normalization
\(\cosh(a^2)\), \(\sinh(a^2)\).
Each contact is therefore a zero of
\[
       F(z)=N(z)^2-v^2(1-e^{-4z^2}).
\]
For \(z_0^2=i\pi/2\), the second term has a simple zero while
the zeros of a square are even-order. Hence \(F\) is not
identically zero. Its zeros on \([A,B]\), endpoints included,
are a finite set.

Here is one explicit bound. Set \(R_0=|z_0|+1\),
\(C_1=2e^{2R_0^2}\), and
\(\epsilon=\min\{1,2v_0^2|z_0|/C_1\}\).
Cauchy's estimate gives \(|N'(z_0)|\le C_1\).
If \(|N(z_0)|\ge\epsilon\), then
\(|F(z_0)|\ge\epsilon^2\).
Otherwise
\[
 |F'(z_0)|\ge 8v_0^2|z_0|-2\epsilon C_1
                  \ge 4v_0^2|z_0|.
\]
Cauchy's formula then gives a point within unit distance of
\(z_0\) with at least this modulus of \(F\). In either case
there is a center \(w\), \(|w|\le R_0\), with
\(|F(w)|\ge m_0=\min\{\epsilon^2,4v_0^2|z_0|\}>0\).
With \(R_*=B+R_0+1\), the whole interval lies within
radius \(R_*\) of \(w\). On radius \(2R_*\) the function
has modulus at most
\(M_0=5\exp(4(R_0+2R_*)^2)+1\).
Jensen's formula bounds the number of zeros in radius \(R_*\),
with multiplicity, by \(\log(M_0/m_0)/\log 2\);
take increasing radii tending to \(2R_*\) if a boundary
circle contains a zero. This bound is conservative. Using
its ceiling, minimize (CompactLabel.1) over that many
amplitudes in \([A,B]\) and probability weights, allowing
zeros and repetitions. This is an exact value formula.

Separately, a fixed verification mesh containing both
endpoints gives a quadratic certificate. If its largest
spacing is \(\Delta\), put \(M_2=\sup_{[A,B]}\|X''(a)\|_1\)
for \(X(a)=|E_a\rangle\langle O_a|\), finite by compact
positivity of the interval and analytic normalized cats.
For each contraction the scalar score has second derivative
bounded by \(M_2\). Linear interpolation between mesh
points differs from the score by at most \(M_2\Delta^2/8\).
Thus the mesh optimum lies between \(v\) and
\(v+M_2\Delta^2/8\), and its optimal test has interval score
at least that mesh optimum minus this error. This mesh
bound is not a claim that the true optimal support occurs
at the mesh points. The conclusions use the uniform
physical limiting comparison already established and make
no finite-disk support or occupation-only claim.

\section{A Poisson occupation test beyond the Gaussian-count slope}
\label{sec:rare-count}
For known masses \(\pm t/(R\sqrt{\log R})\) in the same true
lattice disk and a linear measured-mode budget, the joint-effect
benchmark is not an occupation-only achievability claim.
We show that the previously established Gaussian-count slope
\(1/\sqrt{2\pi}\) is not the optimum over all occupation
protocols, by measuring a nearly empty reference-band frame.
\subsection{Result}\label{result}

Write \(D_R=\{x\in\mathbb Z^2:|x|\le R\}\), \(m=t/(R\sqrt{\log R})\),
and set the half trace distance / classical total variation convention
to \(\mathrm{TV}=\sup_E|p_+(E)-p_-(E)|\). There exist a fixed constant
\(C\), an explicitly specified family of disk-local one-particle
orthonormal frames with at most \(CR\) measured modes, and a fixed
positive calibration \(u\), such that the total occupation count \(N_R\)
obeys \[
 \mathcal L_{\pm m}(N_R)\xrightarrow[R\to\infty]{\mathrm{TV}}
 \operatorname{Pois}\big(H(u\mp t)^2\big),
 \qquad H=\frac{A\kappa}{8\pi},
\] for each fixed sufficiently small \(t>0\). Here \(\kappa=49/100\),
and the interior packet geometry below has \(A>0.9\pi\). Take
\(u=(2H)^{-1/2}\). Reading the same bits in both worlds and deciding
using the single event \(N_R=0\) gives limiting advantage \[
 V(t)=e^{-H(u-t)^2}-e^{-H(u+t)^2}.
\] In particular \[
 \lim_{t\downarrow0}\frac{V(t)}{t}
 =4Hu e^{-1/2}=\sqrt{8H/e}
 >\frac1{\sqrt{2\pi}},
 \qquad H>\frac{e}{16\pi}.
\] This is a strict constructive improvement over the CLT coefficient in
the stated order of limits. The reference tilt is fixed in collective
units as \(t\downarrow0\), not proportional to \(t\) in those units. It
is a measurement calibration, not a third physical preparation. The
frame could depend on known \(t\), but this choice does not need to.

The proof below establishes the count law directly on the actual disk;
no independent ideal momentum blocks or pure disk approximation are
used.

\subsection{Physical symbols and a reference positive-band
filter}\label{physical-symbols-and-a-reference-positive-band-filter}

With normalized torus measure \(d\mu(k)=d^2k/(2\pi)^2\), use the
previously specified \[
 d_s(k)=(\sin k_1,\sin k_2,2-\cos k_1-\cos k_2+s),\quad
 n_s=d_s/|d_s|,\quad P_s=(I-n_s\cdot\sigma)/2.
\] The actual disk covariance is \(J_R^*P_sJ_R\), where \(J_R\)
zero-extends the disk space to the full lattice and the projector is a
Fourier multiplier. The radius variable near the only cone is \(r=|k|\)
(represented within the fundamental square).

Freeze \(\delta=1/100\), \(a=R^{-1+\delta}\), \(b=R^{-1/2}\), and
\(\kappa=1/2-\delta\), so \(\log(b/a)=\kappa\log R\). Put \[
 s_0=\frac{u}{R\sqrt{\log R}},\qquad s_\pm=\pm\frac{t}{R\sqrt{\log R}}.
\] For the chosen \(u>0\), the reference positive-band spinor on the
annulus has an explicit smooth gauge \[
 v_0(k)=\begin{pmatrix}
 \sqrt{(1+n_{s_0,z})/2}\\
 (n_{s_0,x}+i n_{s_0,y})/\sqrt{2(1+n_{s_0,z})}
 \end{pmatrix}.
\] It has norm one and projector \(v_0v_0^*=(I+n_{s_0}\cdot\sigma)/2\).
In fact \(n_{s_0,z}\ge0\) for the positive reference; the gauge is
harmless on the support below. Take a real smooth radial cutoff
\(\xi_R\) in \([0,1]\), equal to one on \([a/2,2b]\) and zero outside
\([a/4,4b]\), made by scaling fixed inner and outer smooth cutoffs. Let
\(F_R\) be the scalar-to-two-orbital lattice Fourier multiplier with
column symbol \(\xi_R v_0\). It is a contraction, supported in momentum
strictly away from the cone and torus seam. This filter is only a
mathematical intermediate; a finite orthonormal frame within the disk
will implement the actual measurement.

For fixed \(t,u\), the mass-to-inner-radius ratio goes to zero, and the
exact physical projector gives \[
 f_s(k):=v_0(k)^*P_s(k)v_0(k)
 =\frac{1-n_{s_0}(k)\cdot n_s(k)}2
 =\frac14|n_s(k)-n_{s_0}(k)|^2.
\] On \(a/4\le r\le4b\), \[
 f_s(k)=\frac{(s-s_0)^2}{4r^2}(1+o(1)), 
 \qquad 0\le f_s(k)\le C\frac{(s-s_0)^2}{a^2}.
\tag{Rare.1}
\] To verify the coefficient, \(E_0=|d_0|=r(1+O(r^2))\),
\(n_{0,z}=O(r)\), and \(\partial_s n_s=(e_z-n_{s,z}n_s)/|d_s|\). The
zero-mass derivative has length \((1+O(r^2))/r\), while
\(\partial_s^2 n_s=O(r^{-2})\) uniformly between the two masses on that
annulus. Integrate the derivative between \(s_0\) and \(s\); the vector
remainder relative to \(|s-s_0|/r\) is \(O((|s|+s_0)/a)\). Squaring
gives (Rare.1). There is no second cone or degeneracy factor. The
equality case \(s=s_0\) has \(f_s=0\) exactly on the filter support. For
the strict comparison we may restrict \(0<t<u/2\).

\subsection{Exactly orthogonal tapered scalar packets; explicit
geometry}\label{exactly-orthogonal-tapered-scalar-packets-explicit-geometry}

A hard spatial truncation of momentum spinors need not give sufficiently
small leakage. Instead use smooth windows with \emph{exact} lattice
modulation orthogonality. The following construction fixes the geometry
and the number of available packets independently of \(t\).

Let \(h=1/100\). In dimensionless real space retain the finitely many
squares of the axis-aligned grid of side \(h\) (centers at
\(h\mathbb Z^2\)) whose closed squares lie within radius \(0.99\). Let
the number be \(M\). Their union covers the disk of radius
\(0.99-\sqrt2 h\): the grid square containing any point there has every
vertex at distance at most \(\sqrt2 h\) from the point. Thus \[
 M h^2\ge\pi(0.99-\sqrt2 h)^2.
\] Define integer \(L=\lfloor0.98 hR\rfloor\) and choose a nearest
lattice point \(x_j\) to each rescaled center. Set \[
 A=M(0.98 h)^2>0.9\pi.
\tag{Rare.2}
\] The strict inequality follows already from \(\sqrt2<1.415\).

Choose a nonnegative smooth bump \(g(y)\), strictly positive for
\(|y|\le1/2\) and supported in \(|y|<0.505\). For definiteness one may
use \(g(y)=\exp[-1/(0.505^2-y^2)]\) there and zero otherwise. Define \[
 w(y)=g(y)/\sqrt{\sum_{n\in\mathbb Z}g(y+n)^2}.
\] The denominator is everywhere positive, smooth and one-periodic;
hence \(\sum_n w(y+n)^2=1\) exactly. Let \(W(y_1,y_2)=w(y_1)w(y_2)\).

Select every grid frequency \(k\in (2\pi/L)\mathbb Z^2\) in the torus
annulus \(a\le |k|\le b\). For each tile define the scalar lattice
packet \[
 \phi_{j,k}(x)=L^{-1}W((x-x_j)/L)e^{ik\cdot x}.
\tag{Rare.3}
\] For large \(R\), every support lies strictly within its original tile
because \(0.505\cdot0.98<0.5\), with rounding of the center only
\(O(1)\) sites. Distinct tiles have disjoint support; the common support
stays a fixed macroscopic distance from the physical disk boundary.

Within a tile, group the lattice sum in the inner product of two packets
by residue classes of \(x-x_j\) modulo \(L\). The squared taper
periodizes to exactly one at every such residue; the two-dimensional
finite geometric sum divided by \(L^2\) is one for equal grid
frequencies and zero for unequal frequencies. This proves exact
orthonormality on the lattice, including the normalization in (Rare.3).
Distinct selected frequencies are distinct modulo \(2\pi\) for large
\(R\). Write \(B_R:\mathbb C^{K_R}\to\ell^2(\mathbb Z^2)\) for the
isometry with columns (Rare.3). The exact selected count of columns
satisfies \[
 K_R\le C M(1+Lb)^2=O(R).
\tag{Rare.4}
\] Here the auxiliary frequency grid is used only to construct finitely
many vectors, not to replace the state with a periodic lattice.

\subsection{Leakage floor and physical
re-orthogonalization}\label{leakage-floor-and-physical-re-orthogonalization}

For every fixed integer \(J\), discrete summation by parts applied to
the scaled compact smooth taper gives \[
 |\widehat\phi_{j,k}(q)|\le C_J L(1+L\,\operatorname{dist}_{\mathbb T^2}(q,k))^{-J}.
\tag{Rare.5}
\] Indeed the trivial \(\ell^1\) bound is \(O(L)\), and each \(J\)-th
finite difference in a largest coordinate has \(\ell^1\) norm
\(O_J(L^{1-J})\). Combine them with the usual bound of the torus
coordinate distance by \(|1-e^{i(q_i-k_i)}|\). The constants are
independent of tile and selected frequency. Parseval gives total squared
Fourier mass one. Integrating (Rare.5) shows the mass outside a distance
\(d\gg L^{-1}\) from \(k\) is \(O_J((Ld)^{2-2J})\).

Use `super-algebraic' to mean \(O_N(R^{-N})\) for each fixed \(N>0\),
with constants allowed to depend on the frozen geometry,
\(t,u,\delta,N\). Since \(La\) grows as a positive power of \(R\), the
mass of each packet outside the plateau \(a/2\le |q|\le2b\) is
super-algebraic. Therefore \[
 \|I-B_R^*F_R^*F_RB_R\|
 \le\operatorname{Tr}(I-B_R^*F_R^*F_RB_R)
 =\sum_{j,k}\int(1-\xi_R^2)|\widehat\phi_{j,k}|^2\,d\mu
\] is super-algebraic by (Rare.4). Positivity is used here: no sum of
uncontrolled Gram-matrix entries is necessary.

There is also genuine spatial tail control. On the cutoff support,
derivatives of the spinor of any fixed order \(j\) are bounded by
\(C_j r^{-j}\). This follows by differentiating the smooth normalized
vector and the explicit spinor formula; \(E_{s_0}\asymp r\) and
\(1+n_{s_0,z}\ge1\). The cutoff rings have the same scaled derivative
bounds. Consequently the \(j\)-th symbol derivatives have \(L^1\) norms
at most \(C_j a^{-j}\) (a deliberately loose bound suffices). Thus the
Fourier coefficients of the column kernel satisfy
\(|F_R(z)|\le C_j a^{-j}|z|^{-j}\) for nonzero lattice \(z\), using a
largest coordinate and integration by parts. For any fixed \(c>0\) and
\(j>2\), \[
 \sum_{|z|\ge cR}|F_R(z)| \le C_{j,c}R^2(Ra)^{-j}.
\tag{Rare.6}
\] This is super-algebraic by choosing \(j\) for each desired power.
Since all input packets are supported at least \(cR\) from the disk
exterior, the exterior output of the filter acting on their span sees
only this tail kernel. Young's convolution inequality proves \[
 \|(1-p_R)F_RB_R\|\le O_N(R^{-N}),
\] where \(p_R=J_RJ_R^*\) is the physical disk projection. This bound
holds for every superposition, with no orthogonality assumption about
filtered and truncated spinors.

Define the finite disk column matrix \(U_R=J_R^*F_RB_R\), its Gram
\(G_R=U_R^*U_R\), and \[
 V_R=U_R G_R^{-1/2}.
\tag{Rare.7}
\] Both Gram errors above imply \(\|G_R-I\|=O_N(R^{-N})\). For large
\(R\) the inverse exists, \(\|G_R^{-1/2}-I\|=O_N(R^{-N})\) by the
spectral theorem on \([1/2,3/2]\), and \[
 V_R^*V_R=I,\qquad \|J_RV_R-F_RB_R\|=O_N(R^{-N}).
\tag{Rare.8}
\] Thus (Rare.7) gives \emph{exact} orthonormal physical disk modes
whose deviation from the analytical reference filter is small enough
even for a sum over all measured modes.

They can be completed to any orthonormal basis of the finite disk's
two-orbital space. One common number-conserving Gaussian rotation
implements that basis; measure only the first \(K_R\) occupations. The
choice is independent of the true sign. Neither the scalar lattice used
in the proof of (Rare.3), nor the filter on the full lattice, is an
extra physical mode or an extra operation required in this
implementation.

\subsection{True compressed covariance, trace intensity, and operator
norm}\label{true-compressed-covariance-trace-intensity-and-operator-norm}

Let \(C_{s,R}=V_R^*J_R^*P_sJ_R V_R\) denote the covariance on the exact
measured frame, a positive contraction. Define the analytic comparison
\(\widetilde C_{s,R}=B_R^*F_R^*P_sF_RB_R\). Contractivity of the
projection and (Rare.8) give
\(\|C_{s,R}-\widetilde C_{s,R}\|=O_N(R^{-N})\). By (Rare.4) their traces
differ by \(o(1)\). In particular the \emph{sum} of unintended particles
at the reference itself is \(o(1)\), because \(P_{s_0}F_R=0\). This is
the physical leakage floor estimate, not a modewise o(1) estimate
multiplied by an unbounded number of modes.

The exact expectation of the analytic comparison is \[
 \operatorname{Tr}\widetilde C_{s,R}
 =\sum_{j,k}\int\xi_R(q)^2 f_s(q)|\widehat\phi_{j,k}(q)|^2\,d\mu(q).
\tag{Rare.9}
\] Choose \(d=\sqrt{a/R}\), so \(d/a=o(1)\) and \(Ld\) grows as a power.
On the central disk \(\operatorname{dist}(q,k)\le d\), the cutoff equals
one and \(|q|/|k|=1+o(1)\) uniformly. By (Rare.1) and normalization this
central integral is \((s-s_0)^2/(4|k|^2)(1+o(1))\). The omitted
probability mass is super-algebraic by (Rare.5); the integrand outside
is bounded by one, so its total contribution after summation in (Rare.9)
is \(o(1)\). This argument controls the exact infinite-lattice spectral
smearing of every physical packet. It does not assume independent
packets in the state.

For the grid sum, \[
 L^{-2}\sum_{a\le|k|\le b}|k|^{-2}
 =\frac1{2\pi}\log(b/a)+O((La)^{-1}).
\tag{Rare.10}
\] A direct Riemann-cell proof: off the two boundary rings of thickness
\(O(L^{-1})\), use the gradient \(O(r^{-3})\) and integrate the
resulting cell error to get \(O(L^{-1}/a)\). The two boundary rings have
area \(O(a/L+b/L)\) and their weighted integrals are
\(O((La)^{-1}+(Lb)^{-1})\). The cell area is \((2\pi/L)^2\);
normalization by \(L^{-2}\) yields the single-cone radial coefficient in
(Rare.10).

Combining (Rare.9), (Rare.10), and \(ML^2/R^2\to A\) proves \[
 \operatorname{Tr} C_{s_\pm,R}\longrightarrow
 \frac{A\kappa}{8\pi}(u\mp t)^2=:\lambda_\pm(t).
\tag{Rare.11}
\] The same proof with \(s=0\) gives the physical calibrated
reference-tilt intensity \(Hu^2=1/2\) in the mass-zero state. This is
the intentional leakage (finite background) about which the rare-count
test has a linear response.

Additionally, by (Rare.1), \[
 \|\widetilde C_{s,R}\|
 \le\sup_q\xi_R(q)^2 f_s(q)
 \le C |s-s_0|^2/a^2=o(1).
\tag{Rare.12}
\] It follows from (Rare.8) that the same o(1) bound holds for
\(C_{s,R}\). This controls collective correlations, not just tiny
individual means. We use only the particles in the reference
positive-band frame; a simultaneous readout of its complementary holes
is unnecessary. No assumption about holes or covariance eigenvalues on
the unmeasured complement is made. The physical vacuum-band leakage at
\(s_0\), the deliberate background at zero, and the operator-norm
suppression of the true compressed particle covariance are separately
established.

\subsection{Exact count law on the disk and its Poisson limit in
TV}\label{exact-count-law-on-the-disk-and-its-poisson-limit-in-tv}

The actual finite-frame state is the restriction of the infinite
gauge-invariant quasifree state with covariance \(C_{s,R}\). Its
measured occupations may be correlated. Nonetheless their \textbf{total
count} has the exact probability generating function \[
 \mathbb E_s z^{N_R}
 = \det(I+(z-1)C_{s,R}).
\tag{Rare.13}
\] Indeed expand \(\prod_i(1+(z-1)n_i)\) in the measured orthonormal
basis; Wick gives the expectation of each product as the corresponding
principal minor. Equation (Rare.13) follows by the finite
principal-minor expansion. It holds at spectral endpoints as well. No
diagonalizing operation depending on the unknown sign is performed: the
determinant is only an evaluation of a basis-invariant count statistic.

If \(p_i\in[0,1]\) are the eigenvalues of this true compressed
covariance, the count law is exactly the law of the \emph{sum} of
abstract independent Bernoulli variables of probabilities \(p_i\), by
factorization of (Rare.13). This does not assert independent physical
occupation bits in the frame (Rare.7).

An elementary TV bound is enough. For one Bernoulli variable of mean
\(p\) and a Poisson of the same mean, the TV is \(p(1-e^{-p})\le p^2\),
by comparing the masses at 0, 1 and the remaining integers. Product
coupling and the contraction of TV under summation give \[
 \mathrm{TV}(\mathcal L_s(N_R),\operatorname{Pois}(\operatorname{Tr}C_{s,R}))
 \le\sum_i p_i^2
 =\operatorname{Tr} C_{s,R}^2
 \le\|C_{s,R}\|\operatorname{Tr} C_{s,R}=o(1)
\] by (11)--(12). If two Poisson means differ by \(d\), coupling by
adding a Poisson of mean \(|d|\) bounds their TV by \(1-e^{-|d|}\). Thus
(Rare.11) yields the exact claimed sign-specific TV convergence to
Poisson. Equivalently the empty-event probability is \(\det(I-C_{s,R})\)
and its logarithm tends to \(-\lambda_s\). This is enough even if the
full bit-string law has no simple product limit.

\subsection{Decision rule and verified strict
coefficient}\label{decision-rule-and-verified-strict-coefficient}

Put \(H=A\kappa/(8\pi)\), with geometry (Rare.2), and set
\(u=1/\sqrt{2H}\). The computation of \(H\) depends only on the chosen
geometry and cutoff exponents, not on the state or reference. The actual
finite disk frame is calibrated with this positive \(u\) as in §3. The
test declares the plus world when \(N_R=0\), the minus world otherwise.
For each \(0<t<u/2\), \(\lambda_+(t)<\lambda_-(t)\), and (Rare.13) or
the TV limit establishes the stated limiting binary-output difference
\(V(t)\). With equal priors its success is \((1+V(t))/2\) in the limit.
This use of TV does not assert equal conditional errors: the two
conditional errors of this particular rule need not coincide.

Expanding the exact limiting expression gives \[
 V(t)=2e^{-H(u^2+t^2)}\sinh(2Hut)
     =4Hu e^{-1/2}t+O(t^3).
\] The choice \(u\) maximizes the zero-event slope over positive
reference tilts for fixed \(H\). More importantly, (Rare.2) implies
\(H>0.9(0.49)/8=0.055125\). The inequality against the CLT slope is
equivalent to \(16\pi H>e\); our lower value gives
\(16\pi H>0.882\pi>2.76>e\), using \(\pi>3.14\) and \(e<2.72\). No
numerical optimization or uncontrolled small-matrix asymptotic is
required.

The slope exceeds \(\sqrt{8(0.055125)/e}>0.402\), while the CLT slope is
approximately 0.39894. In the geometric supremum \(A\uparrow\pi\),
\(\delta\downarrow0\) after taking the disk limit for each construction,
the slope in this construction approaches \(1/\sqrt{2e}\approx0.42888\),
below the retained joint-effect slope \(1/2\). The fixed explicit
geometry already gives strict improvement. No claim is made that it is
the optimal rare-count or occupation slope.

For the optimized occupation distance at a sufficiently large fixed
literal budget constant \(C\), we have proved \[
 \liminf_{t\downarrow0}
 \frac{\liminf_{R\to\infty}\mathrm{TV}_{\mathrm{occ,opt}}(R,t;CR)}{t}
 \ge\sqrt{8H/e}>\frac1{\sqrt{2\pi}}.
\] The order is exactly the one requested. Nothing requires a bound
uniform in a simultaneously vanishing \(t=t_R\). At fixed \(t\)
sufficiently close to zero the limiting lower bound also strictly
exceeds the entire CLT expression \(2\Phi(t/2)-1\) by Taylor expansion.

\subsection{Other fixed polynomial budgets}
For each fixed \(0<\beta<2\), keep the geometry \(A\) and
replace \(a,b,\delta\) by \(R^{-1+\beta/100}\),
\(R^{-1+\beta/2}\), and \(\beta/100\), respectively.
The grid gives \(K_R=O(R^\beta)\), and the logarithmic annulus
has length \(\kappa_\beta\log R\), with \(\kappa_\beta=0.49\beta\).
The leakage estimates remain super-algebraic for each fixed
\(\beta\): \(La\) and \(L\sqrt{a/R}\) grow as powers, and
\(m/a\) tends to zero. Thus the same Poisson limit and empty-event
test hold with \(H_\beta=A\kappa_\beta/(8\pi)\). Its weak-signal
slope \(\sqrt{8H_\beta/e}\) exceeds \(\sqrt{\beta/(2\pi)}\)
because \(16\pi H_\beta>0.882\pi\beta>e\beta\).
The constants need not be uniform as \(\beta\) approaches either
endpoint. In particular no conclusion is asserted here for
subpolynomial budgets beyond the earlier converse.

\section{Optimal empty-event discrimination among passive frames}
\label{sec:empty-optimal}
Let \(A_R^*(t)\) be the optimal difference of empty-event
probabilities between the two hypotheses, over the common passive
frames in the specified disk and measured-mode budget.
For every fixed \(C>0\), \(0<\beta<2\) and known \(t>0\),
\[
  \lim_{R\to\infty} A_R^*(t)
  =\mathcal F(t\sqrt\beta/2),\qquad
  \mathcal F(s)=\max_{x\ge0}
       \bigl(e^{-x^2}-e^{-(x+s)^2}\bigr).
\]
In particular the optimized weak-strength slope is
\(\sqrt{\beta/(2e)}\). This theorem does not optimize decisions
based on the full count or the entire bit pattern.
Let \(D_R=\{x\in\mathbb Z^2:|x|\le R\}\), \(p_R\) be its two-orbital
spatial projection, and \(m=t/(R\sqrt{\log R})\). Take fixed
\(0<\beta<2\), \(t>0\), and \(C>0\). A legal selected frame consists of
\(k_R\le CR^\beta\) orthonormal one-body columns supported on the disk
(an arbitrary common number-conserving Gaussian unitary followed by
these occupations). The selection may depend on \(R,t\), but not on the
unknown sign. Let \(N_R\) be the sum of the selected occupations, and
define

\[
 A_R(V,t)=|\Pr_{+m}(N_R=0)-\Pr_{-m}(N_R=0)|.
\]

\subsection{Physical normalization}\label{physical-normalization}

The model is the infinite-lattice filled negative band. We use its exact
symbols

\[
 d_s(k)=(\sin k_1,\sin k_2,2-\cos k_1-\cos k_2+s),\quad
 n_s=d_s/|d_s|,\quad P_s=(I-n_s\cdot\sigma)/2,
 \qquad d\mu=\frac{d^2k}{(2\pi)^2}.
\]

The Fourier transform is unitary with this normalized measure. There is
one gap-closing cone at \(k=0\) when \(s=0\); \(P_s\) has exactly rank
one almost everywhere. Write \(P_\pm=P_{\pm m}\), \(Q_-=I-P_-\),
\(\Delta=P_+-P_-\), and \(n_R=|D_R|=\pi R^2+O(R)\). The last estimate
follows by enclosing the union of unit squares centered on the lattice
sites between disks with radii \(R\pm\sqrt2\).

We regard the true frame
\(V:\mathbb C^{k_R}\to\ell^2(\mathbb Z^2;\mathbb C^2)\) as
zero-extended. Thus \(V^*V=I\), \(q=VV^*\le p_R\), and \[
 C_\pm=V^*P_\pm V,\qquad 0\le C_\pm\le I,\qquad
 T_\pm=\operatorname{Tr}C_\pm=\|P_\pm V\|_{HS}^2.
\]

Wick's formula and expansion into principal minors give the true
finite-frame generating function \(\det(I+(z-1)C_\pm)\), hence the exact
empty-event probability \(\det(I-C_\pm)\). This holds including
eigenvalues zero or one, independently of the correlations in the
measurement basis. For the upper bound we need no approximation of the
physical covariance.

\subsection{Symbol estimates: exact square and uniform disk operator
bound}\label{symbol-estimates-exact-square-and-uniform-disk-operator-bound}

By the Pauli algebra, \[
 \Delta(k)^2=f_m(k)I_2,\qquad f_m(k)=\tfrac14|n_m(k)-n_{-m}(k)|^2.
 \tag{Empty.3}
\] In particular \(\|\Delta(k)\|=\sqrt{f_m(k)}\le1\). In a fixed
sufficiently small cone \(r=|k|\le r_0\), the transverse components give
\(|d_s|\ge c r\), uniformly in \(s\in[-m,m]\). Differentiating, \[
 \partial_s n_s=(e_z-n_{s,z}n_s)/|d_s|,
 \qquad |\partial_s^2 n_s|\le K/r^2.
\] Away from the cone the unperturbed energy is bounded below and the
corresponding derivatives are bounded for small \(m\). Thus throughout
the fundamental square, \[
 \|\Delta(k)\|\le K\min(1,m/r)\quad (0<r\le r_0),
 \qquad \|\Delta(k)\|\le Km\quad(r\ge r_0).
 \tag{Empty.4}
\]

For \(R^{-1}\le r\le b_R=R^{-1+\beta/2}\),
\(m/r\le t/\sqrt{\log R}\to0\) and \(b_R\to0\). Since
\(E_0=r(1+O(r^2))\), \(n_{0,z}=O(r)\), the derivative at zero has length
\(r^{-1}(1+O(r^2))\). Integrate it between \(-m\) and \(+m\); the vector
error is \(O(m^2/r^2)\) from the second derivative bound. Squaring
yields the uniform annular estimate \[
 f_m(k)=\frac{m^2}{r^2}(1+o(1)).
 \tag{Empty.5}
\] There is no factor \(1/4\) left in (Empty.5): the actual mass
difference is \(2m\), and its square cancels the one-quarter Pauli
factor. The errors may depend on fixed \(t,\beta\), but not on the
frame.

We first verify the suggested operator norm estimate. Split the Fourier
multiplier at \(r=1/R\). The high part has operator norm at most \(KmR\)
by (Empty.4). The norm of each two-by-two low momentum kernel entry (as
a site-to-site block) is at most \[
 \int_{r<1/R}\|\Delta(k)\|d\mu
 \le K\left(m^2+\frac mR\right)=O(m/R).
\] Here \(m<1/R\) eventually, and radial integration uses \(r\,dr\). The
disk matrix has \(n_R\) such blocks per row and per column. Block Schur,
or the Cauchy--Schwarz estimate on the sum over disk sites, gives low
compressed norm \(O(R^2 m/R)=O(mR)\). Consequently \[
 \eta_R:=\|p_R\Delta p_R\|=O(mR)=o(1),\qquad
 \|C_+-C_-\|\le\eta_R.
 \tag{Empty.6}
\] Full-space \(\|\Delta\|\) need not be small. It is disk compression
that makes (Empty.6) valid; no global spectral gap uniform in \(R\) was
used.

\subsection{Two Hilbert--Schmidt
estimates}\label{two-hilbertschmidt-estimates}

All trace expressions below are well defined because the frame and disk
are finite rank. The exact squared norm of the true change of projected
columns is \[
 B_R(V):=\|\Delta V\|_{HS}^2
 =\operatorname{Tr}(V^*f_m V).
 \tag{Empty.7}
\] This is not the squared norm of an independently truncated momentum
matrix.

Split the scalar multiplier \(f_m\) into nonnegative pieces below
\(1/R\), between \(1/R\) and \(b_R\), and above \(b_R\). The endpoints
of the regions do not matter.

\textbf{Low cone.} Positivity and \(q\le p_R\) give exactly \[
 \operatorname{Tr}(q f_{\rm low})
 \le\operatorname{Tr}(p_R f_{\rm low}p_R)
 =2n_R\int_{r<1/R} f_m\,d\mu
 \le K R^2m^2[1+\log(1/(mR))]=o(1).
 \tag{Empty.8}
\] The factor two here really is the two-dimensional orbital trace. This
integral is split at \(r=m\), so the bounded inner disk and the
logarithmic ring are both included. With fixed \(t>0\),
\(R^2m^2=t^2/\log R\) and the bracket grows only as
\(O_t(1+\log\log R)\).

\textbf{High momenta.} The rank bound and (Empty.4) imply \[
 \operatorname{Tr}(q f_{\rm high})
 \le k_R K m^2/b_R^2\le K C t^2/\log R=o(1).
 \tag{Empty.9}
\] Using a budget-based cutoff instead of \(\sqrt{k_R}/R\) avoids all
exceptional cases when the actual frame is tiny or empty. It loses no
logarithmic coefficient.

\textbf{Coarse central bound.} Without any trace restriction, use the
full two-orbital density, obtaining from (5) \[
 \operatorname{Tr}(q f_{\rm mid})
 \le 2n_R\int_{1/R\le r\le b_R} f_m\,d\mu
 =\beta t^2/2+o(1).
 \tag{Empty.10}
\] In particular \(B_R(V)\le \beta t^2/2+o(1)\) uniformly over all
frames.

\textbf{Refined central bound for bounded occupation traces.} Because
\(f_{\rm mid}\) is scalar in orbital space, it commutes exactly with
both projectors \(P_-\) and \(Q_-\). The splitting \[
 \begin{split}
 \operatorname{Tr}(V^* f_{\rm mid}V)
 &=\|f_{\rm mid}^{1/2}P_-V\|_{HS}^2
   +\|f_{\rm mid}^{1/2}Q_-V\|_{HS}^2
 \end{split}
 \tag{Empty.11}
\] has zero cross term by projector orthogonality. The first term is at
most \[
 \|f_{\rm mid}\|_\infty T_-\le K(mR)^2 T_-=o(1)
 \quad\text{if } T_-\text{ is bounded}.
 \tag{Empty.12}
\]

The second term is where the coefficient matters. Since \(q\le p_R\), \[
 \begin{split}
 \|f_{\rm mid}^{1/2}Q_-V\|_{HS}^2
 &\le\|f_{\rm mid}^{1/2}Q_-p_R\|_{HS}^2\\
 &=\operatorname{Tr}(p_R Q_- f_{\rm mid}Q_-p_R)\\
 &=n_R\int f_{\rm mid}(k)\operatorname{tr}_{\rm orb}Q_-(k)\,d\mu(k)\\
 &=n_R\int f_{\rm mid}(k)\,d\mu(k).
 \end{split}
 \tag{Empty.13}
\] The inequality can also be obtained by sandwiching \(q\le p_R\) with
\(f_{\rm mid}^{1/2}Q_-\). The operator need not have range in the disk;
the bound explicitly uses \(Q_-\) on both sides of the scalar
multiplier. The diagonal of the full translation-invariant operator is
used only after this positive comparison. Its orbital trace is exactly
one, since \(Q_-^2=Q_-\) and \(\operatorname{tr}_{\rm orb}Q_-=1\). It
would be incorrect to identify \(\operatorname{rank}(Q_-p_R)\) with
\(n_R\); no such rank claim occurs here. Nor is a second, independent
hole frame required.

The radial integral and lattice site density now give \[
 \begin{split}
 n_R\int f_{\rm mid}d\mu
 &=n_R\frac{m^2}{2\pi}\log(Rb_R)(1+o(1))\\
 &=(\pi R^2+O(R))\frac{t^2}{R^2\log R}
   \frac1{2\pi}\frac\beta2\log R\,(1+o(1))\\
 &=\beta t^2/4+o(1).
 \end{split}
 \tag{Empty.14}
\] Combining (Empty.8), (Empty.9), and (Empty.11)--(Empty.14): \[
 \boxed{B_R(V)\le\beta t^2/4+o(1)\quad
        \text{uniformly if }T_-\le M\text{ for fixed }M.}
 \tag{Empty.15}
\]

\subsection{Trace comparison and the divergent-trace
branch}\label{trace-comparison-and-the-divergent-trace-branch}

The Hilbert--Schmidt reverse triangle inequality applies to \(P_+V\) and
\(P_-V\), both genuine operators into the same infinite one-body space:
\[
 |\sqrt{T_+}-\sqrt{T_-}|
 \le \|(P_+-P_-)V\|_{HS}.
 \tag{Empty.16}
\] The coarse bound (Empty.10), with (Empty.8)--(Empty.9), is
independent of the frame and controls this difference by a fixed number
for each \(t,\beta\). Hence if \(T_-\to\infty\), then \(T_+\to\infty\),
and conversely. Since \(\det(I-C)\le e^{-\operatorname{Tr}C}\) for any
positive contraction (including an eigenvalue one), the advantage tends
to zero on such a subsequence.

If instead \(T_-\le M\) along a subsequence, (Empty.16) bounds
\(T_+\le M'\) there for fixed \(M'\). The refined estimate applies
throughout this branch. To control determinants we cannot yet replace
the selected statistics by a Poisson law: a bounded trace allows finite
non-small eigenvalues.

\subsection{Finite bright block and common-factor
cancellation}\label{finite-bright-block-and-common-factor-cancellation}

Fix \(0<\epsilon<1/4\), independently of \(R\). In the selected column
space let \(H\) be the spectral projection of \(C_-\) onto eigenvalues
at least \(\epsilon\) and \(L=I-H\). Then
\(h=\operatorname{rank}H\le M/\epsilon\), and \(HC_-L=0\). The split can
depend on \(R,t,V\); it is a proof decomposition of the common frame,
not a different actual measurement in the two worlds. In particular the
original empty event is invariant under a basis change within the
selected subspace.

For either sign let \(C_{s,H}\) and \(C_{s,L}\) denote the two diagonal
compressions. Define the block diagonal contraction
\(\widetilde C_+=C_{+,H}\oplus C_{+,L}\). By (Empty.6), \[
 \|C_+-\widetilde C_+\|_1
 =2\|HC_+L\|_1
 =2\|H(C_+-C_-)L\|_1
 \le 2h\eta_R=o(1)
 \tag{Empty.17}
\] for fixed \(\epsilon,M\). Both compressions remain positive
contractions.

A dimension-independent determinant continuity bound valid at all
spectral endpoints is useful: \[
 |\det(I-X)-\det(I-Y)|\le\|X-Y\|_1
 \quad(0\le X,Y\le I).
 \tag{Empty.18}
\] For a direct proof interpolate along \(I-[(1-u)X+uY]\), a positive
contraction. The derivative of its determinant is the trace of its
adjugate times \(X-Y\) (up to sign). The adjugate of a positive
contraction has operator norm at most one, because its eigenvalues are
products of all but one matrix eigenvalue; this remains true at singular
matrices by the polynomial adjugate identity. Integrate the trace bound.
In dimension zero the determinant is one and the inequality is trivial.
This proof avoids dividing by a possibly vanishing determinant.

In the same way, \[
 |B_+-B_-|\le h\eta_R=o(1),\qquad
 B_s:=\det(I_H-C_{s,H})\in[0,1].
 \tag{Empty.19}
\] Write \(D_s=\det(I_L-C_{s,L})\). Equations (Empty.17)--(Empty.19)
imply \[
 \begin{split}
 |\det(I-C_+)-\det(I-C_-)| 
 &\le |B_+D_+-B_-D_-|+o(1)\\
 &\le B_-|D_+-D_-|+|B_+-B_-|+o(1)\\
 &\le |D_+-D_-|+o(1).
 \end{split}
 \tag{Empty.20}
\] The common bright factor can only reduce the upper bound. This holds
even if \(B_-=0\), i.e.~one of the minus-world occupations is certain;
no nonzero lower bound on a bright determinant is assumed. A bounded
number of nearly certain occupations therefore gives no exceptional
advantage.

\subsection{Near-dark block and a trace-root upper
bound}\label{near-dark-block-and-a-trace-root-upper-bound}

Let \(S_s=\operatorname{Tr}C_{s,L}\). The compressed covariances have
spectra in \([0,\epsilon+\eta_R]\) by (Empty.6) and the definition of
\(L\); \(S_s\le\max(M,M')\). For a positive contraction \(X\) of norm at
most \(d<1\), \[
 0\le -\log\det(I-X)-\operatorname{Tr}X
 \le \frac{d}{2(1-d)}\operatorname{Tr}X,
 \tag{Empty.21}
\] by summing \(\sum_{j\ge2} x^j/j\le x^2/[2(1-d)]\). Thus \[
 |D_s-e^{-S_s}|\le K_{M,M'}(\epsilon+\eta_R)
 \tag{Empty.22}
\] for all sufficiently large \(R\) at fixed \(\epsilon\). This is an
absolute error, not an assumed Poisson approximation for the entire
frame.

Choose an isometry into \(L\mathbb C^{k_R}\) and compose it with \(V\)
to obtain the real subframe \(V_L\). It satisfies every original support
and budget condition and \(\operatorname{Tr}(V_L^*P_-V_L)=S_-\le M\).
Apply (Empty.15)--(Empty.16) directly to this subframe: \[
 |\sqrt{S_+}-\sqrt{S_-}|\le \sqrt{\beta t^2/4+o(1)}.
 \tag{Empty.23}
\] This step does not subtract uncontrolled trace differences of two
large blocks. In fact the argument works uniformly for any such
subframe.

On the nonnegative real axis \(g(x)=e^{-x^2}\) has Lipschitz constant
\(\sup_{x\ge0}2xe^{-x^2}=\sqrt{2/e}\), attained at \(x=1/\sqrt2\). It
follows from (Empty.20)--(Empty.23) that on the bounded-trace branch \[
 \limsup_R A_R(V,t)\le\sqrt{2/e}\,t\sqrt\beta/2+K_{M,M'}\epsilon.
\] First \(R\to\infty\) with \(t,\beta,C,M,\epsilon\) fixed; then
\(\epsilon\downarrow0\). This gives the linear empty-event bound for
every bounded-trace subsequence.

For full uniformity, suppose that bound failed for the optimized
sequence. Choose an asymptotically maximizing sequence of allowed frames
along a violating subsequence of radii. If its nonnegative \(T_-\) is
unbounded, a further subsequence tends to infinity and the advantage
vanishes by the divergent-trace argument, a contradiction. Otherwise the
trace is bounded and the determinant estimates contradict the violation.
Equivalently every near-limsup sequence has a further subsequence in one
of the two established branches. The supremum at each radius need not
actually be attained. The empty frame is included with both determinants
equal to one.

\subsection{Exact limit at each fixed strength}
The preceding proof contains more information than the linear
Lipschitz bound. For any \(x,y\ge0\) with \(|x-y|\le s\),
monotonicity of the Gaussian on the positive half-line gives
\(\lvert e^{-x^2}-e^{-y^2}\rvert\le\mathcal F(s)\).
The maximum defining \(\mathcal F\) exists for \(s>0\), since the
positive difference tends to zero as \(x\to\infty\).
The Lipschitz bound \(\sqrt{2/e}\) on the underlying Gaussian
makes \(\mathcal F\) continuous in \(s\), uniformly over the maximizing
argument. Therefore the two trace branches, bright-factor bound,
and trace-root difference (Empty.23), followed by
\(\epsilon\downarrow0\), give
\(\limsup_R A_R^*(t)\le\mathcal F(t\sqrt\beta/2)\).

For attainment use the legal disk frame of Section~\ref{sec:rare-count}.
Choose \(a=R^{-1+\delta}\), \(b=cR^{-1+\beta/2}\), with fixed
\(0<\delta<\beta/2\) and \(c>0\). The Poisson argument applies to
every fixed \(u,t>0\): the symbol estimate remains uniform on the
annulus, with exact zero at \(u=t\) in the plus hypothesis before
the vanishing physical truncation error. No weak-\(t\) expansion
of the Poisson law is needed. The packet count is
\[
 k_R\sim \frac{Ac^2}{4\pi}R^\beta.
\]
Indeed the area of the annulus divided by the squared frequency
step, summed over the fixed tiles, has boundary error
\(O(1+Rb)\) per tile. Choose \(c\) small enough to meet any
prescribed \(C>0\); the factor \(c\) does not alter the logarithmic
trace coefficient \(H=A(\beta/2-\delta)/(8\pi)\).
An interior tile buffer can be held fixed in each construction
while the family of allowable fixed geometries has \(A\uparrow\pi\):
first inscribe tiles in radius \(\rho<1\), then take the grid side
small and the spacing shrink fraction toward zero with the smooth
taper halo strictly inside each tile. No geometry depends on \(R\).

With \(u=t+x/\sqrt H\), the two square roots of the limiting Poisson
means are \(x\) and \(x+2\sqrt H\,t\). Thus each fixed legal \(H\)
attains \(\mathcal F(2\sqrt H\,t)\) by selecting its maximizing
\(x\) at the known strength. After the disk limit take the
supremum over fixed geometries and \(\delta\downarrow0\).
Continuity and \(H\uparrow\beta/16\) give the matching lower
limit. Finally \(\mathcal F(s)\le s\sqrt{2/e}\), and choosing
\(x=1/\sqrt2\) gives the matching first-order slope.
The proof permits strength-dependent frames but requires no
sign-dependent operation. Neither endpoint in \(\beta\) nor a
simultaneously vanishing strength is covered.

\section{The entire total count at bounded expected occupation}
For the same true disk and fixed \(t>0\), \(C>0\), \(0<\beta<2\),
consider sequences of frames for which the smaller expected count
in the two hypotheses stays bounded. The supremal limiting total
variation of the scalar count \(N_R\) is precisely
\(\mathcal F(t\sqrt\beta/2)\) of Section~\ref{sec:empty-optimal}.
No additional advantage is available over the optimal empty event
in this class; the full bit pattern and divergent-count sequences
are not part of this assertion.

Use the compressed covariances \(C_\pm\) and the bound
\(\eta_R=\|p_R(P_+-P_-)p_R\|=o(1)\) from (Empty.6).
The coarse trace-root estimate (Empty.8)--(Empty.10), (Empty.16)
implies that if one trace stays bounded then both are bounded,
say by \(M\). The sharp trace-root estimate for any such true common
subframe is \(t\sqrt\beta/2+o(1)\), by (Empty.15)--(Empty.16).
Below, \(s=t\sqrt\beta/2\) and \(F=\mathcal F\).
\subsection{Full-count TV reduction: bright convolution and rare
count}\label{full-count-tv-reduction-bright-convolution-and-rare-count}

The true probability generating function of the scalar count is

\[\mathbb E_\pm[z^{N_R}]=\det(I+(z-1)C_\pm). \tag{Full.2}\]

This follows by expanding the product of \(1+(z-1)n_i\) and using Wick
principal minors in the measured frame. Thus the COUNT law equals a
Poisson-binomial law with success probabilities the eigenvalues of
\(C_\pm\). Factorization of (Full.2) is valid at eigenvalues zero and
one. It is not independence of the actual ordered bit string, nor a
sign-dependent physical diagonalization.

Fix \(0<\epsilon<1/4\) before \(R\to\infty\). Sort the eigenvalues
\(p_i^\pm\) in nonincreasing order with multiplicity. By the min-max
principle (Weyl), \(|p_i^+-p_i^-|\le\eta_R\). Let \(h\) be the number of
minus eigenvalues at least \(\epsilon\). Then \(h\le M/\epsilon\). If
\(h=0\) or \(h=k_R\), use the usual empty-sum convention. Define the
bright sum laws \(B_\pm\) using indices \(1,\ldots,h\), and dark sum
laws \(D_\pm\) using the remaining indices. Exactly at the level of
scalar laws,

\[\mathcal L_\pm(N_R)=B_\pm*D_\pm.\]

Couple corresponding bright Bernoulli variables with a common uniform
random variable for each index. The probability of any mismatch is at
most \(h\eta_R\); therefore \(\mathrm{TV}(B_+,B_-)\le h\eta_R=o(1)\) at
fixed \(\epsilon\). The common bright convolution is a probability
kernel, hence contracts TV:

\[\mathrm{TV}(B_+*D_+,B_-*D_-)\le h\eta_R+\mathrm{TV}(D_+,D_-). \tag{Full.3}\]

No inverse convolution is taken, and no matching eigenvectors are
required by (Full.3). A deterministic bright occupation (eigenvalue one)
also causes no singularity.

The dark eigenvalues are bounded by \(\epsilon+\eta_R\) in both worlds.
Define \(\lambda_\pm=\sum_{i>h}p_i^\pm\le M\). For a Bernoulli
probability \(p\), its TV from a Poisson of mean \(p\) is
\(p(1-e^{-p})\le p^2\). Product coupling followed by summation gives the
explicit error

\[\mathrm{TV}(D_\pm,\mathrm{Pois}(\lambda_\pm))\le\sum_{i>h}(p_i^\pm)^2\le M(\epsilon+\eta_R). \tag{Full.4}\]

One subtlety: the trace-root estimate need not be applied to different sign-specific
spectral subspaces. Construct instead the \textbf{same} physical
subframe \(V_L\) using the minus covariance spectral projection \(L\)
onto its last \(k_R-h\) eigenvectors, and let \(H=I-L\). Define
\(S_\pm=\operatorname{Tr}(LC_\pm L)\). Then \(S_-=\lambda_-\) exactly.
Since \(\operatorname{Tr}(HC_-H)=\sum_{i\le h}p_i^-\),

\[|\operatorname{Tr}(HC_+H)-\sum_{i\le h}p_i^+|\le h\eta_R+h\eta_R=2h\eta_R.\]

Subtract from the full plus trace to get \(|S_+-\lambda_+|\le2h\eta_R\).
In particular, taking square roots costs at most \(\sqrt{2h\eta_R}\),
valid even at zero. Applying (Empty.15)--(Empty.16) to the true common
\(V_L\) (its minus trace is bounded) proves

\[|\sqrt{\lambda_+}-\sqrt{\lambda_-}|\le s+o_R(1)\qquad(\epsilon\text{ fixed}). \tag{Full.5}\]

Equations (Full.3)--(Full.5) imply

\[\mathrm{TV}(\mathcal L_+(N_R),\mathcal L_-(N_R))\le \mathrm{TV}(\mathrm{Pois}(\lambda_+),\mathrm{Pois}(\lambda_-))+h\eta_R+2M(\epsilon+\eta_R). \tag{Full.6}\]

This is the safe full-count version of bright-factor removal. In
particular a uniform small operator norm of the SIGN DIFFERENCE does not
imply that each entire count is Poisson. Finite bright eigenvalues can
survive; only the upper bound after common convolution is needed.

\subsection{Scalar Poisson extremum and its exact interval
formulation}\label{scalar-poisson-extremum-and-its-exact-interval-formulation}

For \(0<\lambda<\mu\), the Poisson likelihood ratio
\(e^{-(\mu-\lambda)}(\mu/\lambda)^n\) is increasing in \(n\). Hence the
TV equals the maximum difference of lower-tail probabilities over
thresholds \(k\in\mathbb Z_{\ge0}\) (a likelihood-ratio tie makes no
difference). For \(\lambda=0\) the optimal threshold is zero, by the
explicit atom at zero. Equal means give zero.

For each \(k\ge0\) define \(G_k(u)=e^{-u}\sum_{j=0}^k u^j/j!\). Its
derivative is \(-e^{-u}u^k/k!\) including the right derivative at zero.
Substituting \(u=x^2\) therefore gives

\[G_k(\lambda)-G_k(\mu)=\int_{\sqrt\lambda}^{\sqrt\mu} f_k(x)\,dx,\qquad f_k(x)=\frac{2x^{2k+1}e^{-x^2}}{k!},\quad x\ge0.\]

The densities integrate to one by the gamma integral. For any permitted
square-root gap at most \(s\), positivity allows extending the upper
endpoint to make the length exactly \(s\). It remains to establish that
every maximum length-\(s\) interval mass for \(f_k\) is at most that for
\(f_0\). A transport based only on global quantile spread is not
assumed. The proof below uses optimal-interval endpoint density and a
strictly monotone power-series ratio.

\subsection{New scalar concentration theorem (proof for all
lengths)}\label{new-scalar-concentration-theorem-proof-for-all-lengths}

We prove a slightly more general scalar lemma solely as a mathematical
device. For real \(p>0\) let

\[g_p(x)=c_p x^p e^{-x^2},\quad x>0,\quad c_p=\frac{2}{\Gamma((p+1)/2)},\qquad g_p(0)=0,\]

and set

\[Q_p(w)=\max_{a\ge0}\int_a^{a+w}g_p(x)\,dx\quad(w>0).\]

Then for any \(p>q>0\) and every \(w>0\),

\[\boxed{Q_p(w)<Q_q(w).} \tag{Full.7}\]

Here \(f_k=g_{2k+1}\). The notation \(Q_p\) in this scalar section is
unrelated to the unoccupied-band projector of Section 21.1.

\subsubsection{Optimal endpoint density as derivative of
concentration}\label{optimal-endpoint-density-as-derivative-of-concentration}

Fix \(p,w>0\). For each start \(a\), the derivative of the interval
integral with respect to \(a\) is \(g_p(a+w)-g_p(a)\). The endpoint
ratio for \(a>0\) has logarithm

\[p\log(1+w/a)-2aw-w^2,\]

strictly decreasing from \(+\infty\) to \(-\infty\), with derivative
\(-pw/[a(a+w)]-2w<0\). At \(a=0\) the one-sided derivative is positive.
Thus a unique interior maximizing interval \([a,b]\), \(b=a+w\), is
specified by equal endpoint densities. The maximum exists since the mass
tends to zero at infinite start. The implicit derivative is well-defined
by the strict derivative just calculated; \(a,b\) are smooth in \(w>0\).
The endpoint relation and the strict unimodality of \(g_p\) place the
unique mode \(\sqrt{p/2}\) strictly between \(a,b\).

Write \(H_p(w)=g_p(a)=g_p(b)>0\) and

\[A=p/a-2a>0,\qquad B=2b-p/b>0.\]

Differentiation of the endpoint equality gives \(A a'=-B(a'+1)\), so
\(a'=-B/(A+B)\). The interval-mass derivative is

\[Q_p'(w)=H_p(w),\qquad (\log H_p)'(w)=-\frac{AB}{A+B}. \tag{Full.8}\]

The first equality is the exact envelope derivative:
\(g_p(b)b'-g_p(a)a'=H_p(w)\). Since \(Q_p(w)\to0\) at \(w\downarrow0\)
(bounded density) and \(Q_p(w)\to1\) at \(w\to\infty\) (it dominates the
mass of \([0,w]\)), we have \(\int_0^\infty H_p(w)dw=1\). Hence \(H_p\)
itself is a normalized positive density on interval lengths.

\subsubsection{Dimensionless endpoint-slope
ratio}\label{dimensionless-endpoint-slope-ratio}

Put \(v=\log(b/a)>0\), \(z=\tanh(v/2)=(b-a)/(b+a)\), and \(d=p/(2ab)\).
The endpoint equality is \(pv=b^2-a^2=w(a+b)\); equivalently

\[w^2=pv\tanh(v/2),\qquad d=\frac{\sinh v}{v}.\]

For fixed \(w>0\), the positive solution \(v\) strictly decreases with
\(p\) because \(v\tanh(v/2)\) is strictly increasing.

With \(c=(a+b)/2\), the two slopes are \(A=2(db-a)=2(d-1)c+(d+1)w\) and
\(B=2(b-da)=-2(d-1)c+(d+1)w\). Thus

\[\frac{AB}{w(A+B)}=\frac{d+1}{2}-\frac{(d-1)^2}{2z^2(d+1)}=:J(v).\]

Using \(z^{-2}=1+2/(\cosh v-1)\), this is equivalently

\[J(v)=\frac{2d\cosh v-d^2-1}{(d+1)(\cosh v-1)}
=\frac{v\sinh(2v)-(\cosh(2v)-1)/2-v^2}{v(\sinh v+v)(\cosh v-1)}. \tag{Full.9}\]

All denominators are strictly positive for \(v>0\). The last identity
follows by multiplying numerator and denominator by \(v^2\), using
\(2\sinh v\cosh v=\sinh(2v)\) and \(\sinh^2 v=(\cosh(2v)-1)/2\).

\subsubsection{Strict monotonicity of J: positive-coefficient
certificate}\label{strict-monotonicity-of-j-positive-coefficient-certificate}

Expand the numerator and denominator of the last fraction in (Full.9) as
\(\sum_{n\ge2}u_n v^{2n}\) and \(\sum_{n\ge2}d_n v^{2n}\). The constant
and quadratic coefficients cancel exactly. The coefficients are

\[u_n=\frac{2^{2n-1}(2n-1)}{(2n)!},\qquad
d_n=\frac{2n(2^{2n-2}+2n-2)}{(2n)!}.\]

For example at \(n=2\) both are one; at \(n=3\) their ratio is \(4/3\).
In general

\[\frac{u_n}{d_n}=\frac{2-1/n}{1+(2n-2)/4^{n-1}},\qquad n\ge2.\]

The numerator increases strictly with \(n\), while \((2n-2)/4^{n-1}\)
strictly decreases since its successive ratio is \(n/[4(n-1)]<1\). Hence
\(u_n/d_n\) increases strictly. This is a global analytic certificate,
not a finite series truncation.

For completeness, put \(y=v^2>0\), \(U(y)=\sum_{n\ge2}u_n y^n\),
\(D(y)=\sum_{n\ge2}d_n y^n\). All coefficients are positive and the
series (and derivatives) converge absolutely on every finite positive
argument. Pairing the terms in \(U'D-UD'\) yields

\[U'D-UD'=\sum_{i>j\ge2}(i-j)(u_i d_j-u_j d_i)y^{i+j-1}>0.\]

Every summand is strictly positive. Thus \(U/D\) increases strictly on
\(y>0\), and \(J(v)\) increases strictly on \(v>0\).

\subsubsection{Ordering the concentration
functions}\label{ordering-the-concentration-functions}

By (Full.8)--(Full.9),

\[(\log H_p)'(w)=-w J(v_p(w)).\]

For \(p>q\), we proved \(v_p(w)<v_q(w)\) at every fixed \(w>0\).
Therefore

\[\frac{d}{dw}\log\frac{H_p(w)}{H_q(w)}
=w[J(v_q(w))-J(v_p(w))]>0.\]

The ratio \(H_p/H_q\) increases strictly. Both functions integrate to
one. For any \(w>0\), if the ratio at \(w\) is at most one, then on
\((0,w)\) it is strictly less than one, giving \(Q_p(w)<Q_q(w)\). If the
ratio at \(w\) is greater than one, then on \((w,\infty)\) it is greater
than one, so \(1-Q_p(w)>1-Q_q(w)\), giving the same conclusion. This
proves (Full.7) without any assumption about a pointwise ordering of the
original densities or their quantile transport.

\subsubsection{Scalar TV conclusion}\label{scalar-tv-conclusion}

For every \(k\ge1\) and \(w>0\), (Full.7) gives

\[\max_{x\ge0}\int_x^{x+w}f_k(y)dy<Q_1(w)=\max_{x\ge0}(e^{-x^2}-e^{-(x+w)^2})=F(w).\]

The \(Q_1\) subscript here is the exponent \(p=1\) and therefore
corresponds to Poisson threshold \(k=0\). For a fixed Poisson pair with
gap \(w>0\), its optimal likelihood-ratio threshold is a finite integer.
No interchange of an infinite maximum and a derivative is needed. Every
admissible threshold and pair is bounded by \(F(s)\), and the maximum at
threshold zero and gap exactly \(s\) attains it. Explicitly choose the
unique maximizer of the length-\(s\) interval for \(g_1\) (positive for
\(s>0\)), then let \(\lambda=x^2\), \(\mu=(x+s)^2\). Its empty-event
difference is \(F(s)\) so its full TV equals \(F(s)\). At \(s=0\) both
means coincide and \(F(0)=0\). This completes the scalar theorem.

As a check, for small \(s\) the maximal density of \(g_1\) equals
\(\sqrt{2/e}\), attained at \(1/\sqrt{2}\). Thus
\(F(s)/s\to\sqrt{2/e}\), in agreement with the weak-strength coefficient
in Section 21. The theorem also holds for large fixed \(s\); its proof
has no small-s expansion.

\subsection{Complete the finite-mean physical upper
bound}\label{complete-the-finite-mean-physical-upper-bound}

The map \(F\) is nondecreasing and globally \(\sqrt{2/e}\)-Lipschitz:
for each fixed start its change with length is bounded by the supremum
of \(2y e^{-y^2}\), uniformly over starts, and then take the maximum.
The scalar theorem and (Full.5) bound the Poisson TV in (Full.6) by
\(F(s+o_R(1))\), interpreting the error as a nonnegative bound. At each
fixed \(\epsilon>0\) and finite trace ceiling,

\[\limsup_{R\to\infty}\mathrm{TV}(\mathcal L_+(N_R),\mathcal L_-(N_R))\le F(s)+2M\epsilon.\]

Now send \(\epsilon\downarrow0\). This order matters; no assertion of a
small number of bright modes uniformly in a simultaneous vanishing
threshold was used. No extraction of limiting individual bright
eigenvalues or convergence of the entire measurement basis was
necessary.

\subsection{Attainment: same physical disk, no extra
readout}\label{attainment-same-physical-disk-no-extra-readout}

Sections 20 and 21.7 provide actual orthonormal disk frames with
limiting Poisson means

\[\lambda_\pm=H(u\mp t)^2,\qquad H=\frac{A(\beta/2-\delta)}{8\pi},\quad 0<\delta<\beta/2.\]

Here \(u>0\) is a calibrated positive-band reference mass coefficient,
not a third preparation, and \(A\) is the effective area of the fixed
interior tapered tiles. For clarity, the following details check that
this family is indeed legal and finite-mean in the new gate:

\begin{itemize}
\tightlist
\item
  The annulus uses \(a=R^{-1+\delta}\), \(b=cR^{-1+\beta/2}\), fixed
  \(c>0\), with \(Ra\) a positive power. The scalar packets have exact
  orthogonality by periodizing squared smooth tapers and using
  residue-class modulation sums. Distinct tiles have disjoint support
  inside the true disk. There is no periodic replacement of the state.
\item
  The reference spinor has mass \(u/(R\sqrt{\log R})\), and its
  positive-band occupation overlap with actual mass \(\pm m\) is
  \((u\mp t)^2/(4R^2\log R\,r^2)(1+o(1))\) on the support. The
  equal-reference case is exactly zero before physical truncation. There
  is no need for \(t\) small relative to \(u\) as long as \(u,t\) are
  fixed in the disk limit.
\item
  Smooth annular filtering, exterior kernel tail and Gram
  re-orthogonalization (Rare.5--8) are super-algebraically accurate for
  each fixed tile geometry and \(\delta>0\). They are accurate in
  operator norm and hence still yield an \(o(1)\) trace error when
  multiplied by \(O(R^\beta)\) columns. The physical frame is common,
  legal, and completable to a passive unitary of the disk. No additional
  modes are measured.
\item
  The grid density and radial integral (Rare.9--11) give
  \(\operatorname{Tr}C_\pm\to\lambda_\pm\) with the displayed value of
  \(H\), while \(\|C_\pm\|=o(1)\) by Rare.12 and the Gram estimate. The
  Poisson-binomial bound of the count reduction above now applies to the
  entire count without a bright part, giving TV convergence to each
  Poisson law. The limiting means are finite.
\item
  The count of packets is \(k_R\sim A c^2 R^\beta/(4\pi)\), so any
  prescribed positive literal \(C\) is satisfied by choosing \(c\)
  sufficiently small, with finite initial radii handled by using no
  modes. The coefficient \(H\) is unchanged by \(c\). The geometry can
  approach \(A=\pi\) through separate fixed inner radii, tile sides and
  spacing shrink fractions, keeping a strictly positive support buffer
  in each construction (Section 21.7). Thus \(H\) tends to \(\beta/16\)
  as \(A\uparrow\pi\) and \(\delta\downarrow0\), without making any
  uniform claim across geometries.
\end{itemize}

Put \(s_H=2\sqrt H\,t\) and take \(x_H\ge0\) maximizing the
length-\(s_H\) empty difference. Choose the common known calibration

\[u=t+x_H/\sqrt H.\]

The square roots of the limiting Poisson means are exactly
\(x_H,x_H+s_H\). The empty event gives limiting advantage \(F(s_H)\). By
the scalar theorem, the full count in this construction also has
limiting advantage exactly \(F(s_H)\). Sending the frozen choices toward
the geometric supremum, after their disk limits, gives \(F(s)\) by
continuity. The frames used are nearly dark, not additional independent
oscillator or momentum readouts.

This proves equality of the supremal sequence values. If an actual
single sequence with limit \(F(s)\) is desired, choose a sequence of
fixed legal geometries with \(H_j\uparrow\beta/16\) and let \(c_j\)
satisfy the same literal \(C\), with strict room in the asymptotic
budget. One may instead take one start \(x_*\) maximizing \(F(s)\)
throughout, set \(u_j=t+x_*/\sqrt{H_j}\), and the limiting means for
each geometry are \(x_*^2,(x_*+2\sqrt{H_j}t)^2\). They are uniformly
bounded, and their empty advantages tend to \(F(s)\). For each \(j\)
choose a radius threshold \(R_j\) large enough that for all \(R\ge R_j\)
in the fixed \(j\)th construction the budget holds, both traces are
within one of their limiting values, and the empty separation is within
\(1/j\) of its fixed-geometry limit. Choose thresholds strictly
increasing to infinity. Use geometry \(j\) on \([R_j,R_{j+1})\) and no
modes on any initial interval. This diagonal design is sign independent,
uniformly finite in expected count, and its empty-event limit is
\(F(s)\). It needs no uniform leakage estimate for a simultaneously
degenerating geometry. The already proved upper bound then forces its
full count TV to have the same limit.

\section{The total-count optimum at diverging variance}
Keep the true disk, fixed \(C>0\), \(0<\beta<2\), and known \(t>0\)
of Sections 20--22. Let \(s=t\sqrt{\beta}/2\).
Over sequences of common frames for which the variance of the total
count diverges, the sharp limiting total variation of the scalar
count is \(2\Phi(s)-1\). It is strictly less than
\(\mathcal F(s)\), the empty-event optimum attained with bounded
means. Bounded-variance sequences with divergent means are not
covered by either comparison.

Write \(P=P_{-m}\), \(P'=P_m\), \(Q=I-P\), \(\Delta=P'-P\)
and let \(q=VV^\dagger\le p_R\) project onto the selected frame.
The mean and variance under the minus hypothesis are
\[
 \mu_-=\operatorname{Tr}(Pq),\qquad
 \sigma_-^2=\|QqP\|_{\rm HS}^2
           =\tfrac12\|[P,q]\|_{\rm HS}^2 ;
\]
the plus formulas use \(P'\). Wick's generating determinant
identifies the law of each scalar count with a sum of independent
Bernoulli variables of probabilities equal to the covariance
eigenvalues, not with independence in the physical basis.
As \(\Delta^2=fI\), the coarse estimate of Section 21 gives
\(\|\Delta q\|_{\rm HS}^2=\operatorname{Tr}(qf)
\le\beta t^2/2+o(1)\).
Since \(\|[\Delta,q]\|_{\rm HS}^2\le2\|\Delta q\|_{\rm HS}^2\),
the two standard deviations differ by \(O(1)\). Thus either
both diverge or neither does, whenever either has a divergent limit.

\paragraph{One-band control of the mean shift.}
The projection identities give \(P\Delta P=-fP\),
\(Q\Delta Q=fQ\). For \(T=Q\Delta P\),
\(T^\dagger T=f(1-f)P\). Therefore
\[
 \mu_+-\mu_-=\operatorname{Tr}\big(qf(Q-P)\big)
                        +2\operatorname{Re}\operatorname{Tr}(qT).
\]
The diagonal term is \(O(1)\) uniformly. For any piece \(B=QBP\)
of \(T\), insert \(q^2=q\) and \(P+Q=I\) between the two
factors of \(q\) in \(\operatorname{Tr}(qB)\). Cyclically
pair with \(PqQ\) to obtain
\[
 |\operatorname{Tr}(qB)|
 \le \sigma_-\big(\|Bq\|_{\rm HS}+\|qB\|_{\rm HS}\big).
 \tag{High.1}
\]
In detail the two traces are
\(\operatorname{Tr}(PqP\,PqQ\,B)\) and
\(\operatorname{Tr}(PqQ\,QqQ\,B)\); cyclicity and the projections
give the displayed bound.

Fix \(0<\delta<\beta/2\), \(a=R^{-1+\delta}\),
\(b=cR^{-1+\beta/2}\), and a smooth window \(\chi\) supported
on \(a\le |k|\le2b\), equal to one on \(2a\le|k|\le b\).
Take the complementary pieces supported on \(|k|\le2a\) and
\(|k|\ge b\), respectively. The low piece of \(T\) has
both squared norms in (High.1) at most
\(n_R\int_{|k|\le2a}f\,d\mu=\delta t^2/2+o(1)\), each by a
one-band positive trace. This includes the inner cone
\(|k|<1/R\) with contribution \(o(1)\).
The high piece has both norms
\(O(\sqrt{k_R}m/b)=o(1)\). These auxiliary bounds are not
used for the leading coefficient.

For the middle multiplier \(T_{\rm mid}=\chi T\), let
\(w_R=p_{(1+\epsilon)R}\) be a mathematical buffer, with
fixed \(\epsilon>0\). Set \(A=T_{\rm mid}w_RP\), which
retains exactly the \(Q\)-to-\(P\) orientation \(A=QAP\).
The trace \(\operatorname{Tr}(qT_{\rm mid})\) differs from
\(\operatorname{Tr}(qA)\) by \(o(1)\).
Indeed the norm of the omitted tail in
\(p_RT_{\rm mid}(I-w_R)\) is super-algebraically small in \(R\).
The smooth band-to-band symbol has derivatives of order \(j\)
bounded in \(L^1\) by \(C_j a^{-j}\); integration by parts gives
a lattice convolution tail beyond \(\epsilon R\) with
\(\ell^1\) norm \(O_{j,\epsilon}(R^2(Ra)^{-j})\).
The trace difference costs at most \(k_R\) times that norm,
by \(q\le p_R\) and \(T_{\rm mid}P=T_{\rm mid}\).
No support assumption is imposed on the gapless projector alone.

Now
\[
 \frac{|\operatorname{Tr}(qA)|}{\sigma_-}
 \le\|T_{\rm mid}w_RP\|_{\rm HS}
 \le\left(n_{(1+\epsilon)R}
          \int\chi^2 f(1-f)\,d\mu\right)^{1/2}.
\]
This last trace is one orbital band, not two.
On the annulus \(f=m^2/r^2(1+o(1))\), so its square
is at most \((1+\epsilon)^2 t^2(\beta/4-\delta/2)+o(1)\).
Send \(R\to\infty\) first at fixed cutoffs and then
\(\epsilon,\delta\downarrow0\). With the collars and diagonal
term above this gives
\[
 \limsup\frac{|\mu_+-\mu_-|}{\sigma_-}\le t\sqrt\beta=2s .
 \tag{High.2}
\]

\paragraph{Total-variation normal approximation.}
For any Poisson-binomial array of mean \(\mu\) and variance
\(\sigma^2\to\infty\), the characteristic function on
\([-\pi,\pi]\) has modulus at most
\(\exp(-2\sigma^2\sin^2(\theta/2))\).
The centered third absolute moment of each Bernoulli is
at most its variance. Taylor expansion on the scale
\(\theta=v/\sigma\) gives pointwise convergence to the
standard Gaussian characteristic function, dominated on the
expanding Fourier interval by \(\exp(-2v^2/\pi^2)\).
Fourier inversion gives a uniform absolute local limit.
Summing over \(|n-\mu|\le K\sigma\), then using Chebyshev
and the normal tail outside and letting \(K\to\infty\), proves
TV convergence to the normal law integrated over unit integer
cells. This is a comparison on the same discrete sample space.
The two width ratios tend to one, so replacing the wider or
narrower comparison normal by one of width \(\sigma_-\)
costs \(o(1)\). TV of equal-width normals is
\(2\Phi(|\mu_+-\mu_-|/(2\sigma_-))-1\). Binning can only decrease
it, and a midpoint integer threshold attains it up to \(o(1)\).
Equation (High.2) proves the upper bound.

\paragraph{Physical attainment and strict comparison.}
The physical frames of Section 20 at frozen parameters have
means and variances tending to \(H(u\mp t)^2\),
\(H=A(\beta/2-\delta)/(8\pi)\).
For successive fixed geometries let \(H\uparrow\beta/16\)
and \(u\to\infty\), and choose increasing radius cutoffs so that
at each stage the true means and variances are within \(1/j\)
of their frozen-stage limits. This diagonal sequence meets the
literal rank budget and has variance diverging; its standardized
mean difference tends to \(4t\sqrt{\beta/16}=2s\), so its
count TV tends to \(2\Phi(s)-1\). There is no assumption of
uniform leakage at growing calibration.

The scalar concentration result of Section 22 gives
\(\mathcal F(s)=Q_1(s)>Q_3(s)\ge Q_{2j+1}(s)\) for \(j\ge1\).
If \(Y_j\) is gamma of shape \(j+1\) and scale one, then
\(\sqrt{Y_j}-\sqrt{j+1}\) tends to a centered normal of variance
\(1/4\) by the ordinary CLT and the square-root identity.
The fixed length-\(s\) centered interval hence gives
\(\liminf_j Q_{2j+1}(s)\ge 2\Phi(s)-1\).
This proves strict inferiority to the empty-event optimum
for every \(s>0\), without using a small-signal expansion.

\section{Bounded variance with divergent expected count}
In the remaining total-count regime, both expected counts diverge
while the variances stay bounded. For fixed parameters
\(t>0\), \(0<\beta<2\), \(C>0\), set \(s=t\sqrt\beta/2\) and let
\[
 S(s)=\sup_{\substack{\boldsymbol r,\boldsymbol r'\ge0\\
                       \|\boldsymbol r-\boldsymbol r'\|_2\le s}}
    {\rm TV}\!\left(
       {\rm Sk}(r_1^2,r_2^2),{\rm Sk}((r'_1)^2,(r'_2)^2)\right),
 \tag{Sign.1}
\]
where \({\rm Sk}(\lambda,\nu)\) is the difference of independent
Poisson variables. This section gives an upper bound \(S(s)\) and an initial lower
bound \(\mathcal F(s)\). Section~\ref{sec:signed-attainment} establishes
that \(S(s)\) is sharp in this regime; in particular the optimum
is at most \(\sqrt{1-e^{-s^2}}\).
The joint root budget in (Sign.1) comes from one band, not two
independent copies of the transition. Equality of the scalar functions \(S(s)\) and \(\mathcal F(s)\)
is determined for \(s\ge8\) in Section~\ref{sec:large-signal}; Section~\ref{sec:weak-signal} also settles a neighborhood of zero; intermediate signals remain open.

\paragraph{Signed count reduction with a common center.}
Let \(P_u\) be the true band projector at mass
\(u m_0\), where \(m_0=(R\sqrt{\log R})^{-1}\) and
\(-t\le u\le t\). Put \(Q_u=I-P_u\).
For fixed \(R\) the common physical frame has projection
\(q=VV^\dagger\), \(C_u=V^\dagger P_u V\).
The disk-compressed operator variation is \(o(1)\) uniformly
on the path by the same low-cone Schur bound as (Empty.6).
The Hilbert--Schmidt bound on the difference of moment projections,
as in Section 23, makes the variances uniformly bounded on the
path, say by \(M_0\). The path is analytical, not an additional
experimental premise.

Fix \(0<\epsilon<1/4\) and sort the eigenvalues of \(C_u\).
Use the same index groups \(L,I,H\) as in \(C_{-t}\), with
eigenvalues below \(\epsilon\), intermediate, and above
\(1-\epsilon\), respectively. The intermediate rank is at most
\(M_0/[\epsilon(1-\epsilon)]\) and its Bernoulli law is common
up to \(o(1)\) in TV by Weyl and coupling. After subtracting
the same integer \(|H|\) in both worlds, the exact
Poisson-binomial representation consists of the intermediate
count plus successes in \(L\) minus failures in \(H\).
At the two endpoints the latter two sums have independent
Poisson approximations with means
\[
 \lambda_u=\sum_{i\in L}p_i(u),\qquad
 \nu_u=\sum_{i\in H}(1-p_i(u)).
\]
Their sum is bounded uniformly, since
\(p(1-p)\ge(1-\epsilon-o(1))\min(p,1-p)\) in the two tails.
The sum-of-squares Poisson coupling error is \(O(\epsilon)+o(1)\).
Convolution by the common intermediate law contracts TV.
No sign-dependent recentering or deconvolution is needed.

\paragraph{Physical control of both root intensities.}
For almost every \(u\), set
\(T_u=Q_u\dot P_uP_u\), \(K_u=T_u-T_u^\dagger\);
then \(\dot P_u=[K_u,P_u]\).
The finite-frame compressed entries are absolutely continuous
also across zero mass: the derivative is bounded by
\(C m_0/r\) in the cone, integrable in two dimensions against
the bounded Fourier columns. Ordered eigenvalues are absolutely
continuous; within a degeneracy diagonalize the compressed
derivative for the instantaneous calculation.
For an eigenvector \(v_i\) in the frame, write
\(P_uv_i=p_i v_i+w_i\), \(q w_i=0\),
\(\|w_i\|^2=p_i(1-p_i)\). The part along \(v_i\) cancels
in the commutator, giving
\[
 |\dot p_i|\le2\sqrt{p_i(1-p_i)}\,\|(I-q)K_u^\dagger v_i\|.
\]
Regularize each square root by a common positive addition
inside the root, and sum its squared derivative over the
disjoint \(L\) and \(H\) indices. Integrate and remove that
addition. Taking the norms within the two groups, which is
a contraction in their Euclidean product, yields
\[
 \|(\sqrt{\lambda_+},\sqrt{\nu_+})
                -(\sqrt{\lambda_-},\sqrt{\nu_-})\|_2
 \le\int_{-t}^{t}\|(I-q)K_uq\|_{\rm HS}\,du .
 \tag{Sign.2}
\]

We now bound the right side by \(s+o(1)\), after removing
fixed auxiliary collars. For each \(u\), replace \(q\) for
the proof by the commuting rank-\(k_R\) projection \(q_0\)
with columns \(P_uv_i/\sqrt{p_i}\) for \(p_i\ge1/2\)
and \(Q_uv_i/\sqrt{1-p_i}\) otherwise. These are orthonormal,
and \(\|q-q_0\|_{\rm HS}^2=2\sum_i\min(p_i,1-p_i)\le4M_0\).
The projection \(q_0\) need not be physically supported inside
the disk. This is used only where the multiplier norm tends
to zero.

As before split at \(a=R^{-1+\delta}\), \(b=cR^{-1+\beta/2}\),
using smooth cutoffs, with \(0<\delta<\beta/2\). In the low
collar, \(\|K_u(k)\|^2\le C m_0^2/(r^2+(u m_0)^2)\).
Using the full two-orbital spatial trace at the true \(q\),
its integrated norm is \(O_t(\sqrt\delta)+o(1)\):
the only nonuniform term after integration in \(r\) is
\(O((1+\log_+(1/|u|))/\log R)\) in the squared bound,
whose square root is integrable. Above \(b\) the actual
rank bound gives \(O(\sqrt{k_R}m_0/b)=o(1)\).
In the middle, the cutoff of \(K_u\) has norm \(O(m_0/a)=o(1)\),
so replacing \(q\) by \(q_0\) in the complementary block
costs \(o(1)\) in Hilbert--Schmidt norm, uniformly in \(u\).

Write \(T\) for the middle-cutoff \(T_u\) and let
\(w=p_{(1+\gamma)R}\), \(\gamma>0\) fixed. Use
\(B=Q_u wT wP_u\), with \(B=Q_u BP_u\).
The smooth band-to-band multiplier has spatial convolution
tails \(O_{N,\gamma}(R^{-N})\) beyond \(\gamma R\),
by the derivative estimate and integration by parts from
Section 23. On the physical columns this proves that
\((I-w)Tq\) and \(T(I-w)q\) are negligible in HS,
and likewise for \(T^\dagger\).
For \(q_0\) the corresponding errors are \(o(1)\) by
\(\|q-q_0\|_{\rm HS}=O(1)\) and \(\|T\|=o(1)\).
Since \(q_0\) commutes with \(P_u,Q_u\), the two complementary
terms of \((I-q_0)(T-T^\dagger)q_0\) can therefore use
\(B,B^\dagger\), at \(o(1)\) error. Their squared norms sum to
at most \(\|B\|_{\rm HS}^2\): after taking the adjoint of the
second, they are disjoint row/column blocks of the same
band-to-band map \(B\). Thus no transition is counted twice.
The one-band integral gives
\[
 \|B\|_{\rm HS}^2\le \|T w\|_{\rm HS}^2
 \le (1+\gamma)^2(\beta/16-\delta/8)+o(1),
\]
since the squared band-transition derivative is
\(m_0^2/(4r^2)(1+o(1))\) on the annulus, which has logarithmic
size \((\beta/2-\delta)\log R+O(1)\).
Combining the pieces in (Sign.2), integrating over length
\(2t\), then taking \(R\to\infty\) before
\(\gamma,\delta\downarrow0\), proves the root gap \(s\).

For fixed \(\epsilon\) the intensities are compact, so passing
along convergent subsequences and then removing \(\epsilon\)
gives the bound \(S(s)\). Poisson affinity at two means is
\(\exp[-(\sqrt\lambda-\sqrt{\lambda'})^2/2]\).
The two coordinate affinities multiply; Cauchy--Schwarz
bounds their product-law TV by \(\sqrt{1-e^{-s^2}}\),
and taking the signed difference contracts TV.
Section~\ref{sec:signed-attainment} proves attainment of the root budget separately.

For the lower bound, reserve a fixed small interior patch
away from the tapered inputs of the physical dark-frame
construction. In it use \(\lfloor\log R\rfloor\) packets
filtered onto a smooth zero-mass negative-band spinor over
a momentum patch away from the cone. Their total failure
probability is \(o(1)\), since their individual band leakage
is \(O(m_0^2)\) and the smooth cutoff and Gram errors
are super-algebraic as in Section 20. The two frames have
super-algebraically small mutual Gram block by their spatial
separation before filtering; joint polar correction preserves
the trace estimates. The common additional count is
\(\lfloor\log R\rfloor\) with probability \(1-o(1)\) under
both signs and has variance \(o(1)\) by the marginal
Poisson-binomial identity. The measured-rank slack of the
dark construction absorbs the padding. The resulting means
diverge, the variances remain bounded, and the limiting
advantage can approach \(\mathcal F(s)\) via the earlier
fixed geometries and a diagonal choice of radii. Thus the
lower bound is for this actual physical regime, not for a
proxy with added deterministic ancillas.

\section{Sharp signed-count bound for opposite changes}
\label{sec:opposite-sign}
Write \(P(a,b)\) for the difference of independent Poisson counts
with means \(a^2,b^2\), with nonnegative roots. For fixed \(s>0\)
let \(F(s)=\max_{x\ge0}(e^{-x^2}-e^{-(x+s)^2})\), as above.
For any pair of root vectors a Euclidean distance at most \(s\) apart
with \((a_1-a_0)(b_1-b_0)\le0\),
\[
 \operatorname{TV}\big(P(a_1,b_1),P(a_0,b_0)\big)\le F(s).
\]
The bound is sharp in this entire class and strict at finite pairs
with two strict changes. In the disk application this removes
opposite changes from the possible remaining improvements. The
realizability of arbitrary root pairs is established separately in
Section~\ref{sec:signed-attainment}.

\paragraph{Thresholds and compactness.}
Orient \(a_1\ge a_0,b_1\le b_0\). At positive roots use the common
law \(P(a_0,b_1)\), with strictly positive log-concave mass \(q\).
Log-concavity follows by composing the two ordered Toeplitz TP2 kernels
of Poisson and reflected Poisson masses (Cauchy--Binet on finite
truncations). Relative to \(q\), shifting by a positive Poisson
increment gives a nondecreasing likelihood ratio, since each
\(q_{j-h}/q_j\) is nondecreasing in \(j\) for \(h\ge0\).
The negative counterpart is nonincreasing. The quotient is therefore
nondecreasing, and TV is the best difference
\(H_k(a_0,b_0)-H_k(a_1,b_1)\) of lower CDFs at integer \(k\).
Coupling the small Poisson increments extends this to zero roots.
Reflection and exchange of hypotheses let us take \(k\ge0\) for
optimization over this class. The derivatives are
\(\partial_a H_k=-2a p_k\) and \(\partial_b H_k=2b p_{k+1}\),
where \(p_k\) denotes the mass at \(k\).

At escaping roots of either pair, put \(\sigma^2=a^2+b^2\) and
\(\mu=a^2-b^2\). The law is \(o(1)\) in TV from the normal
\(N(\mu,\sigma^2)\) binned in unit integer-centered cells.
Indeed Fourier inversion after centering and scaling has
characteristic-function modulus
\(\exp[-\sigma^2(1-\cos(t/\sigma))]\) on \(|t|\le\pi\sigma\),
bounded by \(\exp(-2t^2/\pi^2)\). The centered cumulant expansion
converges to \(-t^2/2\) with remainder \(O(|t|^3/\sigma)\)
on fixed frequency sets. Dominated convergence gives uniform
local error \(o(1/\sigma)\); summing over a fixed standardized
window and then using Chebyshev tails gives the stated TV approximation.
The two variances have ratio tending to one and
\(|\mu_1-\mu_0|/\sigma_0\le2s+o(1)\) by Euclidean
Cauchy--Schwarz. Replacing the second normal variance by the first
costs \(o(1)\) in TV, and binning contracts TV. Thus the escaping
limsup is at most \(2\Phi(s)-1<F(s)\), by the strict
Rayleigh--Gaussian comparison above. This escape argument applies
in every direction, not just opposite changes.

\paragraph{No interior maximum with two strict opposite changes.}
A putative maximizer with value \(\ge F(s)>0\) and both directions
strict can be excluded by its maximizing threshold. To obtain a
maximizer for any strict violation, use the escape bound and TV
continuity. Put \(u=a_1-a_0>0\), \(v=b_0-b_1>0\).
At positive roots the constraint is active, since increasing \(a_1\)
has strictly positive favorable derivative. The Lagrange equations
make \((a_i p_k(a_i,b_i),b_i p_{k+1}(a_i,b_i))\) equal for
\(i=0,1\), with their component ratio \(v/u\). For
\(z_i=2a_i b_i\) the component ratio also equals
\(r(z_i)=I_{k+1}(z_i)/I_k(z_i)\).
The integral for \(I_k(z)/z^k\), proportional to the integral
of \(e^{zt}(1-t^2)^{k-1/2}\) over \((-1,1)\), has log derivative
\(r(z)\); the second log derivative is a strictly positive tilted
variance. The Bessel recurrence gives
\(r'=1-r^2-(2k+1)r/z\), so \(z(1/r-r)>2k+1\).

It follows that \(z=z_0=z_1\) and
\(T=a_1/a_0=b_0/b_1>1\), with \(r=v/u=b_1/a_0\).
Using \(p_k(a,b)=e^{-a^2-b^2}(a/b)^k I_k(2ab)\), equality
of the first components forces
\[
 (2k+1)\log T
   =(T^2-1)(a_0^2-b_1^2)
   =z(1/r-r)\sinh(\log T),
\]
which is impossible. At \(a_0=0\), increase both \(a_0,a_1\)
by the same amount; the derivative from \(a_0\) is zero,
and that from \(a_1\) strictly favorable for \(k\ge0\).
At \(b_1=0\), a small increase of \(b_1\) frees budget to increase
\(a_1\) with positive first derivative, while the first derivative
from the zero root vanishes. These are the only possibly zero
roots when both changes are strict. A fixed root can only contribute
a common convolution, so the one-Poisson bound gives \(F(s)\);
the one-root no-count test attains it. Since the global bound is
now known, any equality with two strict changes would itself be a
maximizer and is excluded by the same argument.

\paragraph{What remains for same-direction changes.}
For \(a_1>a_0,b_1>b_0\) with all roots positive, the optimal event
favoring the smaller roots is a finite integer interval. One direct
proof is log-convexity of the likelihood ratio on the integers:
its logarithm is affine in \(k\) plus
\(\log[I_{|k|}(z_1)/I_{|k|}(z_0)]\) with \(z_1>z_0\).
For \(r_n=I_{n+1}/I_n\), put \(\psi_n=z r_n'/r_n\).
With \(m=2n+1\) the exact recurrence gives
\[
 z\psi_n'=(\psi_n+m)-\psi_n\sqrt{(\psi_n+m)^2+4z^2}.
\]
The Bessel series gives
\(\psi_n=1-z^2/[2(n+1)(n+2)]+O(z^4)\) initially,
\(\psi_n>0\) by the tilted variance, and \(\psi_n<1\) globally
since the derivative at one is strictly negative. In this range
the right-hand side is strictly increasing in \(m\).
Comparison at a first contact therefore shows
\(\psi_{n+1}>\psi_n\).
Integrating \(\psi_n/z\) proves log-convexity on the right;
symmetry and the strict increase of \(r_0(z)\) handle the join
at zero. Both tails of the likelihood ratio diverge, by the
Bessel series at fixed \(z_i\) and the strict root increases.
On axes use TV continuity; the limiting class of candidate
events may include half-lines.

For any maximizing interval \([L,U]\), the probability derivatives
are \(2a(p_{L-1}-p_U)\) and \(2b(p_{U+1}-p_L)\).
They cannot both vanish at positive roots: strict log-concavity
gives \(p_{L-1}p_{U+1}<p_Lp_U\).
Strictness here follows by retaining a single positive factor-minor
term in the TP2 Cauchy--Binet sum. A proper half-line has a nonzero
gradient directly. Any global violation of \(F(s)\) therefore
has active budget and a strictly negative favorable interval
gradient in both components at world 1 (the multiplier is positive
since both displacements are strict). A zero root in world 0 is
excluded by shifting that coordinate up equally in the two worlds:
its world-0 derivative vanishes while the other is favorable.
Proportional changes are ruled out by a common binomial thinning
kernel from the pair's Poisson total.

Finally the interval consisting of zero cannot give a violation.
For \(H=P(a,b)\{0\}=e^{-a^2-b^2}I_0(2ab)\), write
\(L_0=\sqrt{-\log H}\) and \(r=I_1(2ab)/I_0(2ab)\).
The gradient is \((a-br,b-ar)/L_0\); the norm of its componentwise
positive part is at most one. In fact \(\log I_0(z)\le zr\)
by monotonicity of \(r\). If only the first component is positive,
\(L_0^2-(a-br)^2=b^2(1-r^2)+zr-\log I_0(z)\ge0\);
the other case is symmetric. If both are positive,
\(a^2+b^2\le z(r+1/r)/2\), yielding
\[
 (a-br)^2+(b-ar)^2-L_0^2
 \le z(r^3+r)/2-zr\le0.
\]
The axes follow by continuity. Integrating along an increasing
root segment gives \(L_{0,1}-L_{0,0}\le s\), hence
\(H_0-H_1\le F(s)\). These results leave just the finite,
positive, nonproportional same-direction interval problem other
than the zero singleton; the unrestricted comparison is settled for \(s\ge8\) and sufficiently weak signals in Sections~\ref{sec:large-signal} and \ref{sec:weak-signal}.

\section{The signed-count relaxation is attained on the physical disk}
\label{sec:signed-attainment}

The joint root budget of (Sign.1) is not only an upper comparison.
In the same single-disk experiment, rare particles and rare holes
can be tuned independently using disjoint spatial sets of tapered
packets, without paying two copies of the cone coefficient.

\medskip\noindent\textbf{Result.}
Fix known \(t>0\), \(0<\beta<2\), \(C>0\), and \(s=t\sqrt\beta/2\)
as in Section 24. For every pair of finite root vectors \(r_-,r_+\)
in the nonnegative quadrant with
\(\|r_+-r_-\|_2\le s\), there is a sequence of common physical
orthonormal disk frames with at most \(CR^\beta\) measured
occupations and a single sign-independent integer \(B_R\) such that
\[
 \mathcal L_\pm(N_R-B_R)
   \ \xrightarrow{\ \mathrm{TV}\ }\
 \operatorname{Sk}((r_\pm)_1^2,(r_\pm)_2^2).
\]
The expected counts diverge and their variances stay bounded in both
worlds. Consequently the sharp supremal limiting advantage of the scalar
total count in this regime is \(S(s)\) of (Sign.1); it is also the sharp
supremal limiting advantage among all scalar total-count sequences in
the given mode budget. The closed form for \(s\ge8\) is obtained in Section~\ref{sec:large-signal}; this does not
make a claim about the optimum over records containing individual bits.

\medskip\noindent\textbf{Calibrating the two physical bands.}
First take a strict root budget and nonzero differences in both
coordinates. Set \(H_i=((r_-)_i-(r_+)_i)^2/(4t^2)>0\).
Choose \(0<\delta<\beta/2\) small enough that
\[
   A_i=\frac{8\pi H_i}{\beta/2-\delta},\qquad A_1+A_2<\pi .
\]
This is possible because the strict root budget is
\(H_1+H_2<\beta/16\). Let
\(e_i=\operatorname{sgn}((r_-)_i-(r_+)_i)\) and choose the common
calibration \(u_i=e_i((r_-)_i+(r_+)_i)/(2\sqrt{H_i})\).
Then
\[
 H_i(u_i+t)^2=(r_-)_i^2,\qquad
 H_i(u_i-t)^2=(r_+)_i^2 .
\]
The sign of \(u_i\) is chosen in advance, not inferred from the sample.
For such a fixed finite calibration, the gauge in Section 20 stays
regular even for \(u_i<0\): on the cutoff annulus
\(n_{u_i m_0,z}=O(b+|u_i|m_0/a)=o(1)\), with
\(m_0=(R\sqrt{\log R})^{-1}\).

Choose disjoint interior spatial regions with areas strictly larger
than \(A_1,A_2\), separated from one another and the exterior by fixed
positive rescaled distances. For example use two separated portions
of an inner disk cut by parallel lines, with a narrow gap; the strict
area inequality permits both margins. Fill each with a finite selection
of the tapered tiles of Section 20, with effective areas \(\widetilde
A_i\) approaching \(A_i\) in separate frozen geometries. This follows
by choosing small square tiles, then selecting the number in each
region and shrinking the sides by a factor approaching one; the
periodized taper can be supported in a neighbourhood of half a side
as small as needed. Each frozen geometry has positive buffers.
Use the same annular cutoffs \(a=R^{-1+\delta}\),
\(b=cR^{-1+\beta/2}\) in both groups. The grid density gives a total
rank asymptotic to
\((\widetilde A_1+\widetilde A_2)c^2R^\beta/(4\pi)\), so choose
\(c>0\) with strict room under the literal \(C\).
For each fixed geometry this choice does not affect its logarithmic
annular coefficient.

For group one use the reference positive-band spinor at mass \(u_1m_0\).
For group two use a normalized orthogonal partner of the reference
positive-band spinor at mass \(u_2m_0\); this is the reference
negative-band spinor. The disk covariance in the first group is
near zero, and its complement in the second group is near zero.
On the infinite-lattice symbols, the \emph{hole} probability in the
negative-band spinor is exactly the \emph{particle} probability in
its positive-band partner: the trace of the true rank-one band
projector is one. Thus (Rare.1) and (Rare.9)--(Rare.12) apply to
both leakages with their own reference calibration. Equality of
one physical mass to a calibration is allowed; then the corresponding
symbol leakage vanishes identically before localization. No independent
experiment or copy of the state is added.

\medskip\noindent\textbf{One physical frame and its one scalar count.}
For a frozen geometry let \(\mathcal B_i\) denote the packet isometries
and \(\mathcal F_i\) the two column filters, including the smooth cutoff.
All input supports are disjoint across groups before filtering, and each
group is exactly orthonormal before filtering. The mixed Gram block
\(\mathcal B_1^\dagger\mathcal F_1^\dagger\mathcal F_2\mathcal B_2\)
is super-algebraically small in operator norm: the mixed multiplier is
smooth off the cone with the same derivative bounds \(C_j a^{-j}\),
so (Rare.6) bounds the operator connecting the separated
support sets by its kernel tail at a fixed positive fraction of \(R\).
The same argument applies to the mixed covariance symbol
\(\mathcal F_1^\dagger P_{\pm tm_0}\mathcal F_2\).
All derivatives of the true projector in this expression are
evaluated on the cutoff annulus, so no decay or smoothness of the
uncut projector at the cone is assumed. Each diagonal Gram block
and each group's exterior leakage obey (Rare.5)--(Rare.8).
After a \emph{single joint} disk truncation and polar Gram correction,
the frame is exactly orthonormal and the covariance differs from the
block-diagonal analytic comparison by \(O_N(R^{-N})\) in operator
norm for every fixed \(N\). In particular, this correction remains
negligible even after multiplication by the total number of measured
columns. There is one common passive disk rotation, and all measured
bits are summed without resolving the group labels.

Let \(B_R\) be the number of group-two columns. By the quasifree
determinant formula the scalar count is distributed as a
Poisson-binomial sum. Weyl's inequality and independent
common-uniform coupling compare it in TV to the
Poisson-binomial sum of the block-diagonal comparison:
the error is at most the rank times the covariance operator
norm error. Subtract the same integer \(B_R\) in both worlds.
The first block contributes particles and the second contributes
minus its failures. The two are independent in the comparison
sum because its two covariance blocks have disjoint eigenvalue
lists, not because the original position occupations were assumed
independent. Both lists of rare probabilities have maximum \(o(1)\)
and traces tending to
\(\widetilde A_1(\beta/2-\delta)(u_1\mp t)^2/(8\pi)\) and
\(\widetilde A_2(\beta/2-\delta)(u_2\mp t)^2/(8\pi)\).
The sum-of-squares Poisson coupling therefore gives exactly the
signed-Poisson limit at those intensities. The means diverge
because \(B_R\) grows with the positive second area, and the
variances tend to the sum of the two intensities by the eigenvalue
variance formula. The same covariance perturbation estimate controls
the means and variances; TV convergence alone was not used for
those unbounded statistics.

\medskip\noindent\textbf{Finish the sharp optimization.}
Use a diagonal sequence of frozen choices with the effective areas
tending to \(A_1,A_2\). Any boundary root pair, including a zero
change in either coordinate, is a limit of strict-budget,
nonzero-change pairs in the quadrant; apply the same diagonal
selection to those and use continuity of Poisson laws in TV.
Choose its radius thresholds so that the achieved covariance count
laws are within \(1/j\) of the \(j\)-th target in the two worlds,
the rank bound holds, \(B_R\ge j\), and the actual means after
centering and variances are within one of their fixed-stage values.
Thus the means diverge and the variances stay bounded even if the
second area shrinks between stages. No uniform tail estimate across
degenerating geometries is required. This proves the stated
attainment on a single sequence of physical frames.

Section 24 supplies the upper bound in the regime just attained.
For an arbitrary sequence, on a subsequence approaching its
limsup the variances either diverge or admit a bounded subsequence.
In the latter case the means are either bounded on a further
subsequence or diverge there. The two means differ by \(O(1)\)
when variances are bounded, by the estimates of Section 23
before taking the diverging-variance limit (use any fixed
auxiliary collars in the mean-shift estimate). The two variances'
standard deviations differ by \(O(1)\) as well. Thus the other
two regimes are bounded respectively by the finite-mean result
\(F(s)\), and the diverging-variance result \(2\Phi(s)-1<F(s)\).
Since \(S(s)\ge F(s)\) by a one-coordinate pair, these cases cannot
raise the overall sharp supremum. In particular a strict scalar
violation of \(F(s)\), if found, can also be implemented by the
true physical scalar count.

\medskip\noindent\textbf{Stability at the optimizing one-root pair.}
This auxiliary bound narrows the remaining scalar comparison.
For fixed \(s>0\) let \(A\) maximize \(\mathcal F(s)=
\max_{x\ge0}(e^{-x^2}-e^{-(x+s)^2})\), and \(B=A+s\).
For same-direction pairs with \(b_0\le b_1\) small and
\((a_0,a_1)\) close to \((A,B)\), the signed-count advantage is at
most \(\mathcal F(s)-c_s b_1^2\), for some \(c_s>0\).
Indeed \(A g(A)=B g(B)\) for \(g(a)=e^{-a^2}\), and
\(0<A<1/\sqrt2<B\). For \(j\ge1\) the mass ratio in the larger-root
world to that in the smaller-root world is at least
\[
  e^{-(a_1^2-a_0^2)-(b_1^2-b_0^2)}(a_1/a_0)^{2j}.
\]
This follows by factoring out the term with zero negative Poisson
count from the exact mass series: the remaining positive series is
monotone in \(a^2b^2\). At the optimizing pair the bound at \(j=1\)
is \(B/A>1\), so no positive count is favorable to the
smaller-root world in a neighbourhood. Counts \(\le-2\) contribute
\(O(b_1^4)\) by the second factorial moment of the negative Poisson
variable. The probability at zero has expansion
\(p_0=g(a)[1+(a^2-1)b^2]+O(b^4)\); at \(-1\) it is
\(p_{-1}=g(a)b^2+O(b^4)\). Hence TV is given up to \(O(b_1^4)\)
by the zero-count difference plus
\([g(a_0)b_0^2-g(a_1)b_1^2]_+\).
The zero-count sign is stable because \(\mathcal F(s)>0\).

With \(w=b_1-b_0\), the root budget bounds the leading one-axis
difference by \(\mathcal F(\sqrt{s^2-w^2})
=\mathcal F(s)-A g(A)w^2/s+O(w^4)\).
Here the maximizing start is smooth for \(s>0\), by the strictly
decreasing stationary equation
\(\log((A+s)/A)-2sA-s^2=0\).
Divide the quadratic correction by \(g(A)b_1^2\), and set
\(x=b_0/b_1\in[0,1]\). If the \(-1\) contribution is included,
the coefficient before the nonpositive budget contribution tends
to \(A^2x^2-AB\le-As\). If it is omitted, the limiting coefficient is
\[
  (A/B)(1-B^2)-(1-A^2)x^2-(A/s)(1-x)^2 .
\]
Its maximum is strictly negative, since
\(B(1-A^2)-(1-B^2)[s(1-A^2)+A]
=A(B^2-A^2)+sB^2(1-A^2)>0\).
Continuity on the compact \(x\)-range and the quartic remainder
give the bound, including the zero-root limit. Reflection gives
the other axis. This excludes local axis improvements even when
the full decision event includes negative counts, not just
the zero singleton. Finite, positive, nonproportional interior
pairs remain to be treated; Sections~\ref{sec:large-signal} and \ref{sec:weak-signal} exclude them for large and sufficiently weak signals respectively.

\section{Exact scalar optimum at sufficiently large signal}\label{sec:large-signal}
The finite-dimensional problem attained in Section 26 can be
solved on a full semi-infinite strength range. The threshold
below is conservative; the proof does not rely on a numerical
grid. In the remaining same-direction comparison we even
bound the full product Poisson experiment, prior to taking its
signed difference.

\medskip\noindent\textbf{Result.}
For every \(s\ge8\),
\[
 S(s)=\mathcal F(s)=\max_{x\ge0}\{e^{-x^2}-e^{-(x+s)^2}\}.
\]
Consequently for the physical disk experiment of Section 26
at \(s=t\sqrt\beta/2\ge8\), no scalar total-count sequence
can beat the empty-event optimum. The claim does not cover
\(0<s<8\) in the remaining same-direction class.

\medskip\noindent\textbf{Reduction to the budget boundary.}
Opposite and single-coordinate changes for the signed law are
covered by Section 25, and a one-axis pair attains \(\mathcal F(s)\).
Orient a same-direction pair so the lower and higher intensity
vectors are \(x\) and \(x+u\), \(x,u\ge0\).
Removing common baseline to obtain \(\tau x,\tau x+u\),
\(0\le\tau\le1\), contracts TV in the reverse direction:
the original pair is recovered by convolution with the same
product Poisson noise of intensity \((1-\tau)x\).
The root distance increases continuously as \(\tau\) decreases.
If removing the whole baseline leaves distance at most \(s\),
the point-mass comparison gives \(1-e^{-\sum u_i}\le1-e^{-s^2}<\mathcal F(s)\),
the last strict inequality following from the positive right
derivative of the defining objective at zero. Otherwise
a slack-budget strict competitor has a full-budget competitor.
Zero lower roots can be approximated by positive roots
with the same root displacements and TV continuity. Hence
it suffices to rule out a strict product-count competitor
with positive lower roots \(a_i>0\), upper roots \(b_i=a_i+d_i\),
\(d_i\ge0\) and \(\sum_i d_i^2=s^2\).
Write \(P,Q\) for the two product Poisson laws.

\medskip\noindent\textbf{Tilted overlap and exponential localization.}
The normalized geometric mean of the mass functions
\(\sqrt{PQ}/e^{-s^2/2}\) is the law of independent Poisson
counts with means \(a_i b_i\), denoted by \(\mathsf R\).
With \(l_i=\log(b_i/a_i)\ge0\), the log likelihood is
\(\ell=-\sum_i(b_i^2-a_i^2)+2\sum_i l_i X_i\).
Under \(\mathsf R\) let
\begin{align*}
 \mathbb E_{\mathsf R}\ell&=-m,&
 m&=\sum_i(b_i^2-a_i^2-2a_i b_i l_i),\\
 D&=s^2-m=\sum_iD_i,&D_i&=2a_i b_i(l_i-1+e^{-l_i}),\\
 V&=\operatorname{Var}_{\mathsf R}\ell=\sum_iV_i,&V_i&=4a_i b_i l_i^2 .
\end{align*}
Both \(m,D\) are nonnegative: the first follows from
\(t^2-1-2t\log t\ge0\) for \(t\ge1\), by differentiation;
the second from \(l-1+e^{-l}\ge0\).
The overlap satisfies
\[
 1-\mathrm{TV}(P,Q)=e^{-s^2/2}\mathbb E_{\mathsf R}e^{-|\ell|/2}.
\]
A strict competitor has overlap below \(e^{-s^2}\).
Jensen and Cauchy--Schwarz imply respectively
\(\mathbb E_{\mathsf R}|\ell|>s^2\) and
\begin{equation}
 V>D(2s^2-D). \tag{Large.1}
\end{equation}
For \(l\ge0\), \(l-1+e^{-l}\ge l^2/(l+2)\):
the multiplied difference is \(l-2+(l+2)e^{-l}\), with
nonnegative derivative and value zero at zero.
Consequently \(V_i\le2(l_i+2)D_i\).
Also \(V_i=4d_i^2 h(l_i)\) for \(l_i>0\), where
\(h(l)=l^2e^{-l}/(1-e^{-l})^2\) decreases for \(l\ge2\);
if \(l_i=0\), both \(D_i,V_i\) vanish.

First split at \(L=s^2/4-2\ge14\).
The low part obeys \(V_{\rm low}\le s^2D_{\rm low}/2\),
the high part \(V_{\rm high}\le4s^2h(L)\).
Since \(D\le s^2\), (Large.1) implies
\(D<8h(L)\le8h(14)<1\).
Now split at \(L=s^2-3\ge61\). The low part is at most
\((2s^2-2)D_{\rm low}\), while (Large.1) gives
\(V>(2s^2-1)D\). Thus
\begin{equation}
 D<V_{\rm high}\le4s^2h(s^2-3)
 \le16e^3s^6e^{-s^2}. \tag{Large.2}
\end{equation}
These constants use \(1-e^{-L}\ge1/2\).
Since \(l-1+e^{-l}\ge(1-e^{-l})^2/2\)
(by expanding \(-\log(1-y)-y\) at \(y=1-e^{-l}\)),
we also have \(D_i\ge d_i^2e^{-l_i}\).
Suppose both \(d_i\ge32s^3e^{-s^2/4}\).
Then (Large.2) gives \(e^{-l_i}<e^{-s^2/2-1}\), using
\(e^4<64\). In particular
\(\sum_i a_i d_i<2s^2e^{-s^2/2-1}<1\).
Hence \(\ell(0,0)<0\), whereas at either single-count vector
\(\ell>0\) since \(2l_i>s^2+2\).
Both likelihood ratios increase with their count.
The exact product decision event in favor of the smaller world
would then be all-zero, giving TV
\(e^{-\|a\|^2}-e^{-\|b\|^2}\le \mathcal F(s)\) by the triangle
inequality. Thus any putative strict product competitor
satisfies
\begin{equation}
 w=\min_i d_i<32s^3e^{-s^2/4}<0.01 . \tag{Large.3}
\end{equation}
The numerical inequalities in these estimates follow already
from \(5/2<e<11/4\) and monotonicity for \(s\ge8\).

\medskip\noindent\textbf{The remaining thin boundary has no improvement.}
Relabel the larger step \(d=\sqrt{s^2-w^2}\) with roots
\(A,B=A+d\), and the weak coordinate roots \(b,b+w\).
The single-coordinate case \(w=0\) is known, so take \(w>0\).
Put \(C_0=16e^3<336\) and \(l=\log(B/A)\).
By (Large.2), \(e^{-l}<2 C_0s^4e^{-s^2}\), since
\(d^2\ge s^2/2\); hence
\[
 A\le4C_0s^5e^{-s^2},\qquad
 2l>s^2+3,\qquad 2Ad<1/4,\qquad
 A^2<10^{-3}e^{-s^2}.
\]
For the last three bounds use the estimates at \(s=8\)
with \(e>2\) and \(e^{3/2}<8\); all polynomial times
exponential factors decrease thereafter.
The main pair's masses \(p_n,q_n\) have
\(p_0-q_0>1/2\), \(q_0\le2e^{-s^2}\), and
\(q_n>2p_n\) for \(n\ge1\): indeed the single-count
log ratio is \(2l-(B^2-A^2)>3-1/4\) and increases with
\(n\). Its exact TV is \(p_0-q_0\le \mathcal F(d)\).

We need a budget penalty uniform in \(s\).
The unique maximizing start \(A_t\) for \(\mathcal F(t)\) satisfies
\(A_t e^{-A_t^2}=(A_t+t)e^{-(A_t+t)^2}\), so
\(A_t<1/\sqrt2\) by unimodality.
The stationary equation gives
\(A_t\le(t+1)e^{-t^2}\).
For \(t\ge7\), \(2tA_t+A_t^2<1\) by this bound.
The smooth stationary equation has strictly negative derivative
in its start variable, so differentiation gives
\(\mathcal F'(t)=2(A_t+t)e^{-(A_t+t)^2}\ge2t e^{-t^2-1}\).
By (Large.3), \(d\ge7\), and therefore
\begin{equation}
 \mathcal F(s)-\mathcal F(d)\ge w^2 e^{-s^2-1}. \tag{Large.4}
\end{equation}

If \(b\le w\), the weak-coordinate intensity difference is
at most \(3w^2\), so at every first count \(n\ge1\) the
full product ratio favors the larger world (even at second
count zero). If the count vector \((0,1)\) also favors it or
ties, the full optimal event is all-zero and its TV is at
most \(\mathcal F(s)\) as above. Otherwise additional decision gain
is only possible at first count zero and second count at
least two. Its contribution is bounded by \(q_0\) times the
larger weak law's probability of at least two, itself at most
\((b+w)^4/2\) by the second factorial moment. The gain is
thus at most \(16e^{-s^2}w^4<w^2e^{-s^2-1}\), using
\(w<0.01\). It cannot overcome (Large.4).

If \(b\ge w\), write \(R_0,R_1\) for the weak Poisson laws.
The chi-squared distances follow by summing the Poisson mass
series:
\[
 \chi^2(R_1\Vert R_0)=
 \exp\{(2bw+w^2)^2/b^2\}-1\le18w^2,\qquad
 \chi^2(R_0\Vert R_1)\le8w^2 .
\]
Here the respective exponents are at most \(9w^2\) and
\(4w^2\), and \(e^x-1\le2x\) on \([0,0.001]\).
For a main count with \(p_n>q_n\), the gain from
the weak record in the overlap comparison equals
\(q_n\mathbb E_{R_0}[(R_1/R_0-p_n/q_n)_+]\).
Since \((L-t)_+\le(L-1)^2/[4(t-1)]\) for \(t>1\)
by completing the square, the gain is at most
\(q_n^2\chi^2(R_1\Vert R_0)/[4(p_n-q_n)]\).
For \(p_n<q_n\) exchange the hypotheses.
At zero the gain is at most \(36e^{-2s^2}w^2\).
For \(n\ge1\),
\[
 \sum_{n\ge1}\frac{p_n^2}{q_n-p_n}\le\sum_{n\ge1}p_n\le A^2 .
\]
The gain there is at most \(2w^2 A^2\).
Altogether the additional product-TV gain over the main
count is bounded by
\(w^2e^{-s^2}(36e^{-s^2}+0.002)<w^2e^{-s^2-1}\).
Again (Large.4) excludes an improvement.

Both cases contradict a strictly improving same-direction
product pair. Common-noise removal then covers smaller
budgets, and taking the signed difference contracts TV.
The physical result of Section 26 supplies the attained
lower curve for the real disk. This concludes the large-signal
regime without a uniform fixed-s axis stability assumption.
The smaller-signal nonproportional same-direction interval
comparison is treated near zero in Section~\ref{sec:weak-signal}; intermediate strengths are still open.

\section{Exact scalar optimum at sufficiently weak positive signal}
\label{sec:weak-signal}
In addition to the semi-infinite range of Section~\ref{sec:large-signal},
there is a constant \(s_0>0\) such that
\[
                  S(s)=F(s)\qquad (0<s<s_0).
\]
In particular the sharp weak-strength slope of the actual total-count
experiment is the same as that of the best empty-event experiment.
We do not specify a numerical \(s_0\) or decide the entire intermediate
signal range. The proof has two unrelated parts: a uniform boundary
argument for the raw two-dimensional Poisson law, and a strictly
suboptimal slope certificate for nonzero-singleton interval tests of the
signed count in the remaining directions.

\paragraph{A weak-coordinate exclusion uniform as the signal vanishes.}
Suppose that \(s\downarrow0\) along a sequence of strict same-direction
raw product Poisson competitors, with main roots \(a,a+d\) and weak
roots \(b,b+w\), \(d^2+w^2\le s^2\) and \(w=o(s)\).
We may assume \(w>0\). The product distance is at most the main
distance plus \(F(w)\). The scalar concentration theorem in Section 22
then puts \(d/s\to1\) and \(a\to a_* =1/\sqrt2\).
Indeed for every nonzero threshold the concentration is at most that
of the threshold-one density, whose peak is strictly below
\(C_0=\sqrt{2/e}\); the threshold-zero density has a unique maximum
at \(a_*\) and vanishes at infinity. The main distance divided by \(s\)
must tend to \(C_0\).

Write \(p_j,q_j\) for the two main Poisson masses and
\(p=p_0,q=q_0,p_*=e^{-1/2}\). Eventually the main optimal decision is
exactly its zero event, with \(\log(p/q)=(2a_*+o(1))s\) and
\(\log(q_j/p_j)\ge\log(q_1/p_1)=(2/a_*-2a_*+o(1))s\) for \(j\ge1\).
Let \(P,Q\) be the weak Poisson laws, with means
\(\lambda=b^2,\mu=(b+w)^2\). If \(b>0\) set \(L=dQ/dP\).
The gain \(G\) of the joint optimal test above the main test is
exactly
\[
 G=\mathbb E_P(qL-p)_++
      \sum_{j\ge1}\mathbb E_P(p_j-q_j L)_+.
\]
The notation \((x)_+\) means \(\max(x,0)\). This follows by taking
positive parts per joint atom, adding back the negative part in
the main zero event. Each switch requires \(|L-1|\ge c s\) for a
fixed \(c>0\), and its added positive part is bounded by the
corresponding \(q_j|L-1|\). Consequently
\[
 G\le (cs)^{-3}\mathbb E_P(L-1)^4.
\]
With \(\eta=\mu/\lambda-1\), \(X=\lambda\eta^2\), the exact
second through fourth likelihood moments are
\(e^X,e^{3X+X\eta},e^{6X+4X\eta+X\eta^2}\).
For \(\eta,X\to0\) the fourth centered moment is
\(X\eta^2+O(X^2)\), uniformly for small \(\eta\) (expand each
exponential in \(X\); the other linear terms cancel).
If \(b s/w\to\infty\) then \(\eta=o(s)\), \(X=O(w^2)\);
the gain is \(o(w^2/s)\).

Otherwise pass to \(b s/w\to z\in[0,\infty)\).
The total weak intensity increase \(\Delta=\mu-\lambda\) satisfies
\(\Delta=O(w^2/s)=o(s)\), and both weak means tend to zero.
The minimum weak likelihood ratio on the smaller law's support is
\(e^{-\Delta}\), so no \(j\ge1\) decision can switch; the joint
void favors the smaller law. At \(b=0\) the same statement follows
from the support. If \(z=0\) the extra gain is bounded by
\(q\|P-Q\|_{\rm TV}\le\Delta=o(w^2/s)\), by increment coupling.
For \(z>0\), the sum of absolute derivatives of Poisson masses
at indices \(m\ge2\) is bounded by \(2t\) at mean \(t\):
differentiate the masses to get the difference of adjacent masses.
Thus these weak counts contribute at most
\(2\mu\Delta=o(w^2/s)\). It is important here not to replace this
with an absolute tail estimate when \(s\) shrinks particularly fast.
The contribution from \(m=1\) is
\[
 [q\Delta(1+O(\mu))-(p-q)\lambda(1+O(\lambda))]_+.
\]
Dividing by \(w^2/s\) yields in the limit
\(p_*[2z-2a_*z^2]_+\).
The available main budget loss is
\[
 F(s)-F(d)\ge F(s)-F(\sqrt{s^2-w^2})
     =(a_*p_*+o(1))w^2/s,
\]
using the continuous derivative of the scalar envelope at zero.
The quadratic has unique maximum \(a_*p_*\) at \(z=a_*\).
Every other limit is strictly insufficient. At the sole tie
the total joint intensity increase divided by \(s\) tends to
\(2a_*\); the log intensity ratio in each coordinate divided by
\(s\) tends to \(2/a_*\). Thus every nonzero joint count eventually
favors the larger law, and the exact joint void contrast is
\(
 e^{-\|r\|^2}-e^{-\|R\|^2}\le F(\|R\|-\|r\|)\le F(s).
\)
This excludes the tie as well. Along every sequence \(w=o(s)\)
we have now excluded strict competition; the conclusion transfers
to the signed count by data processing. By contradiction with
\(s\downarrow0\), all remaining strict competitors at sufficiently
weak signals must have both coordinate displacements at least
\(\epsilon s\) for some fixed \(\epsilon>0\). No numerical
separation constant is needed below.

\paragraph{An exact local interval-slope certificate.}
Let \(p_k\) be the mass of \(\operatorname{Sk}(a^2,b^2)\),
and consider an integer interval \([l,h]\ne[0,0]\).
The derivative of the decreasing interval probability in a
nonnegative unit root direction \((u,v)\) is
\[
  Au+Bv,\qquad A=2a(p_h-p_{l-1}),\quad B=2b(p_l-p_{h+1}).
\]
If either component is nonpositive the derivative is at most
\(C_0\max(u,v)\). Indeed each \(2a p_k\) is bounded by the largest
scalar Poisson slope, by convolution; half-lines obey the same
one-component bound. The following strict certificate is useful:
\[
       A>0,\ B>0\quad\Longrightarrow\quad
       \sqrt{A^2+B^2}<8577/10000<C_0 .
       \tag{Weak.1}
\]
We give the analytic reductions and precise reproducible finite
certificate rather than an optimization on sampled roots.

For \(\sigma^2=a^2+b^2\), the signed count is unimodal by convolution
of log-concave mass sequences. The sum of absolute differences
of adjacent masses is twice their peak, by telescoping. Each
root derivative therefore bounds directional half-L1 norm by
\(2\sigma\max_k p_k\). Fourier inversion and the modulus of the
signed-count characteristic function give the upper bound
\(g(x)=2\sqrt{x}e^{-x} I_0(x)\), \(x=\sigma^2\).
Here \(g\) increases for \(x\le1/4\) and decreases for \(x\ge2.89\).
For the second assertion write \(y=I_1(x)/I_0(x)\);
\((\log g)'=1/(2x)-1+y\), and \(y'=1-y^2-y/x\).
At contact with \(1-1/(2x)\) the derivative of their difference is
\(-1/(4x^2)\). The strict inequality at \(2.89\) and the
bounds \(g(1/4),g(2.89)<8577/10000\) are certified by the positive
rational series in the accompanying verifier. Thus the only
remaining radii are \(1/2\le\sigma\le1.7\).

Reflecting counts exchanges \(a,b\), so take \(a\ge b\).
For \(b\le0.1\), if \(a\notin[0.5,1]\), the scalar first
component is at most 0.82 (zero-threshold density outside that
interval and all other thresholds bounded by the threshold-one
maximum), the second at most 0.2. If \(a\in[0.5,1]\) and
\(h\ne0\), then \(p_h\le1/e+0.01\) by conditioning on the
negative Poisson, or by \(p_h\le b^2\) when \(h<0\).
Thus \(A\le2(1/e+0.01)\), \(B\le0.2\), also sufficient.
If \(h=0,l<0\), then \(p_l\le0.01<p_1\), since
\(p_1\ge a^2 e^{-a^2-b^2}\); hence \(B<0\).

On the compact remainder both roots are in \([0.1,1.7]\).
We have \(2a\max p_k\le0.855\), and symmetrically for \(b\).
Outside \(a\in[0.6,0.8]\) this follows from the same scalar
density maxima. Inside, the Poisson with mean \(a^2\) peaks at
zero and every other mass is at most 0.64 times its peak.
Each of the masses at zero and one of the negative Poisson is
at least 0.0099 for the indicated range of its mean.
For every \(k\) at least one of \(k,k+1\) is not zero.
The convolution thus loses at least a fraction
\(0.36\cdot0.0099\) of the peak; this proves 0.855.
If \(h\ge11\) or \(l\le-11\), one of the components is at most
\(3.4(3^{11}/11!)/(1-3/12)\), by the positive Poisson series
tail (the relevant mean is below 3). Combined in squared norm
with 0.855 this implies (Weak.1).

It remains to compare the finite set \(-10\le l\le h\le10\),
excluding \([0,0]\). The included \texttt{verify\_weak\_skellam.py}
is a certificate using only Python integers and exact rational
arithmetic. On each root rectangle use, for \(k\ge0\), the series
\[
 p_k=e^{-a^2-b^2}\sum_{j\ge0}
       \frac{(a^2)^{j+k}(b^2)^j}{(j+k)!j!},
\]
with the reflected version for negative \(k\). All series terms
before the exponential are nonnegative and coordinatewise
increasing in the squared roots. On intervals with endpoints
stored in units of \(10^{-15}\), every product and division is
rounded outward as an integer. The common exponential is
enclosed by the reciprocal of a positive Taylor series for
\(e^{a^2+b^2}\) to degree 32. Its upper remainder is at most
twice the upper bound on its first omitted term, by the ratio
bound. For the mass series use terms \(0\le j\le14\), again
bounding the upper remainder by twice the first omitted term,
since the later ratios are less than \(1/2\).
Compute upper bounds on each of \(A,B\) for each interval.
If either is nonpositive the desired conditional assertion is
vacuous; otherwise compare the sum of upper squares to
\((8577/10000)^2\) exactly. Bisect uncertified rectangles along
their longest side, removing rectangles entirely outside the
analytic radius band or the ordered-root half-plane.
The verifier terminates with 306 accepted rectangles and 305
bisections, with no undecided rectangle. The analytic constants
above are checked by rational series as well. This is an
outward interval proof, not a fitted slope or a point grid.

\paragraph{Finish the weak-signal comparison.}
If strict scalar competitors existed along \(s\downarrow0\),
the opposite-direction and zero-singleton theorems of
Section~\ref{sec:opposite-sign} would exclude those cases.
The same-direction likelihood ratio makes the smaller-root
favorable set a single interval, so keep that optimal interval
fixed along the chord between the two roots.
The first part of this section separates both root displacements
from zero by \(\epsilon s\). Hence its unit direction has
\(u,v\ge\epsilon\). For the fixed nonzero-singleton interval,
the local derivative bound everywhere on the chord is
\[
 C_1=\max(8577/10000,C_0\sqrt{1-\epsilon^2})<C_0.
\]
The Poisson mass sequences are continuously differentiable in
the roots in l1, including zero, so integrating gives the
contrast at most \(C_1 s\). This contradicts strict competition
since \(F(s)/s\to C_0\). We have proved exact equality on a
nonempty weak-signal range, not only its leading coefficient.
The physical attainment and all other readout regimes in the
previous sections are unchanged.

\section*{AI assistance and author responsibility}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\begingroup\small
\begin{thebibliography}{9}\setlength{\itemsep}{0pt}
\bibitem{QWZ} X.-L. Qi, Y.-S. Wu, and S.-C. Zhang, Topological quantization of the spin Hall effect in two-dimensional paramagnetic semiconductors, Phys. Rev. B 74, 085308 (2006), \href{https://arxiv.org/abs/cond-mat/0505308}{arXiv:cond-mat/0505308}.
\bibitem{Klich} I. Klich, A note on the full counting statistics of paired fermions, J. Stat. Mech. P11006 (2014), \href{https://arxiv.org/abs/1403.7824}{arXiv:1403.7824}.
\end{thebibliography}\endgroup
\end{document}